\def\LUTitle{Short relations and forced subwords in two-parabolic groups}
\def\LUSubject{Continuants, parameter spaces and the topology of the syllable count}
\def\LUDisplay{Short relations and forced subwords\\in two-parabolic groups}
\def\LUNumber{III}
\def\LURunning{SHORT RELATIONS}
\def\LUKeywords{two-parabolic groups, Riley slice, continuants, syllable length}

\documentclass[a4paper,11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[left=26mm,right=26mm,top=26mm,bottom=25mm,headheight=23pt,headsep=7mm]{geometry}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage[scaled=.94]{inconsolata}
\usepackage[final]{microtype}
\usepackage{xcolor,titlesec,booktabs,array,enumitem,fancyhdr}
\definecolor{ink}{HTML}{142F44}
\definecolor{teal}{HTML}{056B68}
\definecolor{body}{HTML}{182734}
\definecolor{slate}{HTML}{446179}
\definecolor{rulecolor}{HTML}{C5D7DA}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
  bookmarksnumbered=true,pdfdisplaydoctitle=true,
  pdfauthor={Ziheng Wang},
  pdftitle={\LUTitle},
  pdfsubject={\LUSubject},
  pdfkeywords={\LUKeywords}]{hyperref}
\usepackage{bookmark}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\renewcommand{\headrulewidth}{.45pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{rulecolor}\leaders\hrule height \headrulewidth\hfill}}
\titleformat{\section}{\sffamily\bfseries\Large\color{ink}}{\textcolor{teal}{\thesection}}{.55em}{}
\titlespacing*{\section}{0pt}{15pt}{8pt}
\titleformat{\subsection}{\sffamily\bfseries\large\color{ink}}{\textcolor{teal}{\thesubsection}}{.6em}{}
\titlespacing*{\subsection}{0pt}{11pt}{5pt}
\titleformat{\paragraph}[runin]{\sffamily\bfseries\color{ink}}{}{0pt}{}[.]
\titlespacing*{\paragraph}{0pt}{7pt}{.5em}
\newtheoremstyle{lu}{8pt}{6pt}{\itshape}{}{\sffamily\bfseries\color{ink}}{.}{.55em}{}
\theoremstyle{lu}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\SL}{\mathrm{SL}_2}
\newcommand{\code}[1]{\textcolor{ink}{\texttt{#1}}}
\newcommand{\chapterline}{{\color{teal}\rule{\linewidth}{1.25pt}}\par}
\newcommand{\minorheading}[1]{\par\medskip\noindent\textsf{\textbf{\color{teal}#1}}\par\nobreak\smallskip}

\newcommand{\LUProject}{https://github.com/wingsyuyi-satori/math-research}
\newcommand{\articlefront}{%
\color{body}
\thispagestyle{empty}
\pdfbookmark[1]{Title and abstract}{title}
\noindent{\sffamily\bfseries\small\color{teal}PREPRINT\hfill 17 DECEMBER 2026}\par
\noindent\chapterline
\vspace{6mm}
\noindent{\raggedright\sffamily\bfseries\fontsize{25}{29}\selectfont\color{ink}\LUDisplay\par}
\vspace{4mm}
\noindent{\sffamily\bfseries\large\color{ink}Ziheng Wang\par}
\vspace{3mm}
\noindent{\sffamily\color{slate}Relations in two-parabolic groups\enspace
\textperiodcentered\enspace Paper \LUNumber\par}
\minorheading{Abstract}
\noindent\ignorespaces}
\newcommand{\articlelinks}{%
\par\medskip
\noindent{\sffamily\bfseries\small\color{ink}Keywords}\enspace
{\small\LUKeywords}\par
\minorheading{Verification and related papers}
\noindent
The \href{\LUProject/releases/tag/v1.0.0}{shared release} contains the
earlier results and their proof sources. The verification appendix
distinguishes the later local supplements from that release.
For the rational interval criterion see
\href{https://hexagonmath.org/2612.01692v1}{Paper I}.

\noindent
\href{\LUProject/blob/v1.0.0/two-parabolic-groups/Statement.lean}{Original Lean statements}\enspace
\textperiodcentered\enspace
\href{\LUProject/blob/v1.0.0/two-parabolic-groups/VERIFICATION.md}{Reproduction instructions}\enspace
\textperiodcentered\enspace
\href{\LUProject/blob/07ba67bd29e89681d6d0872b249773ffd6c35690/two-parabolic-groups/Palomar/Relators/Solution.lean}{Selected proofs}
\vfill
\noindent{\color{rulecolor}\rule{\linewidth}{.6pt}}\par
\noindent{\small OpenAI Codex provided substantial assistance with derivation,
formalization, testing and writing. This preprint has not been peer reviewed.}
\clearpage}
\begin{document}
\articlefront
For the elementary shears with parameters \(q\) and one, let
\(r(q)\) be the least syllable count of a nonempty reduced relation
with value \(I\), and \(m(q)\) the least degree of a generalized
Chebyshev polynomial with nonzero integer digits vanishing at a
square root of \(-q\). We show that in both the real and the complex
parameter spaces the lower semicontinuous envelope of \(r\) is
\[
                   \min\{r(q),\,2m(q)+2\}.
\]
In particular the sets where \(r(q)\ge n\) are open exactly for
\(1\le n\le10\). The real locus of failure of lower semicontinuity
is countable and dense in \([-4,4]\).

At the Riley boundary we characterize the finite strings of complete
syllables forced in every nearby relation. At a cusp the classification
uses the extra peripheral word. Elsewhere the forced strings of length
\(n\) form a rotation language of size \(4n\). We obtain a sharp
leading constant for peripheral repetitions and compute minimum
degrees for 46 rational inputs of denominator thirteen.

\minorheading{Reading guide}
\noindent For the two lengths see Proposition~\ref{co:short}, for hyperbolic
deformations see Theorem~\ref{yd:trace}, and for the exact openness
thresholds see Corollary~\ref{de:thresholds}. Theorem~\ref{de:exact}
gives intervals of density at fixed exact degree. For the boundary
see Theorems~\ref{bd:theorem} and~\ref{cu:resonance}.
\articlelinks

\section{The rational input}

For \(q\in\C\) put
\[
 A_q=L(q)=\begin{pmatrix}1&0\\q&1\end{pmatrix},\qquad
 B=U(1)=\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
 \Gamma_q=\langle A_q,B\rangle.
\]
The letters \(a,b\) denote abstract free generators with these respective
images. In this paper a relation means a nonempty freely reduced word
with value \(I\). The projective convention also allows \(-I\).
At \(q=0\), the marked pair has a relation and its image is cyclic.
For nonzero \(q\) the generators do not commute, so freeness of the
image would imply that they form a basis, by the Hopf property of
finitely generated free groups. Inverting the first generator takes
\(q\) to \(-q\).

We recall the rational Lyndon--Ullman theorem in the form used here.
The counting argument, a proof in Lean and two matrix normalizations
are available in \cite{wang}. The same criterion follows from
\href{https://hexagonmath.org/2612.01692v1}{Paper I, Theorem 2.1},
with \(X=A_q\) and \(Y=B\).

\begin{corollary}[Rational interval]\label{rel:rational}
For a rational \(q\) there is a relation on the marked pair
\(A_q,B\) if and only if \(|q|<4\).
\end{corollary}
\begin{proof}
For \(0<|q|<4\) use \cite{wang}. At \(q=0\) use the letter \(a\).
For \(|q|\ge4\), diagonally conjugate the two shears to parameters
of absolute value \(\sqrt{|q|}\). Every nonzero power of the upper
shear takes \(|x|<1\) into \(|x|>1\) on the real projective line,
and the lower shear has the reverse property. Ping-pong applies.
\end{proof}
\section{Continuants and the length of a relation}\label{co:sec}

Use the indexing of Choi, Jo, Kim and Lee \cite[Definition 2.1]{cjkl}.
For \(\mathbf n=(n_1,\ldots,n_k)\) with all \(n_i\in\Z\setminus\{0\}\),
put \(K_{-1}=0,\ K_0=1\) and
\[
 K_j(X)=n_j X K_{j-1}(X)-K_{j-2}(X).
\]
Thus \(K_j=s^{\mathbf n}_{j+1}\) in their notation. It has degree \(j\)
and leading coefficient \(\prod_{i=1}^j n_i\). Its parity is \(j\bmod 2\).
For computation without adjoining a square root use
\[
 D_{-1}=0,\quad D_0=1,\qquad
 D_j(q)=
 \begin{cases}
  n_j D_{j-1}(q)+D_{j-2}(q)&j\text{ odd},\\
  n_j q D_{j-1}(q)+D_{j-2}(q)&j\text{ even}.
 \end{cases}
\]
If \(u^2=-q\), induction gives
\begin{equation}\label{co:change}
 K_{2l}(u)=(-1)^l D_{2l}(q),\qquad
 K_{2l+1}(u)=(-1)^l u D_{2l+1}(q).
\end{equation}
We write \(D(\mathbf n;q)\) for the terminal value and
\(\|\mathbf n\|_1=\sum_i|n_i|\). A syllable is a maximal run of powers
of the same generator in a freely reduced word. Let \(\sigma(w)\) count
these runs and \(|w|\) count individual signed letters.
\begin{theorem}[Rational interval with normalization]\label{co:iff}
For \(q\in\Q\) and any \(u\in\C\) satisfying \(u^2=-q\), the following
conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item \(|q|<4\).
\item \(K_k(u)=0\) for some list of nonzero integers.
\item For a list of nonzero integers of odd length \(k=2l+1\ge5\),
\(D_k(q)=0,\ D_{k-1}(q)=1\).
\end{enumerate}
In (iii), both choices of \(u\) simultaneously satisfy
\(K_k(u)=0,\ K_{k-1}(u)=(-1)^l\).
For \(q\ne0\) the list in (iii) can be extracted from any nonempty
reduced relation \(w\), with \(k<\sigma(w)\) and \(\|\mathbf n\|_1<|w|\).
\end{theorem}

\begin{proof}
First take \(q\ne0\). By Corollary~\ref{rel:rational}, (i) gives a
relation. The extraction works over \(\C\) whenever such a relation is
given. Group maximal powers together. The first power can be assumed
to be of \(a\) since conjugation by
\(\left(\begin{smallmatrix}0&1\\q&0\end{smallmatrix}\right)\)
interchanges the generators. Remove this power. If the remaining number
of powers is even, also remove the last, which is of \(a\).
The remaining alternating product begins and ends with a power of \(B\).
It is a power of \(A_q\), possibly the zeroth. It is nonempty since
neither generator has finite order.
For \(k\) odd the first row of
\(W=B^{n_1} A_q^{n_2}\cdots B^{n_k}\) is
\((D_{k-1},D_k)\), as one sees by multiplying successively by the
two shears. Hence (iii) holds, with the stated strict bounds on the list.
Length one would require \(n_1=0\), and length three would require
\(1+qn_1n_2=1\). For \(q=0\) use \((1,1,1,1,-2)\) directly.
Equation~\eqref{co:change} proves (iii) implies (ii).

To see (ii) implies (i), we prove the more precise root estimate
\begin{equation}\label{co:root}
       |u|\le 2\cos \frac{\pi}{k+1}.
\end{equation}
Let \(v_i=|K_{i-1}(u)|\) for \(0\le i\le k+1\).
Then \(v_0=v_{k+1}=0,\ v_1=1\), and
\(|u|v_i\le v_{i-1}+v_{i+1}\), since \(|n_i|\ge1\).
Multiply by \(\sin(i\theta)>0\) for \(\theta=\pi/(k+1)\) and
\(1\le i\le k\), and sum. The sine addition formula gives
\[
 |u|\sum_i v_i\sin(i\theta)
    \le 2\cos\theta\sum_i v_i\sin(i\theta).
\]
The sum is positive. In particular \(|q|=|u|^2<4\).
\end{proof}

The exclusion of zero in the usual formulation of the group problem has
a simple reason. At zero the lower generator is the identity, so the marked
pair is dependent while the image group is infinite cyclic.
The equivalence with the other generalized Chebyshev tests of
\cite[Theorem A]{cjkl} follows for nonzero rational parameters by their
theorem. The additional normalization above gives an especially convenient
integer search. Enumerate lists in increasing order of positive weight and
test (iii) exactly. There are finitely many signed compositions at each
weight. The function \(\texttt{LU.Continuant.witness}\) terminates for
every input satisfying (i) and minimizes weight among lists passing
\emph{both} tests with the required odd length. This does not assert
minimal degree or minimal length of the associated group relation.

\begin{corollary}[Separation from the endpoints]\label{co:gap}
For every \(q\in\C\setminus\{0\}\) and every nonempty reduced relation,
\(r=\sigma(w)\) satisfies
\[
 r\ge6,\qquad |q|\le4\cos^2(\pi/r),\qquad (4-|q|)r^2\ge36 .
\]
In particular \(q_n=4-1/n^2\), \(n\ge1\), admits a relation and every
relation has at least \(6n\) syllables. Equality holds when \(n=1\).
\end{corollary}
\begin{proof}
Use the extracted list and \(k+1\le r\) in \eqref{co:root}.
Concavity gives \(\sin x\ge3x/\pi\) on \([0,\pi/6]\).
Thus \(4-|q|\ge4\sin^2(\pi/r)\ge36/r^2\).
For \(q=3\) the trace of \(A_3B^{-1}\) is \(-1\), so its cube is the
identity. This word has six syllables.
\end{proof}

\subsection{Recovering shortest words}

Let \(r(q)\) and \(\ell(q)\) be the least syllable and letter counts of
nonempty reduced relations for \(q\ne0\). We give them the value \(+\infty\)
when there is no relation. Define \(m(q)\) as the least length of a list
satisfying (ii), with the same convention. These definitions are independent
of the sign chosen for \(u\).

\begin{proposition}\label{co:short}
For a list of odd length \(k\ge5\), put
\(e=D((n_2,\ldots,n_{k-1});q)\). Minimize over the lists in (iii)
for which \(e\in\Z\setminus\{0\}\). Then for any nonzero complex parameter
\[
       r(q)=\min (k+1),\qquad
       \ell(q)=\min\bigl(\|\mathbf n\|_1+|e|\bigr).
\]
When \(m(q)<\infty\),
\[
   m(q)+1\le r(q)\le 4(m(q)+1).
\]
For rational \(q\) the upper bound improves to \(2(m(q)+1)\).
\end{proposition}

\begin{proof}
In (iii) the first row of \(W\) is \((1,0)\) and its lower left entry
is \(qe\), again by alternating multiplication. Thus \(W=A_q^e\)
whenever \(e\) is integral. Appending \(a^{-e}\) gives both upper
bounds in the minimum formulas. Conversely cyclically reduce a relation
and, if the first and last powers have the same generator, rotate and
combine them. This never increases either length. The result has even
syllable count, is still nonempty, and after a cyclic rotation has the form
\(W a^j\) with \(j\ne0\) and \(W\) beginning and ending with powers of
\(b\). Its list satisfies (iii) and \(e=-j\). This proves the formulas
by starting separately with a minimizer for each length.

For a list giving \(m(q)=k\), start its alternating word \(W\) at \(b\).
When \(k\) is odd, \(D_k=0\) says that \(W\) fixes \(0\). When \(k\) is
even, \(D_k=0\) says that \(W\) sends \(\infty\) to \(0\).
Accordingly let \(s=a\) or \(s=b\). Then \(WsW^{-1}\) evaluates to a
nonidentity lower unipotent \(L(c)\). The formal commutator of
\(WsW^{-1}\) with \(a\) is reduced at all junctions and has \(4(k+1)\)
syllables. For rational \(q\), write \(c/q=i/j\) with \(ij\ne0\).
The word \(Ws^j W^{-1} a^{-i}\) is a reduced relation with \(2(k+1)\)
syllables. The lower bound follows from extraction.
\end{proof}

For example, the list \((2,-1,1,-1,2)\) at \(q=5/2\) has
\(D_5=0,\ D_4=1\), but \(e=1/2\). The extra integrality condition in
the minimum formulas cannot be dropped just because the parameter is
rational. The commutator construction still applies.
\subsection{A degree obstruction from the trace}

Let \(M_w(T)\in\SL(\Z[T])\) be the generic matrix of a word, with
\(a\mapsto L(T)\), \(b\mapsto U(1)\). Here and below
\(L(t)=\left(\begin{smallmatrix}1&0\\t&1\end{smallmatrix}\right)\) and
\(U(t)=\left(\begin{smallmatrix}1&t\\0&1\end{smallmatrix}\right)\).

\begin{proposition}\label{tr:degree}
Suppose \(w\) is a nonempty reduced word involving both generator types
after cyclic reduction and combining its end syllables. Suppose also that
all entries of \(M_w-I\) are divisible in \(\Q[T]\) by a nonzero
polynomial \(P\) with \(P(0)\ne0\). Then
\[
                    \sigma(w)\ge4\deg P+2 .
\]
In particular a nonzero algebraic relation parameter of degree \(d\)
requires at least \(4d+2\) syllables in every relation. If \(q=s/t\)
in lowest terms is a nonzero rational relation parameter, the product
of the exponents of the cyclically combined relation is divisible by \(t^2\).
\end{proposition}
\begin{proof}
Conjugation and free reduction preserve trace. The cyclically combined
word has \(2h\le\sigma(w)\) syllables. Rotate to
\(a^{i_1}b^{j_1}\cdots a^{i_h}b^{j_h}\). In each pair the coefficient
of \(T\) is
\(\left(\begin{smallmatrix}0&0\\i_\nu&i_\nu j_\nu\end{smallmatrix}\right)\).
The trace of the product of these coefficients is
\(\prod_\nu i_\nu j_\nu\ne0\). Thus
\(\operatorname{tr}(M_w)-2\) has degree \(h\).
The identity
\(\operatorname{tr}(M_w)-2=-\det(M_w-I)\)
gives a factor \(P^2\), while evaluation at zero gives the independent
factor \(T\). This proves \(h\ge 2\deg P+1\).
For a relation at an algebraic number take its minimal polynomial.
For a rational number Gauss's lemma gives divisibility in \(\Z[T]\)
by \((tT-s)^2\), including the asserted divisibility of leading
coefficients.
\end{proof}

The degree bound is attained for infinitely many degrees. If \(p\) is
an odd prime, set \(q=2+2\cos(\pi/p)\). Its degree is \((p-1)/2\)
since it generates the maximal real subfield of the \(p\)th cyclotomic
field. The eigenvalues of \(A_qB^{-1}\) are \(-\exp(\pm\pi i/p)\).
Its \(p\)th power is \(I\), giving exactly \(2p=4d+2\) syllables.
This family also satisfies \(q=4\cos^2(\pi/(2p))\).
\section{Real deformations and the size of a forced subword}\label{yd:sec}

We consider questions (3) and (4) in \cite[Section 4]{yaari}.
Here \(A,B\) denote an arbitrary marked pair of real matrices.
A projective relation is a nonempty freely reduced word in \(a,b\)
whose value at \(A,B\) is \(I\) or \(-I\). We call a string of
letters alternating if its signs alternate. In a freely reduced
word this forces the generator types to alternate as well.
All subwords in the next theorem are taken in the given linear
word, without joining its two ends.

\begin{theorem}[A trace bound for alternating subwords]\label{yd:trace}
Let \(A,B\in\SL(\R)\) satisfy
\[
   \operatorname{tr} A\ge2,\qquad \operatorname{tr} B\ge2,\qquad
   \gamma=-\tfrac12\operatorname{tr}(AB^{-1})>-1 .
\]
If \(\gamma\ge1\), there is no projective relation. If \(-1<\gamma<1\),
put \(\phi=\arccos\gamma\). Every projective relation contains
an alternating subword of length at least
\[
                       \lceil 2\pi/\phi\rceil-1 .
\]
In particular it contains a subword
\((ab^{-1})^k\) or \((a^{-1}b)^k\) with
\(k\ge\lfloor\pi/\phi\rfloor-1\) whenever this bound is positive.
If all letters of that subword must be complete syllables of the
original word, one may use the bound \(\lfloor\pi/\phi\rfloor-2\).
\end{theorem}

The free range is classical. For its geometric interpretation use
the boundary traces of \(A,B^{-1},BA^{-1}\) in the three-holed
sphere description of \cite[Theorem 4.1.1]{goldmantrace}.
The argument below treats both sides of the trace threshold and
keeps track of individual letters.

\begin{proof}
\emph{A simultaneous choice of coordinates.}
Write \(a_1=\operatorname{tr}(A)/2\), \(a_2=\operatorname{tr}(B)/2\),
\(X=A-a_1 I\), \(Y=B-a_2 I\), and \(w=a_1a_2+\gamma\).
Then \(X^2=(a_1^2-1)I\), \(Y^2=(a_2^2-1)I\), and
\(XY+YX=2wI\). Indeed the last scalar is
\(\operatorname{tr}(XY)\), by the trace-zero identity in dimension
two. We have
\[
     w>a_1a_2-1\ge \sqrt{(a_1^2-1)(a_2^2-1)},
\]
the second inequality following by squaring. The matrix \(XY-wI\)
anticommutes with \(X,Y\) and squares to
\((w^2-(a_1^2-1)(a_2^2-1))I\).
Order its two real eigenlines with the positive eigenvalue first.
In this basis \(X,Y\) are off-diagonal. The first diagonal entry
of \(XY\) is strictly positive and is at least the second.
Changing the sign of a basis vector if necessary gives
\[
       A=\begin{pmatrix}a_1&b_1\\c_1&a_1\end{pmatrix},\qquad
       B=\begin{pmatrix}a_2&c_2\\b_2&a_2\end{pmatrix},
       \qquad b_i>0,\quad c_i\ge0,\quad b_1 b_2\ge c_1 c_2 .
\]
Here \(b_i c_i=a_i^2-1\). Consequently
\[
       \Delta=a_1a_2-c_1c_2\ge1,
\]
since \(\sqrt{(1+b_1c_1)(1+b_2c_2)}
\ge1+\sqrt{b_1b_2c_1c_2}\).

\emph{One letter at a time.}
Read the word from right to left, applying its matrices to a column
\((u,v)^{\mathsf T}\). Start with \((0,1)^{\mathsf T}\) if the first
matrix applied is \(A^{\pm1}\), and \((1,0)^{\mathsf T}\) otherwise.
Record \(v/u\) after a letter of type \(1\) and \(u/v\) after one
of type \(2\), corresponding to \(A,B\) respectively. The first
recorded ratio has the sign of the letter and modulus \(a_i/b_i\).

Suppose the current ratio has the sign of the last letter applied
and modulus \(s>0\). For a new letter of the same sign and type \(i\),
the new ratio retains its sign and has modulus
\[
     \frac{c_i+a_i s}{a_i+b_i s}\quad\text{for the same generator},
     \qquad
     \frac{a_i+c_i s}{b_i+a_i s}\quad\text{for the other generator}.
\]
Both are positive and at most \(a_i/b_i\). A change of sign in a
reduced word requires a change of generator. In that case the
new ratio has the new sign, with modulus
\[
       g_i(s)=\frac{a_i-c_i s}{b_i-a_i s},
       \qquad 0\le s<b_i/a_i .
\]
On this interval the numerator is positive and \(g_i\) is increasing,
since \(a_i^2-b_i c_i=1\).

Thus each maximal alternating string can be bounded separately,
starting at zero and applying the corresponding \(g_i\)'s, with
\(g_i(0)=a_i/b_i\). This comparison holds for as long as all the
denominators of the comparison orbit are positive. Indeed the first
letter of each string gives the bound just proved for unchanged sign
or the initial value. Monotonicity then gives the comparison at each
subsequent letter, including strict positivity of its denominator.

\emph{The comparison orbit.}
Represent \(g_i\) by
\[
 T_i=\begin{pmatrix}-c_i&a_i\\-a_i&b_i\end{pmatrix}\in\SL(\R).
\]
For a string beginning with type \(i\) in the order of application,
write \(j\) for the other type and \(P=T_jT_i\).
We have \(\operatorname{tr}P=2\gamma\).
Let \(S_0=0,\ S_1=1,\ S_{m+1}=2\gamma S_m-S_{m-1}\).
Starting at \((0,1)^{\mathsf T}\), let \(d_l\) be the second
coordinate after \(l\) successive transformations of alternating types.
Cayley--Hamilton gives
\begin{equation}\label{yd:den}
 d_{2m}=S_{m+1}+\Delta S_m,\qquad
 d_{2m+1}=b_i S_{m+1}+c_j S_m .
\end{equation}
In fact \(P_{22}=2\gamma+\Delta\) and
\((T_iP)_{22}=2\gamma b_i+c_j\), giving both initial pairs.
The scalar denominators along the orbit are \(d_l/d_{l-1}\)
as long as the preceding coordinates are positive.

If \(\gamma\ge1\), the \(S_m\) are positive for \(m>0\) and
\eqref{yd:den} stays positive indefinitely. Otherwise
\(S_m=\sin(m\phi)/\sin\phi\).
For \(l+1<2\pi/\phi\) the odd case in \eqref{yd:den} is positive
directly. In the even case use \(\Delta\ge1\) and
\[
  S_{m+1}+S_m
    =\frac{2\sin((m+1/2)\phi)\cos(\phi/2)}{\sin\phi}>0.
\]
If all alternating strings stayed in this range, the final vector
would have two nonzero coordinates and could not lie on its starting
axis. This proves the length bound and the free case.
Reading back in the original direction preserves alternation.
Among \(2\lfloor\pi/\phi\rfloor-1\) consecutive alternating letters,
one can begin at an \(a\)-letter and take the stated number of pairs.
Only the two outer letters can belong to longer syllables, giving
the last assertion.
\end{proof}

\subsection{Yaari's hyperbolic example and sharpness}

For the deformation in \cite[Section 4, question (3)]{yaari}, take
\[
 A'_\lambda=\begin{pmatrix}1+2\lambda&2\\\lambda&1\end{pmatrix},
       \qquad B_2=\begin{pmatrix}1&0\\2&1\end{pmatrix}.
\]
Here \(\gamma=1-\lambda\). For \(0<\lambda<1\) every projective
relation contains one of the two indicated subwords with
\begin{equation}\label{yd:lambda}
  k\ \ge\ \left\lfloor\frac{\pi}{\arccos(1-\lambda)}\right\rfloor-1
         =\frac{\pi}{\sqrt{2\lambda}}+O(1)
         \qquad(\lambda\downarrow0).
\end{equation}
This also explains the role of the nonelliptic trace hypotheses.
For instance \(U(2)L(-\lambda)\) tends to \(U(2)\) as
\(\lambda\downarrow0\), yet it has finite order at
\(\lambda=1-\cos(2\pi/m)\) for integers \(m\ge3\), giving a relation
with a single syllable.

The leading constant in \eqref{yd:lambda} is optimal.
Set \(\lambda_m=1-\cos(\pi/m)\) for odd \(m\ge3\). The matrix
\(A'_{\lambda_m}B_2^{-1}\) has eigenvalues \(-e^{\pm i\pi/m}\),
so \((A'_{\lambda_m}B_2^{-1})^m=I\).
In fact the linear word \((b^{-1}a)^m\) has largest aligned
power of the specified form exactly \(m-1\).
For the original parabolic pair \(U(\lambda),B_2\), the analogous
sequence is \(\lambda=1+\cos(\pi/m)\).

\subsection{The whole kernel at the special angles}

\begin{corollary}\label{yd:kernel}
Under the hypotheses of Theorem~\ref{yd:trace}, suppose
\(\gamma=\cos(\pi/m)\) for an integer \(m\ge2\). Put \(x=ab^{-1}\).
Every projective relation contains a contiguous cyclic permutation
of \(x^m\) or \(x^{-m}\). The projective image has presentation
\[
                 \langle x,b\mid x^m=1\rangle \simeq C_m*\Z .
\]
For odd \(m\) the special linear image has the same presentation.
For even \(m\) its presentation is
\[
                 \langle x,b\mid x^{2m}=1,\ [x^m,b]=1\rangle .
\]
The shortest syllable count and shortest letter count for relations
equal to \(I\), in the original marking \(a,b\), are respectively
\((2m,2m)\) for odd \(m\) and \((4m-2,4m)\) for even \(m\).
\end{corollary}
\begin{proof}
The value of \(x^m\) is \((-1)^{m+1}I\) by its eigenvalues.
The theorem supplies \(2m-1\) consecutive alternating letters \(T\).
Let \(t\) be the single letter completing \(Tt\) to a cyclic
permutation of \(x^m\) or \(x^{-m}\).

Suppose that a shortest counterexample to the full subword assertion
has been chosen. Neither neighbor of \(T\), if present, is \(t\),
since that would complete a block of \(2m\) alternating letters.
Hence replacing \(T\) by \(t^{-1}\) leaves a shorter, nonempty
freely reduced projective relation. There is no alternating pair
through the new letter. Indeed the required neighbor would be
the inverse of an endpoint of \(T\), contrary to reduction of the
old word. Any full alternating block in the shorter word was
therefore already present in the original one, a contradiction.

Deleting a full block and freely reducing now proves by induction
that the projective kernel is normally generated by \(x^m\).
The change from \(a,b\) to \(x,b\) is invertible. This proves the
projective and odd cases. For even \(m\), the two asserted relators
hold, and the quotient of the displayed group by its central element
\(x^m\) is the projective image. The central element has order at
most two and maps to \(-I\), proving injectivity into the special
linear image.

For odd \(m\) the full block itself realizes both minima.
For even \(m\), deleting one full block from a relation equal to \(I\)
leaves a word evaluating to \(-I\). After free reduction it still
contains a full block. Consequently the original length is at least
\(4m\), and the original syllable count is at least \(4m-2\), since
at most two syllable junctions meet the deleted block. Both bounds
are attained by rotating the initial \(a\) to the end in
\((ab^{-1})^m(b^{-1}a)^m\).
\end{proof}

\subsection{No uniform positive proportion for arbitrary relations}

Question (4) in \cite[Section 4]{yaari} asks how much of a relation
a forced subword can occupy. For unrestricted relations both the
syllable and letter proportions can tend to zero, even for cyclically
reduced words that are not proper powers in the free group.
This holds for either of the subword types there, since both require
each successive letter to change generator.

In fact take any marked pair admitting a nonempty reduced relation.
We can choose a cyclically reduced relation \(R\) starting with
\(a^r\) and ending with \(b^s\), where \(r,s\ne0\), by rotating
and combining powers. If cyclic reduction gives only a power of
one generator, take its commutator with the other first.
Choose \(i\ne0,-r\) and let
\[
 R_2=a^i R a^{-i},\qquad R_1=b^j R b^{-j}.
\]
Choose \(j\) with the sign of \(s\) and modulus larger than
\(|s|+2\) and every exponent modulus in \(R,R_2\). Combine the
adjacent powers in \(R_1,R_2\). Then \(R_1\) begins and ends in
type \(b\), and \(R_2\) begins and ends in type \(a\). For \(N\ge1\)
the words
\[
        W_N=R_1 T_N R_2 T_N^{-1},\qquad T_N=(a^2 b^2)^N
\]
are cyclically reduced relations. Their unique longest cyclic
syllable is the initial \(b^j\), precluding any proper power.
Every string changing generator at each letter has length at most
\(\max(\sigma(R_1),\sigma(R_2))+2\), even on the cyclic word.
Indeed such a string meets at most two letters within a padding
block and can extend from an \(R_i\) into that block by at most
one letter. Meanwhile \(\sigma(W_N)=4N+O(1)\) and
\(|W_N|=8N+O(1)\). This proves the claim for each fixed pair,
and \(N\) can also be chosen separately along any sequence of
pairs admitting relations. The argument leaves open possible
proportion estimates under additional minimality requirements.
\section{Complex parameters and commutator subwords}\label{yc:sec}

Return to the parabolic pair \(A_q=L(q),B=U(1)\), with
\(0\ne q\in\C\). We again allow projective relations, of value
\(\pm I\). For these, the extraction in Theorem~\ref{co:iff}
still gives an odd list with terminal continuant zero. Indeed
the remaining product after removing the outer powers is now a
signed power of the lower shear, which still has zero upper right
entry. A single syllable cannot be a projective relation. The list
consists of whole consecutive syllables, with generator types
possibly exchanged. For a cyclically combined relation of \(r\)
syllables we can delete any one syllable and obtain a list of
length \(r-1\) this way.

Fix \(\tau^2=q\). Write
\[
    \Lambda=|\operatorname{Re}\tau|+|\operatorname{Im}\tau|
        =\sqrt{|q|+|\operatorname{Im}q|},
           \qquad h=|\operatorname{Im}q| .
\]

\begin{theorem}[Complex length and run bounds]\label{yc:bounds}
If \(K_k(i\tau)=0\) for a list of nonzero integers, then
\begin{equation}\label{yc:two}
 \Lambda\le 2\cos\frac{\pi}{k+1},\qquad
 h\le 2\cos\frac{\pi}{\lfloor k/2\rfloor+1}.
\end{equation}
The following table gives lower bounds for lengths \(L\) of
consecutive runs of digits of modulus one. In each row a run
satisfying the indicated sign condition has length at least
\(\lfloor\pi/\arccos(\lambda/2)\rfloor-2\), with a zero bound
understood as vacuous.
\[
\begin{array}{ll}
\toprule
  \lambda &\text{Sign condition}\\
\midrule
 \Lambda &\text{None}\\
 |\operatorname{Re}\tau| &\text{Alternating signs}\\
 |\operatorname{Im}\tau| &\text{Constant sign}\\
\bottomrule
\end{array}
\]
In particular every projective relation with \(r\) syllables satisfies
\[
 |q|+|\operatorname{Im}q|\le4\cos^2(\pi/r),\qquad
 |\operatorname{Im}q|\le 2\cos(2\pi/r).
\]
\end{theorem}

The limiting inequality \(|q|+|\operatorname{Im}q|<4\) for a
relation agrees with the classical \(T\)-Schottky boundary.
In the parameter of Gilman \cite[Theorem 5.2]{gilmanparabolic},
one takes \(x+iy=q/2\), since
\(\operatorname{tr}[A_q,B]-2=q^2\).
The displayed strict inequality is \(|y|<1-x^2/4\).
The finite-length estimates above use only path recurrences.

\begin{proof}
For \(1\le j\le k\), set
\[
 d_j=(-1)^{j-1} n_j,\qquad a_j=|n_j|,\qquad
 \epsilon_j=\operatorname{sgn}d_j,\qquad
 z_j=\begin{cases}
 K_{j-1}(i\tau)&j\text{ odd},\\
 K_{j-1}(i\tau)/i&j\text{ even}.
 \end{cases}
\]
Use \(z_0=z_{k+1}=0\) and write \(Y_j=|z_j|\).
The signed path equation is
\[
       \tau d_j z_j=z_{j-1}+z_{j+1}.
\]
Here \(k\ge2\) and \(z_1,z_2\ne0\).
Multiply by \(\epsilon_j\overline{z_j}\) and sum. The contribution
of an edge \(j,j+1\) on the right is
\[
  \epsilon_j\overline{z_j}z_{j+1}
    +\epsilon_{j+1}\overline{z_{j+1}}z_j .
\]
It is real for equal signs \(\epsilon\), purely imaginary for
opposite signs, and has modulus at most \(2Y_jY_{j+1}\).
Consequently each row of the table gives
\begin{equation}\label{yc:edge}
       \lambda\sum_j a_jY_j^2
         \le 2\sum_{j\in J}Y_jY_{j+1},
\end{equation}
where \(J\) consists respectively of all edges, edges with
\(n_jn_{j+1}<0\), or edges with \(n_jn_{j+1}>0\).

On \(l\) consecutive vertices the path quadratic form satisfies
\[
 2\sum_{j<l} x_jx_{j+1}\le
             2\cos(\pi/(l+1))\sum_{j=1}^l x_j^2.
\]
This follows by using the positive sine vector with entries
\(v_j=\sin(j\pi/(l+1))\) and summing
\(2x_jx_{j+1}\le x_j^2 v_{j+1}/v_j+x_{j+1}^2 v_j/v_{j+1}\).
Thus \eqref{yc:edge} first gives the bound for \(\Lambda\).
For a run estimate use just the edges in \(J\), and split each
vertex with \(a_j\ge2\) into two copies of value \(Y_j\), one
for each side, with no edge between the copies. The sum of squares
of the resulting entries is at most \(\sum_j a_jY_j^2\).
If \(L\) is the longest run in the given row, each resulting path
has at most \(L+2\) vertices, since all its interior vertices
have unit digits. There is a component containing a copy of the
first vertex with at most \(L+1\) vertices. If that vertex splits,
take its isolated copy. Since \(Y_1=1\),
we obtain the strict inequality
\(\lambda<2\cos(\pi/(L+3))\), giving the stated bound.

Apply the signed path equation twice. The neighbors at distance
two are now joined through a middle vertex \(j\) with coefficient
\(1/d_j\). More explicitly,
\[
   qd_i z_i=\sum_{\substack{1\le j\le k\\ |j-i|=1}}
                     \frac{z_{j-1}+z_{j+1}}{d_j}.
\]
Multiply by \(\epsilon_i\overline{z_i}\) and sum separately on each
parity class \(P\). The diagonal terms are real. Taking imaginary
parts gives
\begin{equation}\label{yc:stride}
  h\sum_{i\in P} a_iY_i^2
   \le 2\sum_{\substack{2\le j\le k-1\\j-1\in P}}
                            \eta_jY_{j-1}Y_{j+1},\qquad
 \eta_j=\begin{cases}
  1/a_j & n_{j-1}n_{j+1}<0,\\
  0 & n_{j-1}n_{j+1}>0.
 \end{cases}
\end{equation}
Both parity vectors are nonzero. The shorter path has
\(\lfloor k/2\rfloor\) vertices, proving \eqref{yc:two}.
For a relation, reduce cyclically and combine the end syllables
if needed. The resulting count \(r_0\le r\) is even, so apply
\eqref{yc:two} with \(k=r_0-1\).
\end{proof}

\subsection{A forced period of four near the imaginary endpoints}

For \(q\to\pm2i\), the unit-syllable conclusion of
\cite[Theorem 1.2 and Corollary 1.3]{yaari} admits a sign refinement.
We take \([a,b]=aba^{-1}b^{-1}\).

\begin{theorem}\label{yc:comm}
Suppose \(4/3\le h<2\) and let
\(\omega=\arccos(h/2)\). Any list with \(K_k(i\tau)=0\) has a
contiguous string of at least
\begin{equation}\label{yc:period}
                    2\lceil\pi/\omega\rceil-17
\end{equation}
unit digits satisfying \(n_{j+2}=-n_j\) within the string, whenever
the bound is positive. Consequently any projective relation has
a linear subword of at least this length in complete syllables
following the periodic pattern of a cyclic permutation of
\([a,b]\) or its inverse.
\end{theorem}

\begin{proof}
Call an interior index \(j\) bad when \(\eta_j<1\).
Put \(M=\sum_i Y_i^2\) and \(H=Y_1^2+Y_2^2+Y_{k-1}^2+Y_k^2\).
Summing \eqref{yc:stride} over the two parities yields
\begin{equation}\label{yc:energy}
 (2-h)M\ge H+\sum_{j=2}^{k-1} E_j,\qquad
 E_j=Y_{j-1}^2+Y_{j+1}^2-2\eta_j Y_{j-1}Y_{j+1}.
\end{equation}
For a good index this is \((Y_{j-1}-Y_{j+1})^2\).
At a bad index we claim
\begin{equation}\label{yc:boundary}
    E_j\ge\tfrac14(Y_{j-1}^2+2Y_j^2+Y_{j+1}^2).
\end{equation}
Indeed let \(U=Y_{j-1}^2+Y_{j+1}^2\).
The original equation gives
\(Y_j^2\le 2U/(|q|a_j^2)\).
If \(\eta_j=0\), use \(E_j=U\) and \(|q|\ge4/3\).
Otherwise \(a_j\ge2\), so \(E_j\ge U/2\) and
\(2Y_j^2\le U/|q|\le U\).

Cut the list at all bad indices, including \(1,k\) as outer cuts.
For each pair of consecutive cuts \(l<r\), take both parity
strings on the closed interval \([l,r]\). Thus an interior cut
vertex occurs twice. Let \(D\) be the largest difference \(r-l\).
Each string has at most \(\lfloor D/2\rfloor+1\) entries.
The squared successive differences within all these strings
are precisely the good-index energies. The sum of squares of their
endpoints, counting both ends of a singleton, is
\[
        H+\sum_{j\ \mathrm{bad}}
                    (Y_{j-1}^2+2Y_j^2+Y_{j+1}^2).
\]
At both ends of each string continue linearly to zero in four
steps. This adds three entries per end and contributes one quarter
of the endpoint square to the sum of squared differences.
By \eqref{yc:energy} and \eqref{yc:boundary} the total energy of
the extended strings, including their edges to zero, is at most
\((2-h)M\). Their total squared norm is at least \(M\).

The path inequality in the preceding proof bounds the energy
of a string of \(n\) entries with zero boundary values below by
\((2-2\cos(\pi/(n+1)))\) times its squared norm. Here
\(n\le\lfloor D/2\rfloor+7\), so
\[
           h\le2\cos\frac{\pi}{\lfloor D/2\rfloor+8}.
\]
The \(D-1\) interior entries of a longest interval are all good.
They are units, and two entries at distance two have opposite signs.
This gives \eqref{yc:period}. The extraction at the beginning of
this section preserves a genuine linear subword.
\end{proof}

The projective presentation in the next corollary is the even Heckoid
presentation for \(G(1/2;m)\), known for all integers \(m\ge2\).
See Chesebro \cite[Example 7.47]{chesebro}, whose generators are
\(U_0^{-1}=U(1)\) and \(W_0=L(-1/z)\) at
\(z=(i/2)\sec(\pi/(2m))\), giving \(-1/z=q_m\).
The reversed generator order inverts the commutator and preserves
its normal closure.
The argument here recovers the presentation for \(m\ge9\) by direct
word shortening and gives the exact projective syllable minimum
for every \(m\ge2\).

\begin{corollary}\label{yc:sharp}
For an integer \(m\ge2\), put \(q_m=2i\cos(\pi/(2m))\).
The shortest projective relation at \(q_m\) has \(4m\) syllables.
For odd \(m\) this is also the least syllable count for relations
equal to \(I\). Thus the leading term in \eqref{yc:period} is sharp.

For \(m\ge9\) the projective image has presentation
\[
                 \langle a,b\mid [a,b]^m=1\rangle .
\]
The special linear image has the same presentation for odd \(m\).
For even \(m\ge10\) it is given by adjoining a central involution
\(z\) and imposing \([a,b]^m=z\).
\end{corollary}
\begin{proof}
The commutator has trace \(2+q_m^2=-2\cos(\pi/m)\), so its \(m\)-th
power is \((-1)^{m+1}I\). The syllable lower bound follows from
Theorem~\ref{yc:bounds}. If \(m\ge9\), Theorem~\ref{yc:comm} gives
a subword of length at least \(4m-17>2m\) following the cyclic
commutator pattern. Take \(2m+1\) letters of it and complete
them to a cyclic permutation of \([a,b]^{\pm m}\).
Replacing the chosen letters by the inverse of the complementary
\(2m-1\) letters shortens the word and preserves its projective
value. Induction on length proves the projective presentation.
The remaining claims follow since the central element has order
at most two in the given presentation and maps to \(-I\) in the
even case.
\end{proof}

\subsection{The shortest relation in the special linear group}

The central sign changes the answer for even orders. The following
argument uses the known projective presentation for small \(m\) and
only Corollary~\ref{yc:sharp} for \(m\ge9\).

\begin{theorem}\label{yc:even}
At \(q=\pm 2i\cos(\pi/(2m))\), the minimum syllable count and the
minimum letter length of a nontrivial word of value \(I\) are
\[
\begin{array}{c@{\qquad}cc}
\toprule
 &\text{Syllables}&\text{Letters}\\
\midrule
 m\ge 3\text{ odd}&4m&4m\\
 m\ge 2\text{ even}&8m-4&8m-2\\
\bottomrule
\end{array}
\]
Both minima are attained by the same word in each case.
\end{theorem}
\begin{proof}
It suffices to treat the positive imaginary sign. Write
\(R=aba^{-1}b^{-1}\). The odd case follows from \(R^m\) and
Corollary~\ref{yc:sharp}. Suppose \(m\) is even and consider a
nonempty freely reduced word of value \(I\). We may cyclically
reduce and combine its end syllables without increasing either count.

Take a minimal-area planar van Kampen diagram over
\(\langle a,b\mid R^m\rangle\) for this boundary word, using
the projective presentation. We allow cut vertices and bridges.
We use the usual diagram lemma and reduction of cancelling pairs
\cite[Ch.~V]{lyndonschupp}. There are \(F>0\) bounded faces since
the word is freely nontrivial. The boundary label is a product of
\(F\) conjugates of \(R^{\pm m}\) in the free group. Each maps
to \(-I\), hence \(F\) is even and \(F\ge2\).

At every interior vertex the incident edge types alternate between
the generators, so the valence is even. Valence two is impossible.
Indeed a two-letter segment specifies a unique cyclic label word of
\(R^{\pm m}\), allowing starting positions four steps apart. The faces on opposite sides of a two-edge path
through that vertex would therefore cancel. They cannot be the same
face, since a cyclic reading of \(R^m\) or of \(R^{-m}\) never
contains both a two-letter segment and its inverse. Every interior
vertex consequently has valence at least four. A vertex of valence
one on the boundary would contradict cyclic reduction.

At a vertex \(v\) count bounded-face corners \(f_v\), exterior
corners \(b_v\), and exterior corners at which the generator changes
\(c_v\), always with multiplicity. The valence is \(d_v=f_v+b_v\).
We have
\[
                  c_v\ \ge\ f_v-2(d_v-2)=4-2b_v-f_v .
\]
For an interior vertex the right side is nonpositive. On the
boundary it is positive only if \(b_v=f_v=1\), in which case the
bounded face forces a change at the exterior corner. Now
\(\sum_v f_v=4mF\), and Euler's formula gives
\(\sum_v(d_v-2)=2(F-1)\). Thus the cyclic syllable count is at least
\[
                 \sum_v c_v\ \ge\ 4mF-4(F-1)\ \ge\ 8m-4 .
\]
If the letter length were \(8m-4\), all inequalities would be
equalities and \(c_v=b_v\) everywhere. Local equality would force
\(b_v=f_v=1\) at every boundary vertex. The exterior walk would
then be a cycle of valence-two vertices, leaving no edge by which
the connected graph could meet any other vertex. This gives only
one bounded face, a contradiction. Both exponent sums vanish by
the presentation, so the letter length is even and at least \(8m-2\).

Finally the word
\[
                  R^m\bigl(b a^{-1} b^{-1} a\bigr)^m
\]
has value \(I\), since the second factor is a cyclic shift of
\(R^m\). One \(b^{-1}b\) pair cancels, then two adjacent
\(a^{-1}\)'s and two cyclically adjacent \(a\)'s combine.
After rotating to start at a syllable boundary there are
\(8m-4\) syllables and \(8m-2\) letters, as claimed.
\end{proof}

The program \texttt{scripts/angles.py} checks the central signs and
the attaining words here and in Corollary~\ref{yd:kernel} for
\(2\le m\le24\), reducing integer polynomials without floating point.
\section{Alternating runs and a midpoint bound}\label{ru:sec}

Yaari proves that long alternating subwords are forced as the parameter
approaches \(4\), including an explicit estimate on the real line
\cite[Theorems 1.2 and 1.4]{yaari}. In the real case his parameter
pair \((\lambda,2)\) corresponds to \(q=2\lambda\). We give a direct
continuant estimate and exploit the arithmetic of an exponent halfway
around a cyclic relation.

For \(0<|q|<4\) write
\[
   \rho=\sqrt{|q|}=2\cos\theta,\qquad
   0<\theta<\pi/2,\qquad N=\lfloor\pi/\theta\rfloor .
\]
If \(|q|\) is rational and nonintegral, then \(\theta/\pi\) is
irrational. Otherwise \(2\cos(2\theta)=|q|-2\) would be a rational
algebraic integer.

\begin{proposition}[Forced unit run]\label{ru:units}
Let \(1<q<4\) be real with \(\pi/\theta\) nonintegral.
If \(u^2=-q\) and \(K_k(u)=0\), the list contains
\(N-2\) consecutive entries alternating between \(1\) and \(-1\).
In particular every reduced relation has such a sublist of exponents.
For \(-4<q<-1\) under the same angle condition the corresponding
entries have a common sign.
\end{proposition}
\begin{proof}
For positive \(q\) set \(v=1/q\) and start at \(x_0=0\). Until a pole,
\[
       x_j=\frac{v}{n_j+x_{j-1}}=-\frac{K_{j-1}(u)}{uK_j(u)} .
\]
For \(f(x)=v/(1-x)\) the sine addition formula gives
\begin{equation}\label{ru:iter}
     z_j=f^j(0)=\frac{\sin(j\theta)}{\rho\sin((j+1)\theta)},
     \qquad 0\le j\le N-1 .
\end{equation}
In particular \(z_j<1\) up to \(j=N-2\), since the sign of
\(1-z_j\) is then the sign of \(\sin((j+2)\theta)\).
The first \(z_j>1\) occurs at \(j=N-1\).

As long as \(|x_{j-1}|<1\), the sign of \(x_j\) is that of \(n_j\).
At the first digit, at a digit of modulus at least two or at a digit
of the same sign as its predecessor, \(|x_j|\le v=z_1\).
Each other step applies \(f\) to the absolute value. If there were
no indicated run, at most \(N-3\) such successive steps could follow
a bound by \(z_1\). Monotonicity of \(f\) below one would keep
all \(|x_j|\le z_{N-2}<1\), precluding a pole. The extraction
in Theorem~\ref{co:iff} yields the assertion for relations.
Changing the signs of the even digits converts \(D_j(-q)\) into
\(D_j(q)\), giving the negative case.
\end{proof}

\begin{theorem}[Midpoint bound]\label{ru:mid}
Let \(q\in\C\) with \(0<|q|<4\). Suppose a cyclically reduced relation
with its end powers combined has \(2h\) syllables and an exponent of
modulus \(D\ge2\). Then
\begin{equation}\label{ru:angle}
     h\theta\ \ge\ \pi-\arctan\!\left(\frac{\tan\theta}{D-1}\right).
\end{equation}
If \(q\) is a nonintegral rational number with reduced denominator \(t\)
and \(p\) is the largest prime factor of \(t\), then
\[
  r(q)\ \ge\
  2\left\lceil\frac{\pi-\arctan(\tan\theta/(p-1))}{\theta}\right\rceil
  \ \ge\ 2N .
\]
Consequently \(r(4-1/n^2)\ge12n\) for \(n\ge2\), and
\(\liminf_{n\to\infty} r(4-1/n^2)/n\ge4\pi\).
\end{theorem}
\begin{proof}
By cyclic rotation and, if necessary, interchanging the generators,
delete the syllable opposite the specified one. The remaining list of
length \(2h-1\) has a zero continuant, with \(|n_h|=D\).
Set \(y_i=|K_{i-1}(u)|\), where \(u^2=-q\), for \(0\le i\le2h\).
Then \(y_0=y_{2h}=0\), \(y_1=1\), and
\[
   \rho\,|n_i|y_i\le y_{i-1}+y_{i+1}.
\]
We may suppose \(h\theta<\pi\). Multiply the inequalities by the
positive weights \(\sin(\min(i,2h-i)\theta)\) at the interior sites.
Use \(|n_i|\ge1\) off the midpoint. After summation the sine
recurrence cancels all terms except
\[
  \bigl(D\rho\sin(h\theta)-2\sin((h-1)\theta)\bigr)y_h\le0 .
\]
If \(y_h=0\), all weighted inequalities must be equalities, so its
neighbors vanish and induction contradicts \(y_1=1\).
Divide by \(2y_h\sin(h\theta)\sin\theta\) to obtain
\(\cot(h\theta)\le-(D-1)\cot\theta\), as asserted.

For nonintegral rational \(q\), Proposition~\ref{tr:degree} supplies
a syllable with \(D\ge p\). The angle on the right of
\eqref{ru:angle} is at least \(\pi-\theta\), and \(\pi/\theta\)
is nonintegral. Finally \(\theta=\arcsin(1/(2n))\) in the displayed
family. Convexity gives \(\theta\le\arcsin(1/2)/n=\pi/(6n)\), and
\(n\theta\to1/2\).
\end{proof}

\subsection{An exact test using two halves}\label{ru:arms}

The same midpoint also allows a small rational computation. We give
details so that the exclusions in Table~\ref{ru:table} can be checked
independently. Throughout this computation \(q=s/t>1\) is in lowest
terms and nonintegral, \(v=t/s\), and \(p\) is as above. Put
\[
 \Phi_{-1}=0,\qquad \Phi_0=1,\qquad
 \Phi_j=n_j \Phi_{j-1}+v \Phi_{j-2},\qquad
 x_j=v \Phi_{j-1}/\Phi_j .
\]
Thus \(D_j=q^{\lfloor j/2\rfloor} \Phi_j\).
For a list \(\alpha\) write \(\Phi(\alpha),x(\alpha)\) for the final
values, and \(\alpha^*\) for the reversed list.
Delete the syllable opposite one with exponent \(c\) divisible by \(p\)
in a cyclic relation. Write the resulting list as
\(\alpha,c,\beta^*\), with each arm of length \(k=h-1\).
If neither arm has zero \(\Phi\), then
\begin{equation}\label{ru:glue}
       x(\alpha)+x(\beta)=-c,\qquad \Phi(\beta)=(-1)^k \Phi(\alpha).
\end{equation}
Indeed the full \(\Phi\) equals
\(\Phi(\alpha)\Phi(\beta)(c+x(\alpha)+x(\beta))\).
To see both identities, the product of the matrices
\(\left(\begin{smallmatrix}n_i&v\\1&0\end{smallmatrix}\right)\)
in list order has top row \((\Phi_j,v\Phi_{j-1})\).
The first column for \(\beta^*\) is
\((\Phi(\beta),\Phi_{k-1}(\beta))^{\mathsf T}\), by transposition and
diagonal conjugation. The top row through the central digit is
\(\Phi(\alpha)(-x(\beta),v)\) when the full \(\Phi\) vanishes.
Using determinant \((-v)^k\) for the last \(k\) factors gives
\(D_{2k}=(-1)^k\Phi(\alpha)/\Phi(\beta)\). This must equal one.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
\(q\)&\(p\)&\(N\)&Bound from \eqref{ru:angle}&First \(k\)&Arms&Bound on \(r(q)\)\\
\midrule
\(51/13\)&13&22&46&24&7&52\\
\(67/17\)&17&25&52&26&3&56\\
\(74/19\)&19&19&40&20&15&44\\
\(75/19\)&19&27&56&27&1&58\\
\(83/21\)&7&28&58&29&3&62\\
\(87/22\)&11&29&60&29&1&62\\
\midrule
\(41/13\)&13&6&14&7&3&16\\
\(5/2\)&2&4&8&3&1&10\\
\bottomrule
\end{tabular}
\caption{Lower bounds by exact arithmetic. The first six inputs occur
in the introduction to \cite{cjkl}. The arm count includes all lists
at the first length \(k\) with \(x_k\ge p/2\). The last two final
bounds are attained.}\label{ru:table}
\end{table}

Here is the finite verification in \texttt{scripts/examples.py}.
The recurrence \eqref{ru:iter} computes \(N\) without rounding.
The angle bound is \(2N\) if \(2z_{N-1}\ge p\), and \(2N+2\)
otherwise, by the midpoint inequality at \(h=N\).
To check shorter arms use the caps \(|x_j|\le C_j=z_j\)
while \(z_j<p/2\) in \eqref{ru:iter}. These follow by induction
since all earlier \(z_i<1\). After these caps, test each successive
length for the first occurrence of \(x_k\ge p/2\) or a pole.
Negating all digits reverses the sign of \(x_k\), so a failed test
gives the new cap \(C_k=p/2\) with strict inequality.

Start the test with \(0\le n_k+x_{k-1}\le 2v/p\).
For an interval \(L\le x_j\le U\) at an earlier step intersect with
\([-C_j,C_j]\). Discard an empty interval. When \(j>0\), an interval
containing zero would already give a shorter qualifying suffix, by
starting the remaining recurrence at zero. The program checks this
never occurs. Otherwise enumerate the nonzero integers in
\[
        [v/U-C_{j-1},\ v/L+C_{j-1}]
\]
and continue with \([v/U-n_j,v/L-n_j]\). At depth zero check
\(x_0=0\). This exhausts the relevant arms, including any pole,
and no pole occurs for the lengths used.

Equation~\eqref{ru:glue} requires at least one arm with
\(|x|\ge p/2\), so all smaller lengths are excluded. At the first
successful length, exchange the arms or negate all exponents as
needed to assume \(x=x(\alpha)\ge p/2\). Let \(M\) be the greatest
qualifying \(x\). Try all nonzero multiples \(jp\) with
\(|jp-x|\le M\) and put \(y=jp-x\). For the second arm start with
\((\Phi_k,\Phi_{k-1})=(Q,Qy/v)\), where \(Q=(-1)^k \Phi(\alpha)\).
Discard \(y=0\). Recover the preceding entries by trying
\[
 \left|n_i-\frac{\Phi_i}{\Phi_{i-1}}\right|\le C_{i-1},\qquad
 \Phi_{i-2}=(\Phi_i-n_i \Phi_{i-1})/v .
\]
Up to index zero all required \(\Phi\)'s are nonzero and the denominator
of \(\Phi_j\) must divide \(s^{\lfloor j/2\rfloor}\).
Check \(\Phi_0=1,\ \Phi_1=n_1\ne0\) and the integrality and nonvanishing
of the closing exponent in Proposition~\ref{co:short}. Only \(41/13\)
admits a closing word at this first length. This gives the last
column of Table~\ref{ru:table}. Corollary~\ref{rel:rational} proves
existence in all six cases in the upper part of the table without
supplying short explicit words.

\subsection{Two minima and a short continuant at \(41/13\)}\label{ru:short}

The following lists in Theorem~\ref{co:iff}(iii), with their return
exponents \(e\) in Proposition~\ref{co:short}, attain the last two
bounds in Table~\ref{ru:table}.
\[
\begin{array}{c@{\quad}l@{\quad}r}
 q & (n_1,\ldots,n_k)&e\\
 41/13 &(3,-1,1,-1,1,-1,2,182,-3,1,-1,1,-1,1,-2)&182\\
 5/2   &(-2,1,-1,1,-4,1,-1,1,-2)&-1
\end{array}
\]
Thus \(r(41/13)=16\) and \(r(5/2)=10\).

There is a separate issue concerning the minimum \(u\)-degree of
\cite[Definition 6.1]{cjkl}, which is our \(m(q)\).
At \(41/13\) take the eleven entries
\[
         (-29198,2,-1,1,-1,1,-1,3,104,1,-54).
\]
Direct substitution gives
\[
\begin{aligned}
 (D_0,\ldots,D_5)&=(1,-29198,-184171,154973,304590,-149617),\\
 (D_6,\ldots,D_{11})&=(-167279,17662,-2201/13,54,1,0).
\end{aligned}
\]
This alone gives \(m(41/13)\le11\), inconsistent with the lower
endpoint \(13\) printed in the \(41/13\) row of
\cite[Table 2, arXiv v1]{cjkl}. The return exponent is \(-1/169\),
so this list does not close with one integral power.

For completeness the same script verifies \(m(41/13)=11\).
The root estimate \eqref{co:root} excludes lengths below six.
Every even \(D_{2j}\) is an integral polynomial with constant term
one, so the rational root theorem excludes all even lengths here.
For lengths \(2l+1=7,9\) the two arms have \(|x|,|y|\le z_l<1\).
After negating all digits if necessary the central digit must be one.
Thus it suffices to exclude \(x+y+1=0\).

More generally consider \(Axy+Bx+Cy+D=0\) with arms of remaining
lengths \(a,b\). Start at \((A,B,C,D)=(0,1,1,1)\).
If \(a>0\) and \(Cy+D\) has no zero on \([-z_b,z_b]\), then the
last left digit lies within \(z_{a-1}\) of the range of
\(-v(Ay+B)/(Cy+D)\), determined by its two endpoints.
For each such nonzero integer \(n\), substitute \(x=v/(n+x')\).
The new coefficients are
\((C,D,vA+nC,vB+nD)\), and \(a\) decreases by one.
Use the symmetric projection when only the right one is available.
When both are available take the narrower integer range, breaking
ties to the right.

If neither is available and \(D\ne0\), both arms are nonempty and
\(B\ne0\). Put \(R=|D|/(2|B|)\).
For \(|x|\ge R\) try all nonzero left digits of modulus at most
\(v/R+z_{a-1}\). For \(|x|\le R\) use the right projection over
\([-R,R]\), where \(Bx+D\) cannot vanish. These branches cover
every possibility. The computation visits respectively \(10\)
and \(6141\) nodes, including the initial and terminal ones.
At no node does \(D\) vanish, as a solution would require at
\(a=b=0\).
\subsection{An endpoint factorization and the denominator \(13\)}
\label{ru:table13}

We apply one projection procedure to the entire denominator-\(13\)
table of \cite[Table 2, arXiv v1]{cjkl}. The parameter is \(q=s/t>0\)
in lowest terms. Recall that \(m(q)\) measures the length of a list
with \(K_k(\sqrt{-q})=0\). There is no condition on the preceding
continuant in this minimum. The polynomial \(D_{2j}\) has constant
coefficient one, so if \(s>1\) only odd lengths can give zeros.

\begin{lemma}[Automatic normalization]\label{ru:autonorm}
Suppose \(s>2\) and \(t\) is prime. Put
\[
    b=\min\{j\ge1:t^j\equiv1\ \text{or}\ -1\pmod s\}.
\]
For every zero \(D_{2k+1}(s/t)=0\) with \(k<b\), the preceding
value \(D_{2k}(s/t)\) is necessarily one.
\end{lemma}
\begin{proof}
In the odd alternating product starting at \(B\), the upper right
entry vanishes. Its two diagonal entries are the continuants of the
length-\(2k\) prefix and the reversed length-\(2k\) suffix. Each
has degree at most \(k\) and constant term one as a polynomial in
\(q\). Multiplying each by \(t^k\) gives two integers congruent to
\(t^k\) modulo \(s\) with product \(t^{2k}\). Thus the first
diagonal entry equals \(\epsilon t^j\), with \(\epsilon=\pm1\)
and \(-k\le j\le k\). If \(j\ne0\) then \(t^{|j|}\equiv\epsilon\)
modulo \(s\), which is impossible. Finally \(s>2\) excludes the
negative sign for \(j=0\).
\end{proof}

The lemma applies to the short lists at \(38/13,41/13,44/13\)
below. It does not impose integrality of the closing exponent.

\begin{proposition}[Computer-assisted finite exclusions]\label{ru:den13}
For \(t=13\), the following are the exact values for the \(46\)
reduced positive numerators up to \(49\).
\[
\begin{array}{r@{\qquad}l}
\toprule
 m(s/13)&s\\
\midrule
2&1\\
3&2,3,4,6,7,12,14\\
5&5,8,9,10,11,15,16,17,19,20,21,24,25,27,34\\
7&18,22,23,28,30,35,36\\
9&29,31,32,33,37,42\\
11&38,40,41\\
13&43,44\\
15&45,46,47\\
17&48\\
19&49\\
\bottomrule
\end{array}
\]
One also has \(m(50/13)\ge23\). For the six inputs of
Table~\ref{ru:table}, in the same order, the lower bounds for \(m\) are
\[
\begin{array}{c@{\quad}rrrrrr}
\toprule
 q&51/13&67/17&74/19&75/19&83/21&87/22\\
\midrule
 m(q)\ \text{at least}&31&33&27&35&37&37\\
\bottomrule
\end{array}
\]
\end{proposition}

The signed lists giving all \(46\) upper bounds are in
\texttt{scripts/table13.py}. Their direct verification uses only the
two-term state \((D_{i-1},D_i)\). The following two shortenings,
together with the one at \(41/13\) above, already contradict the
respective printed lower endpoints \(12,14,13\) in the indicated
version of the table, independently of the exclusions.
\[
\begin{array}{c@{\quad}l}
38/13&(11336,1,-1,1,-1,1,2,-2,1,-27,-13)\\
44/13&(108459,-97,1,-1,1,-1,1,-1,1,2,8541,4,36)
\end{array}
\]
In the \(33/13\) row the printed list gives \(D_9=4225\).
Replacing its third entry by \(8\) gives a zero with the stated
length. These checks concern specific numerical entries of the
preprint.

\begin{proof}[Verification of Proposition~\ref{ru:den13}]
At \(1/13\) the list \((-13,1)\) suffices and a single entry cannot
give a zero. For each other input exclude the odd lengths \(2k+1\)
strictly below the asserted value, in increasing order. The case
\(k=0\) is immediate. At every remaining tested length the rational
bounds
\[
 C_0=0,\qquad C_i=(t/s)/(1-C_{i-1})\quad(1\le i\le k)
\]
exist with \(C_i<1\) for \(0\le i<k\), a condition checked before
the search. Thus \(|x_i|\le C_i\) and no denominator can vanish in
either arm through length \(k\). The central digit, after a possible
overall negation, is an integer \(n\in[1,2C_k]\).

Use the equation \(Axy+Bx+Cy+D=0\) from Section~\ref{ru:short}
with integer coefficients, initially \((0,1,1,n)\). After stripping
a left digit \(l\), replace the coefficients by
\[
 (sC,\ sD,\ tA+slC,\ tB+slD).
\]
After a right digit \(l\), use
\((sB,tA+slB,sD,tC+slD)\). These are the preceding substitutions
with denominators cleared. In particular \(BC-AD\) is multiplied by
\(-st\) at each step. The constant \(D\) is nonzero because the
central block would otherwise give a zero at a strictly shorter length.
Here \(D\) is a coefficient of the equation, distinct from the indexed
continuants \(D_i\).

As before the full projection through the opposite interval, when
finite, covers all choices of a next digit. There is a second finite
cover. With both arms nonempty, put \(x=v/(l+x')\), \(y=v/(r+y')\),
where \(v=t/s\). Then
\begin{equation}\label{ru:factor}
 (sD(l+x')+tB)(sD(r+y')+tC)=t^2(BC-AD).
\end{equation}
With \(H=1+\lfloor t\sqrt{|BC-AD|}\rfloor\), at least one factor
has modulus at most \(H\). This gives the union of the two branches
\[
 \left|l+\frac{tB}{sD}\right|\le C_{a-1}+\frac H{|sD|},
 \qquad
 \left|r+\frac{tC}{sD}\right|\le C_{b-1}+\frac H{|sD|},
\]
where \(a,b\) are the numbers of remaining left and right digits.
Intersect each branch with the corresponding full projection when
available. Use whichever cover has fewer integers to try. With one
arm exhausted there is just a prescribed ratio on the other side,
handled by the same inverse recurrence.

Two shortcuts are useful for this calculation. When \(a=b=1\),
we have \(x'=y'=0\). Put \(P=s^{k-1}\). Both factors in
\eqref{ru:factor} are divisible by \(P\). Indeed \(B,C,D\) are
\(s^{2k-2}\) times the two continuants \(\Phi\) obtained by removing
one end of the current block, and the full \(\Phi\) of that block,
respectively. This follows by expanding in its two endpoint digits,
or by the substitutions above, including the initial length-one case.
The current block has length \(2k-1\). From the recurrence,
\(\Phi_{2k-2}\) is monic in \(v\) of degree \(k-1\), and
\(\Phi_{2k-1}\) has degree at most \(k-1\) in \(v\).
Thus \(B/P,C/P\equiv t^{k-1}\pmod s\), and \(D/P\) is integral.
The determinant identity gives
\[
  f=sDl+tB=Pe,\qquad g=sDr+tC=P t^{2k}/e,\qquad
       e\mid t^{2k},\quad e\equiv t^k\pmod{s}.
\]
For a prime denominator only the signed powers of \(t\) through
exponent \(2k\) need be considered. In general try all signed divisors.
Each pair \(f,g\) now determines both remaining digits.

When \(a=1,b=2\), write \(l\) for the left digit, \(m\) for the next
right digit and \(z\) for the outermost right digit. Strip \(m\) first.
The same factor pair for the remaining two digits must satisfy
\[
 (s^2 Dm+stC)z=g-stD,\qquad
 (s^2 Dm+stC)l=f-t(tA+smB).
\]
The first multiplier is nonzero by the shorter-length exclusions.
Put \(G=\gcd(s^2D,stC)\), \(U=s^2D/G\), \(V=stC/G\).
Skip the pair unless \(W=(g-stD)/G\) is a nonzero integer.
In the product \((Um+V)z=W\) one factor has modulus at most
\(\lfloor\sqrt{|W|}\rfloor\). Enumerate either \(Um+V\equiv V\)
or \(z\equiv V^{-1}W\pmod{|U|}\) in that range and recover the
other factor by division, treating modulus one as unrestricted.
Check the two equations and require all three digits nonzero.
The case \(a=2,b=1\) is symmetric. For wide progressions the program
can fall back to the ordinary projection instead.

Running \texttt{python scripts/table13.py} checks the witnesses and
the exclusions with integers and rational numbers. The option
\texttt{--witnesses-only} checks all upper bounds separately.
The full computation visits \(2\,515\,011\) projection nodes,
counting calls to the two-arm and one-arm recursions.
The searches are finite because every branch has a finite cover
and every substitution removes a digit. No truncation of the
admissible exponents is used.
\end{proof}
\subsection{Explicit upper bounds for the six parameters}\label{ru:six}

The six parameters singled out as unresolved by the computational
search in \cite[Introduction]{cjkl} admit explicit lists.
We distinguish a zero of a continuant from a full relation. The two
certificates in each row are found separately.
\begin{proposition}\label{ru:sixbounds}
The following intervals contain the two minima. Here \(m(q)\) is
the least continuant length and \(r(q)\) the least syllable count
of a nontrivial word equal to \(I\).
\[
\begin{array}{c@{\qquad}c@{\qquad}c}
\toprule
q & m(q)& r(q)\\
\midrule
51/13 &[31,39]&[52,76]\\
67/17 &[33,47]&[56,92]\\
74/19 &[27,37]&[44,68]\\
75/19 &[35,51]&[58,96]\\
83/21 &[37,49]&[62,100]\\
87/22 &[37,49]&[62,100]\\
\bottomrule
\end{array}
\]
\end{proposition}
\begin{proof}
The lower endpoints are from Proposition~\ref{ru:den13} and
Table~\ref{ru:table}. For the upper endpoints use
\texttt{scripts/six.json} and \texttt{python scripts/six.py}.
Each entry contains a list \texttt{zero} and a list \texttt{relation}
of nonzero integers. Direct evaluation gives \(D=0\) on the first.
The second is an even alternating word starting at \(B\).
Its matrix is \(I\), checked by exact rational multiplication.
Independently the second list without its last digit has terminal
continuant zero and preceding continuant one. Its inner continuant
is the negative of the last digit of the full list, as required by
Proposition~\ref{co:short}.
\end{proof}

Here is the search procedure. It also works as a short description
of the lists, whose exponents can be large. Use
\texttt{python scripts/six.py -{}-search} to replay it.
The search is heuristic and is used only for upper bounds.

For a string \(W\) of length \(i\) put
\(P(W)=t^{\lfloor i/2\rfloor}D(W;s/t)\), with \(P(\varnothing)=1\).
Retain the four integers
\[
 a=sP(W^\circ),\qquad b=s^{[2\mid i]}P(W_{\rm tail}),\qquad
 c=s^{[2\mid i]}P(W_{\rm prefix}),\qquad d=P(W),
\]
where \(W^\circ\) omits both ends, \(W_{\rm tail}\) omits the first,
and \(W_{\rm prefix}\) omits the last. Set \(a=0\) at length one.
Reversal swaps \(b,c\). Prepending \(n\) gives
\[
             (sc,sd,ta+snc,tb+snd)/s^{[2\mid i]}.
\]
This follows from the continuant recurrence. In particular
\(bc-ad=t^{i-1}\) for odd \(i\), and \(-st^{i-1}\) for even \(i\).

Start with the alternating unit run of length \(N-2\) from
Proposition~\ref{ru:units}, choosing its first sign positive.
For a retained state with \(d\ne0\), set \(h=\lfloor-tb/(sd)\rfloor\).
Try prepending all nonzero integers from \(h-R+1\) through \(h+R\).
These are consecutive choices around cancellation of the last
coordinate. Also try the same rule on the right by reversal.
For new states \((a',b',c',d')\) keep the first occurrence of each key
\[
       \left(\frac{|d'|}{\gcd(d',t^{\lfloor i/2\rfloor})},
                   |d'|,\ \max(|b'|,|c'|)\right),
\]
then retain the \(M\) smallest keys in lexicographic order.
The pairs \((M,R)\) for the two searches are stored in
\texttt{zero\_config} and \texttt{relation\_config}.
The ranking favors small integer remainders after removing
available factors of the denominator.

At each step there are two additional tests. A state with \(d=0\)
already supplies a zero and needs no further extension.
For odd \(i=2k-1\) and \(d\ne0\), the exact endpoint identity is
\[
 sd\,P((l,W,r))=(sld+tb)(srd+tc)-t^{2k}.
\]
Thus try all signed divisor pairs \(fg=t^{2k}\) with
\(f\equiv t^k\pmod s\), testing whether
\((f-tb)/(sd)\) and \((g-tc)/(sd)\) are nonzero integers.
This produces a continuant zero.

For either parity, test whether \(n=t(c-b)/(sd)\) is a nonzero
integer. In the notation of Theorem~\ref{de:closure}, take the
alternating product of the digits \(W\) starting at \(A_q\).
The displayed ratio is exactly \((H_{22}-H_{11})/H_{21}\)
by the preceding formulas. Hence \eqref{de:pole} gives the full
relation with digit list
\[
                    (n,W,-n,-W)
\]
starting at \(B\), where \(-W\) negates the digits in order.
In particular this test does not need any prior zero of a
continuant.
\begin{remark}
The integral ratio test used in the search is also necessary in
an existential sense, even for complex parameters. For \(q\ne0\)
let \(p(q)\) be the least length of an alternating product \(W\)
in nonzero integral powers starting at \(A_q\) for which, with
\(H=W\) in odd length and \(H=WJ\) in even length as in
Theorem~\ref{de:closure}, we have
\[
         H_{21}\ne0,\qquad
            \frac{H_{22}-H_{11}}{H_{21}}\in\Z\setminus\{0\}.
\]
Take \(p(q)=+\infty\) if no such product exists. Then
\[
                      p(q)+1\le r(q)\le 2(p(q)+1).
\]
The upper bound follows from \eqref{de:pole}. For the other
direction, take a shortest cyclically combined relation and
rotate it to \(V B^m\), with \(V\) starting and ending at \(A_q\).
Choose a nonzero integer \(u\) that does not cancel the last power
of \(V\), and combine that power in \(W=V A_q^u\).
This gives an odd word of \(r(q)-1\) syllables with
\(H=W=B^{-m}A_q^u\) as matrices. Here \(H_{21}=qu\ne0\)
and the displayed ratio is \(m\), proving the bound.
The same bounds hold if the test is restricted to odd lengths.
\end{remark}
\paragraph{An arithmetic consequence of the certificates}
For these six inputs one can recover all the elementary powers with
denominators supported on \(t\) directly from the shorter lists.
For the product \(W\) represented by the list \texttt{zero}, write
\[
       W=\begin{pmatrix}u&0\\q e&u^{-1}\end{pmatrix}.
\]
The same rational matrix multiplication gives the following entries.
\[
\begin{array}{c@{\quad}cc}
\toprule
 q & u & e \\
\midrule
 51/13 &13^{-4}&-267/13^{15}\\
 67/17 &1&-1712/17^{15}\\
 74/19 &1&1/19^{13}\\
 75/19 &1&1/19^{17}\\
 83/21 &3/7^9&-3158/(3^{18}7^{14})\\
 87/22 &11^8/2^4&-23/(2^{13}11^{17})\\
\bottomrule
\end{array}
\]
Here \(A_q^z=L(qz)\) and \(B^z=U(z)\) for rational \(z\).
If \(u=1\), then \(W=A_q^e\), and the denominator of \(e\)
in lowest terms is divisible by \(t\). Thus the integer span of
\(1,e\) contains \(1/t\). Otherwise \(W^{\pm1}A_q W^{\mp1}
=A_q^{u^{\mp2}}\). For \(u=a/b\) in lowest terms the integer span
of \(u^2,u^{-2}\) is \((ab)^{-2}\Z\), since \(\gcd(a^4,b^4)=1\).
In all three such rows \(t\mid a^2b^2\). Hence \(A_q^{1/t}\) is
in the group in every case. Conjugation by \(\operatorname{diag}(t,1)\)
takes the generators to \(A_q^{1/t},B^t\), so by iteration and
interchange of the two generators we obtain
\[
       \langle A_q,B\rangle
           =\langle L(s\Z[1/t]), U(\Z[1/t])\rangle.
\]
This deduction uses only the displayed certificate data.
The elementary coefficients are checked in \code{scripts/six\_units.py}.
The final identification with the congruence group follows from
\cite[Theorem~D]{ar:hao}.
\subsection{Two tables of rational certificates}\label{ru:atlas}

The preceding examples fit into two finite searches. Their bounds
are on the number of powers. A single exponent can be very large.

\begin{theorem}[Finite certificates]\label{ru:finite}
Take all reduced \(q=s/t\) with \(0<s<4t\).
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item For \(1\le t\le22\), \(m(q)\le51\) and \(r(q)\le100\).
There are \(599\) inputs. For each one the two bounds are witnessed
by an odd list and an even word, respectively.
\item For \(2\le t\le100\), every input admits an odd list of
length at most \(555\) with terminal value zero and either a
preceding value different from \(\pm1\) or a nonintegral inner
continuant. In particular all \(12\,172\) groups equal the subgroup
of \(\SL(\Z[1/t])\) fixing the first basis vector modulo \(s\),
of index \(s^2\prod_{p\mid s}(1-p^{-2})\).
\end{enumerate}
\end{theorem}

\begin{proof}[Verification]
For (i) the data are in \code{LUPlus/Continuant/Atlas22.lean}.
The theorem \code{full\_range22} checks the list of indices against
a filter on all pairs, and \code{verified22} checks the lists.
The integer recurrence in \code{IntegerCheck.lean} multiplies both
members of the continuant pair by \(t^i\) after \(i\) steps.
Theorems \code{zeroCheck\_root} and \code{matrixCheck\_spec} convert
the tests to a polynomial zero and an identity of rational matrices.
The nonintegral inputs also pass the extra test in (ii). The script
\code{scripts/atlas.py} checks the same \(14\,691\) digits by direct
rational arithmetic.

For (ii) use the separate file \code{data/atlas100.tsv.gz}.
Each row contains \(s,t\), then all digits. The script checks
the rows in order against the full list of coprime pairs.
To see exactly what is being certified, compute
\[
 X_{-1}=0,\quad X_0=1,\quad
 X_i=n_i s^{[2\mid i]} X_{i-1}+tX_{i-2}.
\]
Then \(X_i=t^{\lfloor i/2\rfloor}D_i\).
In each row of length \(2k+1\) all digits are nonzero and
\(X_{2k+1}=0\). In \(2\,376\) rows \(|X_{2k}|\ne t^k\).
In the other \(9\,796\) rows the value of \(X_{2k-1}\)
computed on the inner list is not divisible by \(t^{k-1}\).
The longest list occurs at \(387/97\).
The alternating product starting with \(A_q\) is upper triangular,
with diagonal entry \(D_{2k}\) in the second row and the inner
continuant in its upper right corner. The first case therefore
enlarges the stabilizer of infinity beyond \(\langle B\rangle\),
as does the second. The equality follows from \cite[Theorem~D]{ar:hao}.
Counting primitive first columns modulo \(|s|\) gives the index,
since elementary matrices act transitively on these columns.
\end{proof}

For reproducibility, the smaller table uses the six special runs
above and the word \((1,-3,1,-3,1,-3)\) for the identity at \(q=1\).
For other inputs keep the first state with a given key
\[
           \bigl(|P(W)|,\max(|P(W_{\rm tail})|,|P(W_{\rm prefix})|)\bigr).
\]
Use the nearest two bracketing choices on each side,
omitting zero, and retain \(128\) keys. For a zero use the signed
factor pairs through core lengths below \(110\), and for an identity
use the integral ratio through lengths below \(70\).
For the larger table, try just the pair \(f=g=t^k\) at odd length
\(2k-1\), keeping \(48\) keys through lengths below \(360\).
On failure start at the single digit \(1\) and double both limits.
Both procedures also accept any odd zero encountered directly.
The script options \code{--search22} and \code{--search100} repeat
the two bounded searches. Use \code{six.py --search} for the six
special runs. Exhaustiveness is required only for the input list
and plays no role in the success of an individual certificate.

By \cite[Corollary~1.5]{ar:hao}, the arithmetic conclusion also
passes to \(q/n\) for every nonzero integer \(n\).
The group equality now follows for the entire rational interval
\(0<|q|<4\) from
\href{\LUProject/blob/1dfaa5ca2b842413eec8fdb3eb6cba1f146e45ab/rational-arithmeticity/paper/04-arithmeticity.pdf}{Paper IV, Theorem 1.1}.
The tables give explicit words and length bounds. Neither table
asserts minimality.
\section{Accumulation and short relations}\label{de:sec}

We use \(m(q)\) and \(r(q)\) from Section~\ref{co:sec}, including the
value \(+\infty\), and put \(m(0)=r(0)=1\) for the marked pair.
Thus \(r\) counts syllables of relations equal to \(I\) in the special
linear group. Write \(\mathcal R_\Q=\{q\in\Q:r(q)<\infty\}\).

\begin{corollary}[The four questions of Buyalos et al.]\label{de:four}
In the conventions of \cite[Section 1.3]{buyalos}, one has the following.
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item Every point of \([-4,4]\), in particular every real two-step
relation number, is an accumulation point of \(\mathcal R_\Q\).
\item The closure is \([-4,4]\) and has Lebesgue measure \(8\).
The set itself has measure zero.
\item The same closure holds for real relation parameters of algebraic
degree at most \(d\), for every \(d\ge1\).
\item The rationals \(q_n=4-1/n^2\) are relation parameters with
\(r(q_n)\ge6n\).
\end{enumerate}
\end{corollary}

\begin{proof}
Corollaries~\ref{rel:rational} and~\ref{co:gap} give
\(\mathcal R_\Q=\Q\cap(-4,4)\) and exclude all real relation parameters
outside that interval. The fourth assertion also follows from
Corollary~\ref{co:gap}. The same sequence answers
Question~4.6 in \cite{jangyi}, and the rational classification gives
Conjecture~4.7 there in its full interval.
\end{proof}

The constructions in \cite{buyalos,jangyi} give special sequences with
additional structure. Density alone gives no bound on their word
complexity. We examine the topology with a fixed bound, including the
openness question in \cite[Section 4, question (2)]{yaari}, before
giving a count by denominator and a construction of exact degree.

\subsection{Closures at fixed syllable count}

Work throughout in either \(\C\) or \(\R\), with derived sets taken in
the chosen space. A prime denotes the set of accumulation points.
For \(k\ge1\) and \(h\ge2\) put
\[
 E_k=\{q:m(q)\le k\},\qquad R_h=\{q:r(q)\le2h+2\}.
\]
The complex identity \(E_k'=E_{k-1}\) for \(k\ge2\) follows from
Choi, Jo, Kim and Lee \cite[Proposition 2.19]{cjkl} by applying
\(u\mapsto-u^2\) and taking a finite union. We include the argument
in a form that treats the real locus and gives quantitative bounds.

For a string \(\mathbf n\) of length \(k\), let \(d_k=\lfloor k/2\rfloor\)
and \(p_i=1/n_i\). Sum over matchings \(M\) of the path on
\(1,\ldots,k\), writing \(V(M)\) for the vertices covered by the matching.
The monic polynomial
\begin{equation}\label{de:match}
 F_{\mathbf n}(Y)=\sum_M Y^{d_k-|M|}\prod_{i\in V(M)}p_i
       =\frac{D(\mathbf n;Y)}{\prod_i n_i}
\end{equation}
has the displayed formula by splitting on the last edge. The empty
string gives \(F=1\). When \(p_i\) is replaced by zero, the result is
\begin{equation}\label{de:split}
 Y^{d_k-d_{i-1}-d_{k-i}}F_{(n_1,\ldots,n_{i-1})}
                        F_{(n_{i+1},\ldots,n_k)} .
\end{equation}
These polynomial identities continue to hold in the reciprocal
variables at any number of zero coordinates. In particular, cutting
at all such coordinates gives a power of \(Y\) times the polynomials
of the intervening strings.

\begin{lemma}\label{de:derived}
Each \(E_k\) is countable and compact, \(E_1=\{0\}\), and
\(E_k'=E_{k-1}\) for \(k\ge2\).
\end{lemma}
\begin{proof}
All roots have modulus at most \(4\) by \eqref{co:root}. For a sequence
of distinct nonzero roots converging to a nonzero limit, pass to one
length \(j\le k\) and to a convergent subsequence of reciprocal vectors
in the compact set \(\bigl(\{0\}\cup\{1/n:n\in\Z\setminus\{0\}\}\bigr)^j\).
At least one coordinate limits to zero, since otherwise the string is
eventually fixed. By \eqref{de:split} the limit is in \(E_{k-1}\).
This proves closedness and one inclusion. Countability is immediate.

Conversely, suppose \(q\ne0\) is a root for a string of length \(j<k\).
Write \(F_i\) for the polynomial of its prefix of length \(i\).
The recurrence precludes \(F_{j-1}(q)=0\). Appending a digit \(n\)
gives a root at \(Y\) precisely when, locally at \(q\),
\[
          -n_jY^{d_{j+1}-d_j}\frac{F_j(Y)}{F_{j-1}(Y)}=\frac1n.
\]
The rational function on the left is nonconstant and vanishes at \(q\).
It takes distinct nonzero reciprocal integer values arbitrarily close
to \(q\) by the open mapping theorem in the complex case. On the real
line use the intermediate value theorem, allowing either sign of \(n\).
The roots \(1/n\) of the strings \((1,-n)\), \(n>0\), handle zero.
\end{proof}

\begin{theorem}[Short-relator closure]\label{de:closure}
In either space,
\[
     \overline{R_h}=R_h\cup E_h,\qquad R_h'\subseteq E_h,
                      \qquad R_h''=E_{h-1}.
\]
In particular \(\overline{R_h}\) is countable and nowhere dense.
The restriction \(R_h\cap\Q\) is relatively closed in \(\Q\).
\end{theorem}

\begin{proof}
Consider distinct nonzero parameters in \(R_h\) tending to a
nonzero \(q\). As in Proposition~\ref{co:short}, take cyclically
combined relations of a common even length \(2j+2\le2h+2\).
Some exponent must tend to infinity in modulus along a subsequence,
since each fixed word has only finitely many possible parameters.
Delete its diametrically opposite syllable and interchange generator
types as needed. The resulting continuant of length \(2j+1\) vanishes,
and the reciprocal of its middle exponent tends to zero.
Apply \eqref{de:split} at the middle and at all other zero limits.
The resulting root belongs to \(E_j\). Thus \(R_h'\subseteq E_h\).

To see the reverse inclusion for the closure, let \(q\ne0\) belong to
\(E_h\), with a witnessing list of length \(k\le h\).
Use a variable \(z\ne0\), and write \(W\) for the alternating product
with these exponents starting at \(A_z\). Define
\[
 J=\begin{pmatrix}0&1\\z&0\end{pmatrix},\qquad
 S=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\qquad
 H=\begin{cases}W& k\ \text{odd},\\ WJ& k\ \text{even}.\end{cases}
\]
Write \(H=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)\).
Multiplication gives \(c=zD_k(z)\) in both cases, so \(c(q)=0\).
If \(a(q)=d(q)\), then \(H(q)\) commutes with \(B\). Since \(J\)
interchanges \(A_z,B\) by conjugation, this gives the relation
\(W B W^{-1}B^{-1}=I\) in odd length and
\(W A_q W^{-1} B^{-1}=I\) in even length, evaluated at \(q\).
Both words are reduced with \(2k+2\) syllables.

If \(a(q)\ne d(q)\), the rational function \((d-a)/c\) has a pole at
\(q\). As in Lemma~\ref{de:derived}, choose distinct \(z\to q\) where it
equals a nonzero integer \(n\), using its reciprocal. Then
\begin{equation}\label{de:pole}
 B^n H B^{-n}=\begin{pmatrix}d&b\\c&a\end{pmatrix},\qquad
 B^n H B^{-n} S H S=(\det H)I .
\end{equation}
For odd \(k\) this is the relation \(B^n W B^{-n}(SWS)=I\).
For even \(k\), use \(J^2=zI\) and \(JS=-SJ\) to obtain
\[
             B^n W A_z^{-n}\bigl(S(J W J^{-1})S\bigr)=I.
\]
Conjugation by \(S\) reverses all exponent signs. Both words again
have \(2k+2\) syllables and are cyclically reduced. In this case
\(q\in R_h'\).

Finally \(R_h''\subseteq E_h'=E_{h-1}\). For \(q\in E_{h-1}\setminus\{0\}\)
append a digit as in Lemma~\ref{de:derived}. For the resulting list of
length \(k\le h\) and root \(z\to q\), its entry \(d\) is
\(D_{k-1}(z)\) in odd length and \(zD_{k-1}(z)\) in even length.
Hence \(d\to0\), whereas \(ad=\det H\) stays away from zero.
Each sufficiently close root is in the pole case above, proving
\(q\in R_h''\). For \(q=0\) use \(z=1/n\) as before. At these roots
\(H\) is real upper triangular with negative determinant and thus
unequal diagonal entries. The relative closedness over \(\Q\) follows
from \(r(q)\le 2(m(q)+1)\) there by Proposition~\ref{co:short}.
\end{proof}

In Yaari's normalization \(G_{\lambda,2}\) the parameter here is
\(q=2\lambda\), by diagonal conjugation. At zero we use the marked
convention, or one may restrict throughout to nonzero parameters.
Thus for each \(n\) the condition \(r(2\lambda)\ge n\) holds on a
dense open subset of \(\C\), and likewise on a dense open subset
of \(\R\) meeting the rationals densely. Every free parameter has a
neighborhood on which that lower bound holds. For small thresholds
these conclusions also follow directly from Corollary~\ref{co:gap}.
The entire superlevel sets need not be open.

\subsection{A finite test up to twice the continuant length}

For \(q\ne0\) and \(u^2=-q\) use
\[
 x_0=0,\qquad x_i=-\frac{K_{i-1}(u)}{uK_i(u)}
               =\frac{1/q}{n_i+x_{i-1}} .
\]
The stepwise recursion is used only up to the first pole.
The quotient defining \(x_i\) makes sense whenever \(K_i(u)\ne0\),
even if an earlier step had a pole.
Call a string singular at \(q\) if its terminal \(K\) vanishes.
For two strings \(L,R\) of length \(j\), let \(R^*\) denote reversal,
and write \(K(L)\) for its continuant at \(u\), \(K^-(L)\) for that of
the prefix of length \(j-1\), and \(x(L)\) for the last ratio.
Expansion at the middle digit gives
\begin{align}
 K(L,N,R^*)&=Nu K(L)K(R)-K^-(L)K(R)-K(L)K^-(R).
                                      \label{de:middle}
\end{align}
In particular, when both strings are nonsingular and the left side
vanishes,
\begin{equation}\label{de:balance}
                    N+x(L)+x(R)=0.
\end{equation}
When one is singular the other must also be singular, as consecutive
continuants cannot vanish together.

\begin{proposition}\label{de:decision}
For a nonzero algebraic \(q\) given exactly, one can decide
\(r(q)\le 2h+2\) by a finite procedure whenever \(h\le m(q)\).
Consequently the shortest syllable count and a word attaining it are
computable for every nonzero rational input, with the value \(+\infty\)
allowed.
\end{proposition}
\begin{proof}
For \(j\le h\) find all singular strings of length \(j\) and effective
positive lower bounds on \(|F_{\mathbf n}(q)|\) when nonzero. Induct
upward, starting with the empty string. For \(i\le j\), putting \(p_i=0\)
gives \eqref{de:split} with strictly shorter factors, none singular.
Its modulus thus has a known positive lower bound. Restoring \(p_i\)
changes that value by at most
\((2\max(1,|q|))^j/|n_i|\) by \eqref{de:match}. If any digit exceeds
a suitable explicit bound in modulus, the change is less than half
the lower bound. For all remaining strings use exact algebraic arithmetic.
This gives both the finite singular list and the required lower bounds.
In particular, for a nonsingular string of length \(j\le h\) we have a
computable bound \(M_j\) on \(|x_j|\), by \eqref{co:change} and
\eqref{de:match} applied to numerator and denominator.

For each possible cyclic syllable count \(2j+2\) with \(2\le j\le h\)
choose an exponent \(N\) of maximum modulus and delete the opposite
one, leaving \((L,N,R^*)\) as in \eqref{de:middle}. In the nonsingular
case all exponents have modulus at most \(2M_j\). In the singular case
there are only finitely many pairs \(L,R\). For each, the first-row
test and the closing condition in Proposition~\ref{co:short} are
affine equations in \(N\) and the closing exponent, since \(N\) occurs
only once. Expand in a rational basis of \(\Q(q)\) and clear denominators.
An integer linear system in two variables is decidable by elementary
integer row and column operations. Requiring both coordinates nonzero
is decidable on the resulting affine lattice. In this case there is
no need to retain maximality of \(N\).

For \(q\in\Q\) the interval test handles \(r(q)=+\infty\).
Otherwise the first part of the algorithm, applied until the first
singular length, finds \(m(q)\). Compare the minimal-degree procedure
of \cite[Theorems B and C]{cjkl}. By Proposition~\ref{co:short} it
now suffices to test through \(h=m(q)\).
\end{proof}

This procedure is finite without a practical running-time guarantee.
It optimizes syllable count. The formalized weight search in
Section~\ref{co:sec} has a different objective.

\subsection{The first derived set and rational limits}

\begin{proposition}[First derived set at fixed length]\label{de:firstderived}
Membership of an algebraic point in \(R_h'\) is decidable. Over the
real line \(R_h'=E_h\) for even \(h\). In either space the following
finite criterion describes the only undecided layer in
Theorem~\ref{de:closure}.

Let \(m(q)=h\). For each length \(h\) string singular at \(q\),
take the matrix \(H\) used in Theorem~\ref{de:closure}, now as a
polynomial in \(z\). Put \(\epsilon=(-1)^{h+1}\).
Then \(q\in R_h'\) if and only if there are two such matrices
\(H_i=\left(\begin{smallmatrix}a_i&b_i\\c_i&d_i\end{smallmatrix}\right)\)
and a sign \(\delta\) such that
\begin{equation}\label{de:pair}
 c_1=-\epsilon c_2,\qquad
 N=\frac{\epsilon d_2-a_1}{c_1},\qquad
 M=\frac{\epsilon a_2-d_1}{c_1}=\delta N
\end{equation}
as rational functions, with \(N\) having a pole at \(q\).
\end{proposition}

\begin{proof}
Whenever \(c_1=-\epsilon c_2\), define \(N,M\) by the two
quotients, temporarily without requiring \(M=\delta N\).
At \(z\ne0\) with \(c_1(z)\ne0\) they are the unique exponents
solving
\[
          U(N)H_1 U(M)=\epsilon\operatorname{adj}(H_2).
\]
Indeed the three entries other than the upper right give precisely
these equations. The determinants then determine the remaining
entry. For nonzero integer exponents this gives a cyclic relation
of length \(2h+2\). In even length the factors \(J\) are removed
using \(J B^M J=z A_z^M\) and \(J^2=zI\), interchanging the
generator types of the second string. Thus \eqref{de:pair} suffices,
by taking points tending to the pole where \(N\) is a nonzero
integer, as in \eqref{de:pole}.

Conversely, approach \(q\) by distinct points of \(R_h\).
In the first argument of Theorem~\ref{de:closure} both halves
beside the chosen divergent exponent have length exactly \(h\),
since \(m(q)=h\). Arrange the divergent power as \(B^N\), writing
the opposite exponent as \(M\). The two intervening strings give
the displayed matrix equation. For even \(h\), the second block
\(W'\) starting at \(B\) gives \(H_2=JW'=(JW'J^{-1})J\).
At least one string is fixed and singular at \(q\) on a subsequence,
since any zero reciprocal digit within a half would have split
that half into shorter factors in \eqref{de:split}. The equation
\(c_1=-\epsilon c_2\) at the approaching points now implies that
the other lower left entry tends to zero as well. Dividing this
entry by \(z\) and the product of its digits and applying
\eqref{de:split} again forces this string also to be fixed and
singular after passage to a subsequence. The lower left equation
therefore holds identically. Discarding the finitely many zeros
of \(c_1\), the exponents are given by the stated rational functions,
and \(N\) must have a pole.

Put \(g_i=(d_i-a_i)/c_i\). If one \(g_i\) has a pole at \(q\),
use that block \(H\) followed by the block with all digits negated.
The second matrix is \(\epsilon S H S\) in the notation of
Theorem~\ref{de:closure}. This gives \(N=g_i,\ M=-N\).
Otherwise \(N-M=g_1-g_2\) is bounded near \(q\).
It takes integer values along the sequence, so is identically
constant. The constant is zero since \(\deg a_i,\deg d_i<\deg c_i\).
This proves necessity. At a positive real root and even \(h\)
the determinant \(-q<0\) forces distinct diagonal entries, so the
single-block pole construction always applies. Reflect to handle
negative \(q\). For the decision claim, apply the finite singular
search in Proposition~\ref{de:decision} until the first singular
length or the cutoff \(h\). Use Theorem~\ref{de:closure} off the
layer \(m(q)=h\), including at zero, and test the finite list of
pairs on that layer.
\end{proof}

\begin{proposition}[Rational accumulation on the last layer]\label{de:ratlim}
If \(q\in\R\) and \(m(q)=h\), the condition
\(q\in (R_h\cap\Q)'\) is decidable and implies
\([\Q(q):\Q]\le2\). In particular, for the witnesses of
Theorem~\ref{de:infinite} of degree at least three, there is an
interval about each witness in which every nonzero rational parameter
requires at least \(2h+4\) syllables, with \(h=m(q)\).
\end{proposition}

\begin{proof}
Use the finite list of pairs in Proposition~\ref{de:firstderived},
retaining \(c_1=-\epsilon c_2\) and the two quotient formulas, without
requiring \(M=\delta N\). If there are rational approximants,
the necessity argument there supplies such a fixed pair with
\(N\) having a pole at \(q\), and \(N,M\) both taking nonzero
integer values simultaneously at the approximants. Consider only
pairs with this pole and \(M\) not identically zero.

Write \(N=A/B,\ M=C/B\) with integral polynomials, cancelling all
common polynomial factors over \(\Q\). Both numerators have degree
less than \(d=\deg B\). Homogenize all three to degree \(d\), denoting
the resulting forms by a tilde. If \(z=a/b\) in lowest terms gives
two integer values then
\(\widetilde B(a,b)\) divides both \(\widetilde A(a,b)\)
and \(\widetilde C(a,b)\). By a polynomial B\'ezout identity
and clearing denominators, \(\widetilde B(a,b)\) divides \(K b^l\)
for fixed effectively computable integers \(K\ne0,\ l\ge0\).
Since \(\gcd(\widetilde B(a,b),b)\) divides the leading coefficient
\(b_d\) of \(B\), we have
\[
              0<|\widetilde B(a,b)|\le |K b_d^l|.
\]
Let \(P\) be the primitive minimal polynomial of \(q\).
It divides \(B\). Along a sequence tending to \(q\), the absolute
value of the homogenization of any other irreducible factor
tends to infinity with the denominator. Thus necessarily
\(B=\lambda P^s\) for a nonzero integer \(\lambda\) and \(s\ge1\).
If \(\deg P\ge3\), Thue's theorem \cite{thue} gives only finitely many
integer solutions for the finitely many nonzero values of
the binary form \(P^{\rm hom}\) allowed by the bound.
This proves the degree restriction.

For the converse and decision procedure suppose \(B=\lambda P^s\)
with \(\deg P=1\) or \(2\), and let \(f=P^{\rm hom}\).
For each allowed nonzero value \(t=f(a,b)\) test whether the integer
level \(f=t\) contains a vector on which both numerator forms vanish
modulo \(|\lambda t^s|\). Coprimality need no longer be imposed,
since the quotients are homogeneous of degree zero.

For a linear form the level is an affine integer line and the
congruences are periodic along it. One solution yields infinitely
many distinct rational slopes tending to \(q\).
For \(f(X,Y)=uX^2+vXY+wY^2\), the discriminant
\(D=v^2-4uw\) is positive and nonsquare.
Choose positive integers \(a_0,b_0\) satisfying
\(a_0^2-D b_0^2=1\) by Pell's theorem. The matrix
\[
 \begin{pmatrix}
 a_0-vb_0&-2wb_0\\2ub_0&a_0+vb_0
 \end{pmatrix}
\]
has determinant one, preserves \(f\), and has the two zero lines of
\(f\) as eigenlines. Take a positive power congruent to the identity
modulo \(|\lambda t^s|\). In eigenvector coordinates it acts by
\((X,Y)\mapsto(\eta X,Y/\eta)\) for some \(\eta>1\), and the level
has equation \(XY=\text{constant}\ne0\).
Every orbit under integer powers meets \(1\le |X|<\eta\),
a computably bounded part of the level, so a finite test suffices.
From any hit the powers in one direction give slopes converging
to \(q\). In both degrees finitely many exceptional slopes, including
infinity, zero and the zeros of the numerators and \(c_1\), can
be discarded. The matrix equation then supplies the required
rational points of \(R_h\).
\end{proof}
\subsection{The exact openness thresholds}

\begin{proposition}\label{de:first}
The two superlevel sets in \cite[Section 4, question (2)]{yaari}
are open for \(1\le n\le10\), on the nonzero parameter spaces or
with the marked convention at zero.
\end{proposition}
\begin{proof}
For \(n\le6\) use Corollary~\ref{co:gap}. For \(7\le n\le10\)
the complement in the \(q\) coordinate is \(R_2\) or \(R_3\),
since the least syllable count at a nonzero parameter is even.
Every point of \(E_3\) is rational by \eqref{de:match}. Thus
\(E_h\subseteq R_h\) for \(h=2,3\) by Proposition~\ref{co:short},
and Theorem~\ref{de:closure} proves closedness in both spaces.
\end{proof}

\begin{theorem}\label{de:infinite}
For \(k\ge4\), put \(d=\lfloor k/2\rfloor\), and take
\[
  a_0=\begin{cases}4&k=4,5,\\1&k\ge6.\end{cases}
\]
Let \(p\) be any prime at least \(4099\) for \(k=4,5\), or at least
\(127\) for \(k\ge6\). Use the length \(k\) string
\(\mathbf n_p=(a_0,-p,1,-1,1,-1,\ldots)\).
The largest root \(q_p\) of \(D(\mathbf n_p;Y)\) has degree \(d\)
and all its conjugates lie in \((0,4)\). It satisfies
\[
       m(q_p)=k,\qquad r(q_p)>2k+2,\qquad q_p\in R_k'\setminus R_k .
\]
For fixed \(k\) the roots \(q_p\) are distinct and tend to
\(4\cos^2(\pi/(k-1))\).
\end{theorem}

\begin{proof}
Write \(j=k-2\), \(\nu=k-2d\in\{0,1\}\), \(w=1/a_0\), and
\(F_p=F_{\mathbf n_p}\) as in \eqref{de:match}. Set \(S_{-1}=0,\ S_0=1\)
and \(S_i=xS_{i-1}-S_{i-2}\), so
\(S_i(2\cos\theta)=\sin((i+1)\theta)/\sin\theta\).
Splitting on the first two edges in \eqref{de:match} gives
\begin{equation}\label{de:directpath}
 x^\nu F_p(x^2)
    =(x^2-w/p)S_j-(x/p)S_{j-1}
    =(1-1/p)x^2 S_j+(S_{j+2}+(1-w)S_j)/p .
\end{equation}
This is the characteristic polynomial of the symmetric tridiagonal
matrix with zero diagonal and successive off-diagonal entries
\(\sqrt{w/p},1/\sqrt p,1,\ldots,1\), by expansion at the first row.
Its roots are simple since an eigenvector is determined by its
first coordinate. They occur in opposite pairs, with zero present
only for odd \(k\). Thus all roots of \(F_p\) lie in \((0,4)\)
by \eqref{co:root}. At \(x_0=2\cos(\pi/(j+1))\), we have
\(S_j=0,\ S_{j-1}=1\). Consequently \(x_p=\sqrt{q_p}>x_0\)
and \(x_p\to x_0\), since any subsequential limit is at least
\(x_0\) and is a root of \(x^2S_j\). The recurrence precludes a
common nonzero root of \(S_j,S_{j-1}\), so different primes give
distinct roots.

The polynomial \(D=(-1)^d a_0 p F_p\) is primitive, since the
coefficient of \(Y^{d-1}\) in \(F_p\) is
\(-\mu\), where \(\mu=j-1+(1+w)/p\).
For \(k=4,5\) the respective polynomials \(D\) are
\[
       4pY^2-(4p+5)Y+1,\qquad 4pY^2-(8p+5)Y+6 .
\]
The discriminants \((4p+3)^2+16\) and \((8p-1)^2+24\)
are nonsquares. For \(k\ge6\), if \(D\) were reducible it would
have a nonconstant monic integral factor by Gauss's lemma.
Let \(Y=x^2\) be a root of this factor. At every conjugate,
\eqref{de:directpath} with \(w=1\) and the sine formula give
\[
        4\ \ge\ (4-Y) S_{j+2}^2
          =(p-1)^2(4-Y)Y^2 S_j^2 .
\]
The factor \((4-Y)Y^2 S_j^2\) is a nonzero algebraic integer in
\(\Q(Y)\), since \(S_j^2\) is an integral polynomial in \(Y\).
Taking norms gives \(4\ge(p-1)^2\), impossible.
Thus \(q_p\) has degree \(d\). Degree excludes any shorter string
except possibly one of length \(2d\) for odd \(k\). In that case
\(D(0)=a_0+d\), the sum of the odd-position digits. It cannot divide
an even-length continuant with constant term one, by primitivity.
Hence \(m(q_p)=k\).

\smallskip
\noindent\emph{A large digit in every half.}
Suppose \(r(q_p)=2h\le2k+2\), taking a cyclically combined relation.
Proposition~\ref{tr:degree} gives \(2d+1\le h\le k+1\).
Put
\[
      M_a(x)=\begin{pmatrix}ax&-1\\1&0\end{pmatrix},
      \qquad \rho=(-1)^h.
\]
At \(x=x_p\), conjugate by \(\operatorname{diag}(x,1)\)
and start at \(B\). Since \(M_a M_b=-U(ax)L(-bx)\), this gives
\begin{equation}\label{de:directtransfer}
           M_{a_1}(x)\cdots M_{a_{2h}}(x)=\rho I
\end{equation}
with nonzero integral digits. Write \(M_H\) for the matrix of a
string \(H\) and \(H^\circ\) for the string with its two ends omitted.
The diagonal entries are \(K_H(x)\) and \(-K_{H^\circ}(x)\)
for length at least two. The off-diagonal entries are minus the
continuant of the prefix omitting the last digit and the continuant
of the suffix omitting the first.

Let \(C_H\) be the product of the digits of \(H\), and \(s_H\)
the sum of the reciprocals of the products of consecutive digits
within \(H\), without joining the ends. Take any consecutive half
\(H\) in cyclic order and write \(H'\) for its complement.
We have the polynomial and coefficient identities
\begin{equation}\label{de:lowhalf}
 K_H(x)+\rho K_{(H')^\circ}(x)=C_H x^{h-2d} F_p(x^2),\qquad
 C_{(H')^\circ}=\rho C_H(s_H-\mu).
\end{equation}
Indeed the left side of the first identity vanishes at \(x_p\)
by taking the top left entry after inverting the complementary
product. It is odd for \(h=2d+1\), and for \(h=2d+2\) it is even
with zero constant term since \(\rho=1\). Dividing out \(x^{h-2d}\)
gives a polynomial of degree \(d\) in \(x^2\), as required.
The second identity compares coefficients of \(x^{h-2}\).
In particular \(p\mid C_H\) by primitivity of \(D\).
Call a digit large if \(|a_i|\ge p\).
There are at least two large digits, and each intervening string,
called a gap, has length at most \(h-1\le j+2\).

\smallskip
\noindent\emph{Excluding \(h=5\) by a five-cycle.}
Here \(k=4,5\). Put \(q=q_p\).
Write the two halves as \(P,Q\), so \(M_Q=-\operatorname{adj}M_P\)
at \(\sqrt q\). The two upper right entries coincide as polynomials,
as do the two lower left entries. Indeed each difference has
degree at most two in \(Y=x^2\), zero constant term, and a root
at \(q\) of degree two. Write \(a,b\) for the diagonal entries
of \(M_P\) and \(c,d'\) for those of \(M_Q\). If \(F\) is the monic
minimal polynomial of \(q\), then \(a+d'=\alpha x F(x^2)\) and
\(c+b=\beta x F(x^2)\) for nonzero rational constants, by parity
and degree. The determinant identity \(ab=cd'\) gives
\(c=s a,\ d'=b/s\) with \(s=\beta/\alpha\).

Thus the digits of \(Q\) are those of \(P\) multiplied alternately
by \(s,1/s\), starting at \(s\). This change produces just the
indicated matrix entries by the recurrence, and the digits are
uniquely recoverable over \(\Q(x)\). Indeed the ratio of the top
left entry to the lower left entry has leading term \(a_1 x\)
at infinity, recovering the first digit, and one can then strip
off this first matrix and repeat.
Write \(s=m/n\) in lowest terms. In the full word the odd digits
are divisible by \(n\) and the even digits by \(m\).
Consequently \(c_0 q=|mn|q\) is itself a ten-syllable relation
parameter by diagonal conjugation and, if necessary, negating
one generator's exponents. By Corollary~\ref{co:gap}, \(c_0q<4\).
If \(c_0>1\), repeat the argument at \(c_0 q>2\), where the
new scaling must have modulus one. Thus for \(k=4\) one may
use \(c_0\in\{1,2,3\}\), and for \(k=5\) only \(c_0=1\),
to obtain the identity
\[
     K_P(x)-\sigma K_{P^\circ}(x)
         =\left(\prod_{i=1}^5 a_i\right)x F_{c_0q}(x^2),
         \qquad \sigma=\pm1 ,
\]
with \(P=(a_1,\dots,a_5)\) and \(F_{c_0q}\) the monic minimal
polynomial of \(c_0 q\).

Give the edges of a five-cycle weights \(g_i=1/(a_i a_{i+1})\)
for \(1\le i\le4\), and \(g_5=\sigma/(a_5 a_1)\). Write \(S\)
for their sum and \(T\) for the sum of the products over pairs
of disjoint edges. The displayed identity gives
\(F_{c_0q}=Y^2-SY+T\), so
\[
 (S,T)=
 \begin{cases}
 (c_0+5c_0/(4p),c_0^2/(4p))& (k=4),\\
 (2+5/(4p),6/(4p))& (k=5).
 \end{cases}
\]
Thus \(p\mid\prod_i a_i\) since \(T\prod_i a_i\) is integral.

Select a vertex whose digit is divisible by \(p\), and let
\(u_1,u_2,u_3\) be the three edge weights in order on the remaining
path. The two deleted weights have moduli at most \(1/p\). Writing
\(s_0=c_0\) for \(k=4\), \(s_0=2\) for \(k=5\), we deduce
\[
     |u_1+u_2+u_3-s_0|\le6/p,\qquad |u_1u_3|\le7/p .
\]
After reversal if needed, \(|u_3|\le\sqrt{7/p}<1/20\), so
\(|u_1+u_2-s_0|<1/16\). In particular \(s_0=3\) is excluded.
As the weights are signed reciprocals of positive integers, either
\(u_1=u_2=t=s_0/2\), or \(s_0=1\) and just one of \(u_1,u_2\)
equals one.

In the first case denote the other three weights in order by
\(\alpha=u_3,\beta,\gamma\). The endpoint of \(u_3\) also incident
to \(u_2\) has digit modulus at most two. Thus
\(|\beta|\le2|u_3|/p\) and
\[
       |T-t(S-2t)|=|t\beta+\alpha\gamma|
                        \le 3|u_3|/p<3/(20p).
\]
But the displayed values of \(S,T\) give at least \(1/(4p)\).

In the remaining case \(k=4,c_0=1\). The endpoints of the unique
edge of weight one have digits of modulus one. Along the other
four edges write the weights as
\[
              1/A,\quad 1/(AM),\quad \kappa/(MD),\quad 1/D
\]
for signed integers \(A,M,D\) and \(\kappa=\pm1\).
The three remaining digit moduli are \(|A|,|M|,|D|\), whence
\(p\mid AMD\). Also \(|A|,|D|\ge16\), as each of the four weights
has modulus at most \(1/16\). The equations for \(T,S-1=5T\) give
\[
 AMD=4p(D+\kappa A+\kappa+1+M),\qquad
 (M-4)D+(M-4\kappa)A=5(M+\kappa+1).
\]
If \(\kappa=1\), \(M-4\) divides 30. Thus \(|M|\le34,\ |A+D|\le35\).
This gives \(|AD|\le284p\), whereas \(p\mid AD\) and
\(|A+D|\le35\) imply \(|AD|\ge p(p-35)\).

For \(\kappa=-1\), let \(R=\max(|A|,|D|)\).
If \(p\mid M\), then \(M(A+D-5)=4(D-A)\) gives \(p\le |M|\le8R\),
since \(A+D-5=0\) would require \(A=D=5/2\).
Hence \(|AD|\le40R\) by the first equation.
The smaller modulus is at most 40, so \(R\le40+|A+D|\le45+8R/p\),
contradicting \(R\ge p/8\).
We may therefore assume \(p\mid A\), interchanging \(A,D\) and
negating \(M\) if needed. Neither \(M=4\) nor \(M=-4\) allows
integral solutions. The equations give
\[
          \frac A p=\frac{8}{M+4}+\frac{4(M-1)}{(M+4)D}.
\]
Thus \(|M+4|\le8+|M-1|/4\), giving \(|M|\le17\), and \(D\mid4(M-1)\).
Since \(M=1\) gives \(A/p=8/5\), we have \(|D|\le72\). But then
\(|A|\le5|M|+|M-4||D|<p\), impossible. This excludes \(h=5\).

\smallskip
\noindent\emph{A bound for a gap.}
We now have \(h\ge6,\ j\ge3\). Put \(x=x_p\), so
\(\sqrt2\le x_0<x<2\), with \(x_0>8/5\) for \(j\ge4\).
For \(1\le i\le j-1\), \(S_i(x)\ge S_i(x_0)\ge1\) and
\(0<S_{i-1}(x)/S_i(x)\le x\). Indeed \(S_i\) is monic with
all roots below \(x_0\), the lower bound at \(x_0\) follows from
the sine formula, and \(S_{i+1}>0\). By \eqref{de:directpath},
\[
 \delta:=\frac{S_j}{S_{j-1}}=\frac1{px-w/x}\in(0,1/p),\qquad
 1\le S_{j-1}=(1-x\delta+\delta^2)^{-1/2}<2 ,
\]
using \(S_{j-1}^2-S_jS_{j-2}=1\).

Call a gap special if it contains \(j\) consecutive copies of
\(\eta=1\) or of \(\eta=-1\). When \(j=3\), also call the following
five-digit gaps special, allowing simultaneous negation.
\begin{equation}\label{de:exceptional}
    (1,1,2,1,1),\quad (2,1,1,2,1),\quad (1,2,1,1,2).
\end{equation}
For any other gap its matrix sends
a column \((u,v)^{\mathsf T}\) with \(u\ne0\), \(|v/u|\le1/p\)
to a column \((u',v')^{\mathsf T}\) satisfying
\begin{equation}\label{de:directbound}
                |u'|\ge |u|/2,\qquad |v'/u'|\le64 .
\end{equation}
We prove this for real columns, which suffice.

First suppose that each run of equal unit digits has length at
most \(j-2\). Read the factors in their order of action on the
column, from right to left. On a run of \(l\) units of sign \(\eta\),
write \(z=\eta v/u\) at the start. The first coordinate is multiplied
in modulus by \(S_l-z S_{l-1}\), and the new signed ratio is
\[
             \frac{S_{l-1}-z S_{l-2}}{S_l-zS_{l-1}},
\]
provided the multiplier is positive. For \(z\le1/x\) and
\(1\le l\le j-2\) the multiplier is at least \(S_{l+1}/x>1/2\).
The ratio is positive and increases with \(z\) by
\(S_{l-1}^2-S_l S_{l-2}=1\), so it is at most \(S_l/S_{l+1}\le x\).
For \(z\le0\) the multiplier is at least one. This handles an
initial run and any run beginning with a change of sign.

Group each nonunit digit of sign \(\eta\) with its immediately
following run of \(l\) units of that sign, allowing \(l=0\).
If the incoming ratio has modulus at most \(x\), put
\(t=|a|x-\eta v/u\ge x\). The first coordinate is multiplied
in modulus by \(tS_l-S_{l-1}\ge S_{l+1}\ge1\).
The new signed ratio is
\((t S_{l-1}-S_{l-2})/(t S_l-S_{l-1})\) for \(l\ge1\),
or \(1/t\) for \(l=0\). It is positive and at most \(x\) by the
previous calculation with \(z=1/t\).
Thus only the initial run can cost a factor of two, proving
\eqref{de:directbound} in this case.

It remains to handle a maximal run of \(j-1\) units of sign \(\eta\).
There are at most three other digits in the gap. The recurrence gives
\[
 M_\eta^{j-1}
    =\eta^{j-1} S_{j-1}(-M_\eta^{-2}+\eta\delta M_\eta^{-1}).
\]
After extracting the scalar, write the whole gap as
\(T+\eta\delta E\), replacing the run by \(-M_\eta^{-2}\)
in \(T\) and by \(M_\eta^{-1}\) in \(E\).
Subtract \(\eta\) from each digit directly adjacent to the run.
All altered digits remain nonzero by maximality. Let \(W\) be
the product of the \(m\le3\) remaining matrices with those altered
digits, and \(C\) the product of the absolute values of their
digits, with the empty product equal to one. Direct multiplication
gives
\[
 \begin{array}{c|c|c}
 \text{neighbors of the run}&T&E\ \text{at and beside the run}\\ \hline
 a,\ b&W&M_{a+b-\eta}\\
 a\ \text{only on the left}&W U(-\eta x)&U((a-\eta)x)\\
 b\ \text{only on the right}&L(\eta x)W&L((\eta-b)x)\\
 \text{none}&-M_\eta^{-2}&M_\eta^{-1}.
 \end{array}
\]
In the last column all factors farther from the run remain unchanged.

We record the elementary estimates
\[
     |T_{11}|\ge 2C/3,\qquad
     |T_{ab}|\le30 C,\qquad |E_{ab}|\le15 C\quad (a,b=1,2).
\]
Indeed \(T_{11}=W_{11}\). The top left entry after division by
the signed digit product is \(1,x,x^2-1/(a b)\) or
\(x^3-x/(a b)-x/(b c)\) for the respective altered strings.
This is at least \(S_m(x)\ge1\) when \(m\le j-1\).
In the remaining case \(j=m=3\), three identical unit digits in
the altered string would have to equal \(\eta\), since no altered
neighbor can be \(-\eta\). This gives exactly \eqref{de:exceptional}.
Otherwise \(1/(ab)+1/(bc)\le3/2\), giving a lower bound of
\(x^3-3x/2\ge x/2>2/3\).
Entrywise, for up to three digits \(|W|/C\) is bounded by
\(\left(\begin{smallmatrix}12&5\\5&2\end{smallmatrix}\right)\),
and for up to two by
\(\left(\begin{smallmatrix}5&2\\2&1\end{smallmatrix}\right)\),
by multiplying with \(x\le2\).
The table now gives the bounds, using
\(|a+b-\eta|\le3|a-\eta||b-\eta|\) with at most one other digit
in its first row. Thus the first coordinate after removing the
scalar has modulus at least
\(C|u|(|T_{11}|/C-30/p-15(1+1/p)/p)>C|u|/2\),
using \(p\ge4099\) when \(j=3\) and \(|T_{11}|\ge C\) otherwise.
The second has modulus at most
\(C|u|(30+15/p)(1+1/p)<31 C|u|\).
As \(S_{j-1}\ge1\), this proves \eqref{de:directbound}.

\smallskip
\noindent\emph{Two special gaps.}
A large digit sends \(|v/u|\le64\) to \(|v'/u'|\le1/p\),
multiplying the modulus of the first coordinate by at least
\(px-64\ge p\). If there is no special gap, rotate
\eqref{de:directtransfer} to act first by a large digit.
Starting with \((1,0)^{\mathsf T}\), we get growth by a factor
at least \(p/2\) per large digit, impossible.
If just one gap is special, its complementary product starts
and ends at large digits. The same calculation shows that its
top left entry has modulus at least \(p^2/2\). But this modulus
equals the modulus of the bottom right entry of the special gap
by \eqref{de:directtransfer}. The latter is at most \(4p+4\).
For \eqref{de:exceptional} its modulus is at most \(4^3+8\) directly.
Otherwise, after removing the two end digits the remaining string
is a constant unit run of length \(j-2,j-1\) or \(j\), or a run
of length \(j-1\) with a single extra digit of modulus less than
\(p\) at one end. Use \(S_j<2/p,\ S_{j-1}<2,\ S_{j-2}<4\)
in the recurrence. This is a contradiction.

\smallskip
\noindent\emph{Eliminating the five-digit exceptions.}
Suppose now that \(j=3\) and that one special gap \(W\) is
as in \eqref{de:exceptional}. Then \(h=6,\ p\ge4099\).
Write the cycle as \((a,W,b,Q)\), with \(Q\) of length five.
Both \(a,b\) are divisible by \(p\)
by \eqref{de:lowhalf}. Write \(C=C_W,\ D=C_Q,\ t=s_W-2>0\).
Then
\[
 C_{(Q_1,\ldots,Q_4)}
       =a C(t-5/(4p))+C/W_1,\qquad
 C_{(Q_2,\ldots,Q_5)}
       =b C(t-5/(4p))+C/W_5
\]
by applying \eqref{de:lowhalf} on the two sides of \(W\).
Both moduli exceed \(p\), since \(|Ct|=2,\ |C|\le4\).
Thus \(Q\) cannot itself be one of the exceptions in
\eqref{de:exceptional}. It must contain a special gap by the
preceding argument, hence a unit triple \((\tau,\tau,\tau)\). For a five-digit string \(R\) write
\(l_R=R_1+R_3+R_5\). Directly
\[
        l_W-C(s_W-2)=Ct,\qquad l_Q-D(s_Q-2)=\tau .
\]
The second identity holds in each of the three possible placements
of the unit triple. Also \(K_Q+K_W=(D+C)x F_p(x^2)\).
Indeed the bottom right entry of \(M_a M_W M_b\) is \(-K_W\),
so the sum vanishes at \(x_p\), and parity and degree suffice.
Comparing coefficients of \(x\) and \(x^3\) with \(v=F_p(0)=3/(2p)\) gives
\[
          \tau+Ct=(D+C)(v-\mu+2)=(D+C)/(4p).
\]
Thus \(|D|\le12p+4\), excluding a central unit triple in \(Q\),
since both four-digit products then have moduli greater than \(p\)
and their overlapping digits have modulus one.
After reversal if necessary, \(Q_5=\tau\). Reversal is allowed
because \(M_a^{\mathsf T}=\operatorname{diag}(1,-1) M_a
\operatorname{diag}(1,-1)\). We obtain
\[
   \tau\big(4p(\tau+Ct)-C\big)
             =\tau D=a C(t-5/(4p))+C/W_1 .
\]
The integer \(m=a/p\) is nonzero, with
\(|m|\le(12p+8)/(2p-5)\le7\). Therefore
\[
 p\big(4\tau(\tau+Ct)-mCt\big)=\tau C+C/W_1-5mC/4.
\]
The left side is a multiple of \(p\), whereas the right side has
modulus at most 43. This gives \(5m/4=\tau+1/W_1\), impossible
for \(|W_1|=1,2\).

\smallskip
\noindent\emph{At most six remaining digits.}
Select one block of \(j\) equal unit digits in each of two special
gaps. In cyclic order they have signs \(\sigma,\tau\) and are
separated by strings \(P,Q\) of lengths \(r,s\) with \(1\le r\le s\),
after rotating if necessary. Each separating product contains a
large digit. We have \(r+s=2h-2j=6\), except that for odd \(j\)
and \(h=2d+1\) the sum is four. At \(x=x_p\), put
\[
 z=px-w/x,\quad
 G_\sigma=\begin{pmatrix}1&-\sigma z\\ \sigma z&1+w-px^2\end{pmatrix},
 \quad
 B_p(Y)=p(p-1)Y^2+(1+w-2pw)Y+w^2 .
\]
The recurrence and \eqref{de:directpath} give
\(M_\sigma^j=\sigma^j S_j G_\sigma\).
As \(\det M_\sigma=1\), we have
\(S_j^2 B_p(x^2)/x^2=1\). Thus
\[
         G_\sigma M_P G_\tau
                =\rho(\sigma\tau)^j B_p(x^2) M_Q^{-1}/x^2 .
\]
Compare top left entries, writing \(Y=x^2=q_p\) and
\(\omega=\rho(\sigma\tau)^{j+1}\).

If \(r=1\), write \(P=(a)\). After multiplication by \(x\)
the equation is
\[
 (a-(\sigma+\tau)p)Y+(\sigma+\tau)w
        =-\rho(\sigma\tau)^j B_p(Y) K_{Q^\circ}(x)/x.
\]
For \(s=3\) this is a nontrivial quadratic, impossible since
\(r+s=4\) requires \(d\ge3\) after excluding \(h=5\).
For \(s=5\) the last quotient is \(bceY-b-e\) for the three
inner digits \(b,c,e\). When \(d\ge3\), the resulting cubic could
vanish only for \(d=3\), when it would be proportional to \(F_p\).
Then \(w=1\). Comparing ratios of the second leading coefficient to
the leading coefficient gives \((b+e)/(bce)=j-1\), impossible
since the left side has modulus at most two and \(j\ge4\).

For \(d=2\) we have \(j=3,\ w=1/4,\ \rho=1\). Here
\(B_p(Y)\equiv p(2p-1-w)Y+(1+w)^2-p(1+2w)\pmod {F_p}\).
The constant term after reduction, divided by \(\sigma\tau\), gives
\[
 p(1+2w)(b+e-2bce)+(1+w)(1+2w)bce
                       -(1+w)^2(b+e)+(\sigma+\tau)w=0.
\]
Dividing by \(bce\) shows \(|(b+e)/(bce)-2|\le6/p<1/2\).
The two summands are signed reciprocals of positive integers,
so \(b=c=e=\eta=\pm1\). Then \((\sigma+\tau)w=\eta(1+w)\),
impossible.

If \(r=s=2\), we have \(d\ge3,\ w=1,\ \omega=-1\).
Write \(P=(a,c)\), \(A=\sigma a-p,\ C=\tau c-p\).
Multiplication by \(x^2/(\sigma\tau)\) gives
\[
          (AY+1)(CY+1)-\sigma\tau Y=B_p(Y).
\]
Comparing coefficients yields \(AC=p(p-1)\) and
\(A+C=\sigma\tau-2(p-1)\).
For \(\sigma\tau=1\) the discriminant is \(9-8p<0\).
For \(\sigma\tau=-1\) one of \(A,C\) equals \(-p\), which would
force a zero digit.

If \(r=2,\ s=4\), write \(Q=(d_1,b,e,f)\).
Take the windows \(H\) consisting of \(P\) preceded by \(i\) copies
of \(\sigma\) and followed by \(j+1-i\) copies of \(\tau\),
\(1\le i\le j\). Each window has length \(h=j+3\) and the same
sum \(s_H\). The ratios \(C_{(H')^\circ}/C_H\) therefore coincide
by \eqref{de:lowhalf}. Comparing \(i=1,2\) gives \(d_1=\tau\),
and comparing \(i=j-1,j\) gives \(f=\sigma\).
Sliding the first block back one position reduces to \(r=s=3\).

\smallskip
\noindent\emph{Two separating triples.}
Let \(P=(a,b,c)\), let \(e\) be \(\omega\) times the middle digit
of \(Q\), and put
\(U=\sigma a,\ V=\tau c,\ A=U-p,\ C=V-p\).
The top left equation multiplied by \(x/(\sigma\tau)\) gives
\begin{equation}\label{de:lowquad}
 b(AY+w)(CY+w)-\tau(AY+w)-\sigma(CY+w)+e B_p(Y)=0 .
\end{equation}
Its coefficients must all vanish for \(d\ge3\).
We show the same for \(d=2\).
Here \(j=3,\ \omega=1\), so write \(Q=(d_1,e,f)\) and put
\[
        X=\tau d_1,\quad Z=\sigma f,\quad
        N=b+e,\qquad D_0=(N-4(\sigma+\tau))/24 .
\]
Using \eqref{de:lowhalf} for the four windows consisting of \(P\)
preceded by \(i\) copies of \(\sigma\) and followed by \(3-i\)
copies of \(\tau\), \(0\le i\le3\), yields
\[
          L:=bUV+eXZ=bU+eX=bV+eZ.
\]
Indeed the change in \(s_H\) from \(i=1\) to \(0\) is \(1-1/U\),
giving \(eZ(1-X)=bV(U-1)\). The change from \(i=2\) to \(3\)
gives \(eX(1-Z)=bU(V-1)\).

The constant coefficient in \eqref{de:lowquad} is \(pD_0 F_p(0)\),
so its left side as a polynomial equals \(pD_0 F_p\).
Its leading coefficient and that of
the analogous identity exchanging the two triples give
\[
 \begin{aligned}
   bUV &=p\big(b(U+V)-pN+e+D_0\big),\\
   eXZ &=p\big(e(X+Z)-pN+b+D_0\big).
 \end{aligned}
\]
Adding yields \(L=pN-2pD_0/(2p-1)\).
Also \(bN UV=L(b(U+V)+e-L)\), by expanding
\((L-bU)(L-bV)=e^2XZ\). Substitution gives \(2D_0 bUV=D_0 L\).

If \(D_0\ne0\), then \(2bUV=L=2eXZ\). It follows that
\(e=b(2U-1)(2V-1)\) and \(b=e(2X-1)(2Z-1)\).
All four factors have modulus one, forcing \(U=V=X=Z=1\)
since all digits are nonzero. Hence \(b=e,\ L=N\ne0\).
This contradicts \(L=pN-2pD_0/(2p-1)\), as \(|D_0/N|\le5/24\).
We conclude \(D_0=0\), so all coefficients vanish.

\smallskip
\noindent\emph{The final integer equations.}
For either value of \(a_0\), vanishing of the coefficients in
\eqref{de:lowquad} gives
\begin{align*}
 b+e&=a_0(\sigma+\tau),\\
 (b-a_0\tau)A+(b-a_0\sigma)C&=e(2p-a_0-1),\\
 bAC&=-ep(p-1).
\end{align*}
For \(\sigma=\tau\), \(b=a_0\sigma\) is impossible and
\[
 (b-a_0\sigma)^2(A-C)^2
    =\frac e b\big(eb((a_0+1)^2-4a_0p)+4a_0^2p(p-1)\big).
\]
Thus \(e/b>0\) and \(|b|,|e|<2a_0\).
For \(\sigma=-\tau\), \(e=-b\) and \(AC=p(p-1)\).
The case \(|b|=a_0\) would force one of \(A,C\) to be
\(-p+(a_0+1)/2\). This is a half-integer for \(a_0=4\), and
for \(a_0=1\) the other number would be \(-p\), forcing a zero
digit. If \(|b|>a_0\), both \(A,C\) are negative. By primality
the two positive numbers \(-A,-C\) are \(lp,(p-1)/l\) in some
order with \(l\mid p-1\). The choice \(l=1\) would again force
a zero digit. For \(l\ge2\) the middle equation gives
\[
      |b|=a_0\frac{(l^2-1)p+1}{(l-1)^2p+(a_0+1)l-1}
                       <a_0\frac{l+1}{l-1}\le3a_0 .
\]

Thus \(|b|,|e|<3a_0\) in all cases, and both linear coefficients
are nonzero. By primality \(p\) divides one of \(A,C\), say
\(A\) after interchanging \(A,C\) and \(\sigma,\tau\) if needed.
Write \(A=pt,\ C=-e(p-1)/(bt)\) with \(t\) a nonzero integer.
The linear equation gives
\[
         |bt|\le |e|(3|b|+a_0),\qquad
                p\mid (a_0+1)bt+b-a_0\sigma ,
\]
the latter by clearing denominators and using \(p\nmid e\).
The integer on the right has modulus at most 31 when \(a_0=1\)
and at most 2050 when \(a_0=4\). Hence it vanishes and
\(t=(a_0\sigma-b)/((a_0+1)b)\).
Its modulus is at most one and equality requires \(t=-1\),
which would make \(U=0\). This final contradiction proves
\(r(q_p)>2k+2\). The closure assertion follows from
Theorem~\ref{de:closure}.
\end{proof}

\begin{corollary}\label{de:thresholds}
In the normalization of \cite[Section 4, question (2)]{yaari}, both
\(U_n\) and \(V_n\) are open exactly for \(1\le n\le10\), on the
nonzero parameter spaces or with the marked convention at zero.
For every \(n\) both contain a dense open subset of the respective
space, and \(U_n\) contains a dense set of rational numbers.
\end{corollary}
\begin{proof}
Proposition~\ref{de:first} handles \(n\le10\).
For each \(k\ge4\), Theorem~\ref{de:infinite} supplies
a real witness \(\lambda=q_p/2\) at \(n=2k+3,2k+4\), since the
least syllable count is even at nonzero relation parameters.
The density assertions follow from Theorem~\ref{de:closure}.
\end{proof}

\begin{corollary}[The lower semicontinuous envelope]\label{de:envelope}
In either \(\R\) or \(\C\), with the marked values at zero,
\[
       \lim_{\epsilon\downarrow0}\inf_{|z-q|<\epsilon} r(z)
                =\min\{r(q),\,2m(q)+2\}.
\]
On the real line the set where \(r\) fails to be lower semicontinuous
is a countable set of algebraic irrationals dense in \([-4,4]\).
More precisely, at every real conjugate \(y\) of any \(q_p\) in
Theorem~\ref{de:infinite} there are real \(z\to y\) with
\(r(z)=2k+2<r(y)\). For any interval \(I\subset(0,4)\), the number
of these conjugates in \(I\), for a given \(k,p\), is
\[
                d\int_I\frac{dt}{\pi\sqrt{t(4-t)}}+O(1)
\]
with an absolute implied constant.
\end{corollary}
\begin{proof}
The sublevel set at \(2h+2\) of the left side is
\(\overline{R_h}\), since the finite values of \(r\) are integers.
Theorem~\ref{de:closure} identifies this with the corresponding
sublevel set of the right side. This suffices for \(h\ge2\)
because off zero \(r\ge6\) is even when finite and \(m\ge2\).
At zero the formula is immediate. Thus failure occurs exactly
when \(r(q)>2m(q)+2\), which excludes rationals by
Proposition~\ref{co:short} and requires a continuant root.

Both \(m\) and \(r\) are unchanged under algebraic conjugation,
as every test for a fixed string or word uses integral polynomials.
Thus every conjugate \(y\) has \(m(y)=k\) and \(r(y)>2k+2\).
It belongs to \(\overline{R_k}\) but not to \(\overline{R_{k-1}}\),
so an approaching sequence can have \(r(z)=2k+2\) throughout.

For the count, delete the first two rows and columns of the
tridiagonal matrix in \eqref{de:directpath}. The resulting matrix
has eigenvalues \(2\cos(i\pi/(k-1))\), \(1\le i\le k-2\).
By eigenvalue interlacing the count in \(\sqrt I\) changes by at
most two. Each positive eigenvalue of the original matrix gives
exactly one conjugate by squaring. Counting the equally spaced
angles in \((0,\pi/2)\) and substituting \(t=4\cos^2\theta\)
gives the displayed estimate. This proves density on \([0,4]\)
by taking \(k\to\infty\), and inverting one generator gives the
reflected interval. The real locus of failure is the same under
either choice of ambient space by the envelope formula.
\end{proof}
\subsection{Two small quadratic witnesses}\label{de:small}

The preceding classification uses no finite search. Here are two
smaller witnesses for its first four nonopen thresholds. They also
illustrate the decision procedure in Proposition~\ref{de:decision}.

\begin{theorem}\label{de:quadratic}
Let \(q_*=(27+\sqrt{409})/20\). Then
\[
             m(q_*)=5,\qquad 14\le r(q_*)\le24,
                    \qquad q_*\in R_5'\setminus R_5 .
\]
Thus the sets \(V_n\) and \(U_n\) in \cite[Section 4, question (2)]{yaari}
are both nonopen at \(n=13\) and \(n=14\), with witness \(\lambda=q_*/2\).
\end{theorem}

\begin{proof}
Write \(w=(5,-1,1,-1,2)\). Then
\[
 H=A_z^5 B^{-1} A_z B^{-1} A_z^2,\qquad
 H_{21}=z(10z^2-27z+8).
\]
At \(q_*\) it has the form
\[
 H=\begin{pmatrix}a&b\\0&a^{-1}\end{pmatrix},\qquad
             a=(2q_*-3)/5,\quad b=q_*-2 .
\]
The diagonal entries are different, so \eqref{de:pole} supplies
distinct real parameters approaching \(q_*\) with twelve-syllable
relations. The upper bound at \(q_*\) follows from
Proposition~\ref{co:short}. By Proposition~\ref{tr:degree}, the only
possible cyclically combined lengths below fourteen are ten and twelve.

Here is the finite check excluding them. We specify the enumeration
and its small output so it can be reproduced independently. Its
implementation is \texttt{scripts/depth.py}. Put
\(v=1/q_*=(27-\sqrt{409})/16\). Use the bounds
\[
 (M_0,\ldots,M_5)=(0,1/2,3/4,17/10,51/10,69)
\]
for nonsingular endpoints. The first three positive bounds follow
successively from \(v<0.424\) and \(|x_i|\le v/(1-|x_{i-1}|)\)
while \(|x_{i-1}|<1\), retaining \(0.424\) in the first step.

We describe a backwards interval calculation. All endpoints in the
script are rounded outwards to multiples of \(10^{-16}\), starting with
\[
        0.4235157239902072<v<0.4235157239902073.
\]
If \(n_i+x_{i-1}\) must lie in \([a,b]\), try all nonzero integers
\(t\) from \(\lceil a-M_{i-1}\rceil\) to
\(\lfloor b+M_{i-1}\rfloor\). With \(n_i=t\), intersect
\([a-t,b-t]\) with \([-M_{i-1},M_{i-1}]\). Stop at \(i-1=0\)
with the test that the interval contains zero. Otherwise, for the
resulting constraint \(x_{i-1}\in J\) use \(v/J\) as the next
interval for \(n_{i-1}+x_{i-2}\). Discard empty intervals.

For \(j=4,5\) in order, start at \(i=j\) with
\([-v/M_j,v/M_j]\). This includes all poles and all endpoints
of modulus at least \(M_j\). No interval requiring division contains
zero in these two calculations. The resulting lists are empty at
\(j=4\) and precisely \(w,-w,w^*,-w^*\) at \(j=5\), all four singular.
This proves the bounds and \(m(q_*)=5\).

If the two strings in \eqref{de:middle} are singular, then \(j=5\).
By interchanging generator types, rotating, reversing the word and
negating all exponents as needed, write the relation as
\(H B^N H' B^M=I\), with \(H\) as above. These operations preserve
relations, since simultaneous negation is conjugation by \(S\) and
reversal is inversion followed by simultaneous negation.
The second five-syllable block is one of the same four possibilities.
The diagonal equation forces
\(H'=\left(\begin{smallmatrix}a^{-1}&\pm b\\0&a\end{smallmatrix}\right)\).
Thus
\[
                         a^2N+(1\pm1)ab+M=0.
\]
The minus sign is impossible as \(a^2\notin\Q\) and \(N\ne0\).
The plus sign gives \((N,M)=(-40/3,4/3)\) by comparing coefficients
of \(1,q_*\).

In the remaining case take \(N>0\) of maximum modulus, changing
all signs if necessary. By reversal we may place the smaller of the
two real endpoints on the left, so \eqref{de:balance} gives
\[
  1\le N\le 2M_j,\qquad x(L)\in[-M_j,-N/2],\qquad x(R)=-N-x(L).
\]
Apply the same backwards enumeration, first to \(L\), then to \(R\)
using the forward interval for \(x(L)\). Now cap every digit by \(N\)
in modulus. At a step with \(x_i\) in an interval meeting zero and
\(i\ge1\), split the interval using
\(|x_i|\ge v/(N+M_{i-1})\). The counts are
\[
\begin{array}{c|rrr}
 j & (N,L) & (N,L,R) & D_{2j}=1\\ \hline
 4&21&2&1\\
 5&314&0&0
\end{array}
\]
where the last column tests the prefix of \((L,N,R^*)\).
Writing \(v_t=(t,-1,1,-1)\), the two triples are
\((7,v_2,v_5)\) and \((10,v_2,v_2)\). Only the latter passes this
prefix test. Its inner exponent \(e\) in Proposition~\ref{co:short}
is \(8-5q_*/2\), which is irrational. Thus neither candidate closes.
All tests after interval enumeration reduce exactly modulo
\(10q_*^2-27q_*+8=0\).
\end{proof}

\begin{proposition}\label{de:smallfour}
For \(q_0=(17+\sqrt{249})/20\),
\(m(q_0)=4\) and \(q_0\in R_4'\setminus R_4\).
\end{proposition}
\begin{proof}
Take \(q_0=(17+\sqrt{249})/20\) and \(w=(5,-1,1,-2)\).
At \(q_0\), using the matrices in Theorem~\ref{de:closure}, we have
\[
  H=A_{q_0}^5 B^{-1} A_{q_0} B^{-2} J
    =\begin{pmatrix}a&b\\0&d\end{pmatrix},\qquad
  (a,b,d)=\bigl(q_0(2q_0-3),\,1-q_0,\,q_0(6-5q_0)\bigr).
\]
Indeed \(D_4(w;q_0)=1-17q_0+10q_0^2=0\).
Since \(ad=-q_0<0\), the pole argument gives \(q_0\in R_4'\)
already over the reals. By Proposition~\ref{tr:degree} the only
possible cyclic length at most ten is ten.

Repeat the backwards calculation of Theorem~\ref{de:quadratic} with
\[
  0.6101330809702499<v=1/q_0<0.6101330809702500,\quad
  (M_0,\ldots,M_4)=(0,0.62,1.6,5.1,35).
\]
The first two positive bounds follow by substitution using \(v<0.611\).
Starting at \(j=3,4\) with \([-v/M_j,v/M_j]\) leaves respectively
no lists and the four singular lists \(w,-w,w^*,-w^*\).
For the nonsingular case at \(j=4\), the \(273\) pairs \((N,L)\)
give just the following triples and prefix values.
\[
\begin{array}{rccr}
 N & L & R & D_8 \\ \hline
10 &(1,-1,1,1)&(10,-1,1,-2)&(-5+3q_0)/4\\
34 &(-1,-1,1,-1)&(-1,1,-10,1)&(18-11q_0)/5
\end{array}
\]
Neither prefix value is one. The same script
\texttt{scripts/depth.py} checks both quadratic examples.

In the singular case arrange the first block as in the previous proof.
The relation would give
\[
 H B^N H' B^M=q_0 I,\qquad H'=J W',
\]
where \(W'\) is the other four-syllable block starting at \(B\).
This follows from \(J B^N J=q_0 A_{q_0}^N\).
Since \(J W'=(J W' J^{-1})J\), the four possibilities for \(H'\)
come from the same four singular strings. All have upper right entry
\(b\), and the diagonal possibilities are \(\pm(a,d)\) and
\(\pm(d,a)\). The diagonal equation forces \((-d,-a)\).
The upper right equation now reads
\(M/N=a^2/q_0=(13-6q_0)/25\), which is irrational.
This proves \(q_0\in R_4'\setminus R_4\) and yields the stated
failure of openness at \(\lambda=q_0/2\).
\end{proof}

\subsection{A lower bound for almost all fractions in every interval}

Use natural logarithms here. For \(H\) sufficiently large let
\[
       \kappa(H)=\max\{h\ge2:(h+3)!\,h^3\le\log H\}.
\]
In particular \(\kappa(H)\sim\log\log H/\log\log\log H\) by Stirling's
formula.

\begin{theorem}\label{de:height}
Let \(I\) be any interval of positive length contained in \((-4,4)\).
Sample the reduced fractions \(q\in I\) of positive denominator at most
\(H\), giving each equal weight. The same conclusions hold when the
denominator is required to be exactly the integer \(H\).
With \(h=\kappa(H)\), outside a proportion \(O_I(\exp(-c h^3))\) one has
\[
                    m(q)\ge h+1,\qquad r(q)\ge 2h+4,
\]
where \(c>0\) is absolute. All these parameters admit a relation.
\end{theorem}

For a bounded subset \(X\) of \(\C\), let \(N(X,\epsilon)\) be the
minimum number of real intervals of length \(\epsilon\) needed to
cover its projection onto the real axis. In the estimates below
\(E_k,R_h\) are the complex sets. Using the projection allows
nonreal roots in the factorization of a polynomial evaluated at a
real point.

\begin{lemma}\label{de:cover}
Put \(t_1=1\) and, for \(k\ge2\), let
\[
      b_i=\max(i-1,k-i),\qquad
      t_k=1+d_k\sum_{i=1}^k t_{b_i},\qquad
      T_h=1+(2h+2)h\,t_h .
\]
Then for \(0<\epsilon\le1\)
\begin{align*}
 N(E_k,\epsilon)&\le \exp(O(k^2))\,\epsilon^{-1+1/t_k},\\
 N(R_h\cup E_h,\epsilon)&\le \exp(O(h^2))\,\epsilon^{-1+1/T_h}.
\end{align*}
Moreover \(t_k=O((k+1)!)\) and \(T_h=O((h+3)!)\).
\end{lemma}

\begin{proof}
When \(Y\) is a root of \eqref{de:match} the modulus of
\eqref{de:split} there is at most \(8^k/|n_i|\), since \(|Y|\le4\)
and the number of matchings is at most \(2^k\).
The split polynomial is monic of degree \(d_k\) with all zeros in
\(E_{b_i}\), including any zero at the origin. Thus if
\(\operatorname{Re}Y\) has distance at least \(\delta\) from the
projection of \(E_{b_i}\), then
\begin{equation}\label{de:digit}
                 |n_i|\le8^k\delta^{-d_k}.
\end{equation}

Induct on \(k\), writing \(A_k\) for the multiplicative factor in
the first estimate and taking \(A_1=1\). For each \(1\le j<k\) cover
the \(\delta_j\)-neighborhood of the projection of \(E_j\), where
\(\delta_j=\epsilon^{t_j/t_k}\). Since \(\epsilon\le\delta_j\), the cost
in intervals is at most
\[
 4(\delta_j/\epsilon)N(E_j,\delta_j)
             \le4A_j\epsilon^{-1+1/t_k}.
\]
Every remaining point from \(E_k\) requires a length \(k\) string.
Use \eqref{de:digit} separately at each position with
\(\delta=\delta_{b_i}\). The number of possible roots is at most
\[
         d_k (2\cdot 8^k)^k
         \epsilon^{-(d_k/t_k)\sum_i t_{b_i}}
       = d_k (2\cdot 8^k)^k\epsilon^{-1+1/t_k}.
\]
Hence we may take
\(A_k=4\sum_{j<k}A_j+d_k(2\cdot8^k)^k=\exp(O(k^2))\).
Using the length on each side of the cut in \eqref{de:digit} matters
here. Each index \(j\) occurs as \(b_i\) at most twice, so
\(t_k\le1+k\sum_{j<k}t_j\), giving the factorial bound by summation.

For the second estimate cover the
\(\delta=\epsilon^{t_h/T_h}\) neighborhood of the projection of
\(E_h\) at cost at most \(4A_h\epsilon^{-1+1/T_h}\). For the remaining
points of \(R_h\), cut a cyclic relation of length \(2j+2\le 2h+2\)
opposite a largest exponent. The resulting length \(2j+1\) string
has that exponent in the middle. By \eqref{de:digit} its modulus
is at most \(8^{2h+1}\delta^{-h}\). This bounds every exponent in
the cyclic relation. Counting these words and at most \(j\) roots
per word by \eqref{de:match} gives at most
\(\exp(O(h^2))\delta^{-(2h+2)h}\) points. This proves the estimate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{de:height}]
At \(\epsilon=1/(2H)\), Lemma~\ref{de:cover} covers all exceptions
by at most \(O(H\exp(-c_0 h^3))\) intervals for some absolute \(c_0>0\).
Indeed \(\log H/T_h\gg h^3\) and the factor \(\exp(O(h^2))\) is
absorbed. Each interval contains at most one fraction per denominator.
For a denominator \(b\), inclusion-exclusion gives
\[
  \#\{a:a/b\in I,\ \gcd(a,b)=1\}
       = |I|\varphi(b)+O(2^{\omega(b)}),
\]
where \(\omega(b)\) counts the distinct prime divisors of \(b\).
Here \(2^{\omega(b)}\le2\sqrt b\) by counting divisors, and
\(\varphi(b)/b\ge1/(1+\omega(b))\) by bounding the \(i\)-th prime
divisor below by \(i+1\). Thus the total sample size is
\(\gg_I H/\log H\) for denominator \(H\), or \(\gg_I H^2/\log H\)
by summing over \(H/2\le b\le H\). In both cases the proportion is
\(O_I((\log H)\exp(-c_0 h^3))\), as required since
\(\log\log H=O(h\log h)\). The least syllable count of a relation
at a nonzero parameter is even by cyclic combination.
\end{proof}

\subsection{Real parameters of prescribed exact degree}

The degree cutoff in Corollary~\ref{de:four} includes the rationals.
We now fix the degree itself. For \(d\ge2\) define
\begin{equation}\label{de:radius}
   2d\alpha_d+\arcsin(\tan\alpha_d)=\pi,\qquad
   0<\alpha_d<\frac{\pi}{2d+1},\qquad R(d)=4\cos^2\alpha_d .
\end{equation}
Existence and uniqueness follow by strict increase of the left
side, using \(\arcsin(\tan\alpha)>\alpha\) for
\(0<\alpha<\pi/4\). These radii increase to four with
\(4-R(d)\sim\pi^2/d^2\). For a real algebraic number \(z\), let
\(\mathcal H(z)\) be the largest absolute coefficient of its
primitive integral minimal polynomial.

\begin{theorem}\label{de:exact}
For every \(d\ge2\) the real relation parameters of degree exactly
\(d\) are dense in \([-R(d),R(d)]\), where \(R(2)=1+\sqrt3\).
In each open interval \(I\) meeting this closed interval there are
\(\gg_{I,d}H^2\) distinct such parameters with
\[
        \mathcal H(z)\le H,\qquad r(z)\ge2\kappa(H)+4,\qquad
        m(z)\ge\kappa(H)+1
\]
for all sufficiently large \(H\). In some interval about zero
depending on \(d\), the same conclusions hold with all conjugates
real. In particular every open interval meeting \((-4,4)\)
contains relation parameters of every sufficiently large exact degree.
\end{theorem}

\begin{proof}
For a string \(\mathbf a\) of \(2d-1\) nonzero integers, put
\(\mathbf n=(a_1,-a_2,a_3,\ldots,-a_{2d-2},a_{2d-1})\) and
\[
  G(z)=zD(\mathbf n;z),\qquad
  G(x^2)=(-1)^{d-1}xK_{2d-1}^{\mathbf a}(x).
\]
Here the superscript records the digits for the usual recurrence
in Section~\ref{co:sec}. The second identity follows from
\eqref{co:change}. The polynomial \(G\) has degree \(d\), integral
coefficients and zero constant term.

Let \(W\) be the alternating product with digits \(\mathbf n\)
starting at \(A_z\). Its lower left entry is \(G(z)\). The
unipotent \(WBW^{-1}\) has lower left entry \(-G(z)^2\).
If this is nonzero, conjugating by an upper translation commuting
with \(B\) makes the upper left entry one and hence gives
\(A_{-G(z)^2}\). Thus every root of \(G(z)=r\), with \(r\in\Q\)
and \(0<|r|<2\), gives a nonfree subgroup by
Corollary~\ref{rel:rational}. The ambient group cannot be free by
the Nielsen--Schreier theorem. This works for all conjugates, even
nonreal ones.

\smallskip
\noindent\emph{Choosing the digits.}
For any transcendental \(z\in(0,R(d))\), put
\(x=\sqrt z=2\cos\alpha\), so \(\alpha_d<\alpha<\pi/2\).
Transcendence guarantees that no continuant vanishes during the
construction. With all digits equal to one we have
\(S_i(x)=\sin((i+1)\alpha)/\sin\alpha\).
For \(\alpha\le\pi/(2d+1)\) this choice already gives
\[
        |G(z)|=2\cot\alpha\,\sin(\pi-2d\alpha)<2
\]
by \eqref{de:radius}, since \(0<\pi-2d\alpha<\arcsin(\tan\alpha)\).

Otherwise put \(l=\lfloor\pi/\alpha\rfloor-1\), so that
\(1\le l\le2d-1\). Start with \(l\) unit digits.
For \(\beta=\pi-(l+1)\alpha\in[0,\alpha)\) we have
\[
      0<K_l=S_l(x)=\frac{\sin\beta}{\sin\alpha}\le1,\qquad
      K_{l-1}=\frac{\sin(\beta+\alpha)}{\sin\alpha}\ge K_l .
\]
For \(l=1\) the latter follows from \(K_0=1\). Otherwise
\(\alpha\le\pi/3\) and \(\beta+\alpha/2<\pi/2\), so the sine
difference is positive. At each further step, given
\(|K_{i-1}|\ge |K_i|>0\), choose an integer \(a_{i+1}\) nearest to
\(K_{i-1}/(xK_i)\). Its target has modulus at least \(1/x>1/2\),
so the chosen integer is nonzero. The recurrence gives
\[
                |K_{i+1}|\le(x/2)|K_i|<|K_i|.
\]
We reach \(2d-1\) digits with \(0<|G(z)|\le x<2\).
Inversion of \(A_z\) allows reflection to negative parameters.

The radius is sharp for this particular polynomial construction.
If \(R(d)\le z<4\), then \(0<\alpha\le\alpha_d\) and
\(S_i(x)>0\) through \(i=2d-1\). For any digits, induction gives
\[
     \left|\frac{K_i}{K_{i-1}}\right|
           \ge\frac{S_i(x)}{S_{i-1}(x)}>0
\]
by the reverse triangle inequality and \(|a_i|\ge1\).
Thus \(|G(z)|\ge xS_{2d-1}(x)\ge2\).
Indeed \(\sin(2d\alpha)\ge\tan\alpha\) here, since
\(\arcsin(\tan\alpha)\le 2d\alpha\le\pi-\arcsin(\tan\alpha)\).
For the first inequality one may use
\(\arcsin(\tan\alpha)\le2\alpha\) on \([0,\pi/4]\).
For \(d=2\) the unit polynomial is \(z(2-z)\), giving the stated
\(R(2)\). No upper bound on arbitrary relation parameters of degree
\(d\) is implied by this restriction on \(G\).

\smallskip
\noindent\emph{Forcing the exact degree and counting.}
After reflection if needed, choose a transcendental point of
\(I\cap(0,R(d))\) and fix the resulting \(G\). By continuity there
is a compact subinterval of positive length on which \(G\) is
strictly monotone with image \(D\subset(-2,2)\setminus\{0\}\).
Choose a prime \(p\) not dividing the leading coefficient of \(G\).
Take reduced \(r=a/b\in D\) with \(b=pl\le X\), \(p\nmid l\).
The reciprocal polynomial of \(bG-a\) is Eisenstein at \(p\).
Every root therefore has exact degree \(d\).
There are \(\gg_{D,p} X^2\) such rationals. Indeed, the preceding
inclusion-exclusion count uses \(\varphi(pl)=(p-1)\varphi(l)\)
and
\[
 \sum_{\substack{l\le Y\\p\nmid l}}\varphi(l)
  =\frac{1-1/p}{2}Y^2
       \prod_{\substack{\ell\ {\rm prime}\\\ell\ne p}}(1-\ell^{-2})
          +O_p(Y\log(2Y)).
\]
This follows by inserting
\(\varphi(l)=\sum_{e\mid l}\mu(e)l/e\)
and summing integers coprime to \(p\) up to \(Y/e\).

The heights are at most \(C_G X\) since \(|a|<2b\). Take
\(X=H/C_G\) with \(C_G\ge1\). The image rationals are separated
by \(X^{-2}\), so a fixed Lipschitz bound for \(G\) on the
chosen interval gives separation \(\gg_{I,d}H^{-2}\) between
the selected roots. By Lemma~\ref{de:cover} at a sufficiently small
constant multiple of \(H^{-2}\), the two length conditions exclude
only \(o(H^2)\) choices, since
\(T_{\kappa(H)}=O((\kappa(H)+3)!)\).
Finally, for all unit digits the polynomial \(G\) has simple
real zeros at zero and at \(4\cos^2(i\pi/(2d))\), \(1\le i<d\).
Hence all roots of \(G-r\) remain real for sufficiently small
\(|r|\). Use this fixed polynomial near zero and reflect to conclude.
\end{proof}

Theorem~\ref{de:exact} gives growing intervals of density as \(d\)
increases. This argument does not bound the index of the generated group.
\section{Which subwords are forced at the Riley boundary?}\label{bd:sec}

This section extends the results on complex parameters in the collected
edition. It treats both the unit-exponent conclusion and the more
restrictive periodic conclusion in Yaari's question
\cite[Theorem~1.2 and Section~4, question~(1)]{yaari}.
The proof uses external results on Kleinian groups, including the
2023 revision of Bowditch's preprint \cite{ct:bow} for compressible
degenerate ends. The \hyperref[ver:boundary]{verification appendix}
records the scope of the separate Lean arguments.

Use \(\rho_q(a)=L(q),\ \rho_q(b)=U(1)\) as before.
When we act on hyperbolic three-space we take their projective classes.
A pair of shears with nonzero parameters has the same marking up to
conjugacy as this pair with \(q\) equal to their product, after fixing
the names of the lower and upper generators.
Let \(\mathcal R'\) denote the locus of discrete, projectively faithful
representations in this parameter plane. This agrees with the
nonzero free discrete locus. Indeed a noncommuting generating pair
of a free group is a basis, and a free subgroup of \(\SL(\C)\)
contains no \(-I\). Conversely a projectively faithful marking is
faithful. Passing between the two matrix groups preserves discreteness.

We use the identification of \(\mathcal R'\) with the closure of
the Riley slice \cite[Section~4, question~(1)]{yaari}. In particular,
its boundary points give free discrete groups. Parameters with an
additional maximal parabolic class are dense on this boundary
\cite[p.~220]{cu:ems}. The applicable density theorem is that of
Canary, Culler, Hersonsky and Shalen
\cite[Corollary~16.4]{bd:cchs}. For the Riley slice the pared core
is a genus-two handlebody with the two annuli marked by \(a,b\).
Its remaining boundary is a connected four-holed sphere, as checked
below. A maximal cusp pinches one further essential nonperipheral
curve. Convergence of the marked groups gives convergence of
parameters since the lifts of the two generators of trace two
satisfy \(q=\operatorname{tr}(\rho_q(ab))-2\).

For a reduced word, a syllable is a maximal nonzero power of one of
the generators. Fix \(q_*\in\partial\mathcal R'\).
Call a nonempty finite string of syllables \emph{forced} if there
is a neighborhood of \(q_*\) in which \emph{every} nonempty reduced
word of value \(\pm I\) contains this string as consecutive complete
syllables. The words are linear, without rotating them, and the
exponents at the two ends of the string must also match.
We say \emph{forced up to inversion} when either the string or its
inverse must occur. We use the inverse of a word in the group sense,
reversing order and changing all signs.

\begin{theorem}[Forced subwords]\label{bd:theorem}
At every \(q_*\in\partial\mathcal R'\) and for every \(N\ge1\),
every projective relation sufficiently near \(q_*\) contains
\(N\) consecutive complete syllables with all exponents in
\(\{1,-1\}\). In fact the following lists are exact.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
\item
At an additional cusp choose a cyclically reduced generator \(W\)
of its maximal parabolic subgroup, up to conjugacy.
The strings forced up to inversion are the factors of the periodic
words \(W^\infty,(W^{-1})^\infty\). Here we take their union.
The directed forced strings are the intersection of their two
factor sets.
\item
At any other boundary point there is an irrational number
\(0<\beta<1\). For either choice of the first generator take
alternating generators with successive exponents
\begin{equation}\label{bd:code}
                   (-1)^{\lfloor x+j\beta\rfloor},
            \qquad 0\le j<n,\quad x+j\beta\notin\Z .
\end{equation}
As \(x\) varies these are precisely the forced strings of length
\(n\). The same list works up to inversion. It has \(4n\) distinct
directed strings. The number \(\beta\) is uniquely determined.
\end{enumerate}
Both classifications remain valid if the test uses only relations
of value \(I\). For each forced string, or pair of inverse strings
forced together, the words avoiding the indicated occurrences have
operator norm at least \(\lambda^s\), uniformly in some neighborhood
of \(q_*\), for some \(\lambda>1\), where \(s\) is the syllable count.
\end{theorem}

\begin{corollary}\label{bd:yaari}
For a nonempty cyclically reduced \(V\) involving both generators,
arbitrarily high powers of \(V\) are forced up to inversion at \(q_*\)
if and only if \(\rho_{q_*}(V)\) is parabolic projectively.
Allowing cyclic shifts of the period gives the same test.
In particular the opposite-sign powers in part~(1) of
\cite[Theorem~1.2]{yaari} occur in this sense exactly at \(q_*=4\).
The same-sign test gives \(-4\), and the commutator test gives
\(\pm2i\). Part~(2), with arbitrary unit exponents, holds at every
boundary point. The least syllable count tends to infinity there.
\end{corollary}

We prove the geometric assertion first, derive expansion for words
omitting a specified pattern, and then show why no other patterns can
be forced. The proof will also give an effective form of the
unit-exponent assertion. At an additional cusp the last subsection
obtains the sharp leading constant for powers of the peripheral word.

\subsection{Two ends with the same ideal limit}\label{ct:geometry}

Write \(F=\langle a,b\rangle\) for the abstract free group, \(T\) for
its Cayley tree, and \(\partial F\) for the space of ends of \(T\).
Call a ray \emph{alternating} if consecutive letters have different
generator names, with either sign allowed. A \emph{power tail} is a
ray which eventually repeats a single letter.

\begin{proposition}\label{ct:twoends}
Let \(\rho:F\longrightarrow\mathrm{PSL}_2(\C)\) be discrete and faithful,
with both generators parabolic. Suppose \(x,y\in\partial F\) are distinct
and the two ends of the line \((x,y)\) have the same limit under the
orbit map \(g\mapsto\rho(g)o\) into \(\mathbb H^3\).
Every end of this line which is not a power tail is eventually
alternating. In particular, if the line contains a change of generator,
it contains arbitrarily long alternating segments.
\end{proposition}

We give the geometric details of the proof. The input concerning
compressible ends is Bowditch's bilipschitz theorem
\cite[Theorem~4.5.2, p.~194]{ct:bow}, in the 2023 revision of his
preprint. We check the model hypothesis in the published
Cannon--Thurston theorem of Mj \cite[Theorem~5.6, pp.~41--42]{ct:mj}.

\paragraph{The compact core and its marking}
Let \(M=\mathbb H^3/\rho(F)\). By relative tameness
\cite[Theorem~1.4.4, p.~16]{ct:bow}, the noncuspidal part of \(M\)
has a compact core \(H\) with product ends, and the parabolic locus on
\(\partial H\) consists of annuli. There are no torus cusps since
\(F\) has no \(\Z^2\). The core is an orientable irreducible
handlebody of genus two. Indeed its interior is homeomorphic to \(M\).
Compressing along disks until the boundary is incompressible leaves
only balls. Otherwise the loop theorem and van Kampen would embed a
closed positive-genus surface group into a free group. Gluing back
the handles gives the assertion, with the genus read off from the rank.

The two distinguished annuli have cores representing \(a,b\) up to
conjugation and inversion, since these are primitive and belong to
distinct maximal parabolic classes. Remove just the interiors of these
annuli, keeping any further annuli on the resulting surface \(S\).
The complement is connected. Otherwise the oriented boundary of a
component would give a nontrivial relation between the two classes in
\(H_1(H;\Z)\). Thus \(S\) is a four-holed sphere.

In fact \(S\) compresses. If \(\pi_1S\) injected into \(F\), consider
the cover of the two-petal rose corresponding to its image. Each of the
four boundary classes is conjugate in \(F\) to a letter, so after
removing the initial and final inverse paths its cyclic path in the
cover is a single loop edge. The four loop edges are distinct, since
the four boundary classes are pairwise nonconjugate even up to
inversion in \(\pi_1S\). They give four independent homology classes,
whereas \(\pi_1S\) has rank three.

The loop theorem now gives a compressing disk with boundary in
\(\operatorname{int}S\). Its boundary separates the four holes into
two pairs. Abelianization in \(H\) forces each pair to come from a
single annulus. The disk therefore separates \(H\) into two solid
tori. In each one the distinguished annulus runs once longitudinally,
since a proper power in that torus could not represent a primitive
element of \(F\). Take a meridian disk in each torus disjoint from
the scar of the separating disk and meeting its annulus in one
spanning arc. Their traces on \(S\) are disjoint arcs \(\alpha,\beta\),
each joining the two holes of its own pair. Cutting \(H\) along the
two meridian disks gives a ball. Consequently signed crossings with
\(\alpha,\beta\) read the image of a path in the dual tree, and for
closed paths they read its conjugacy class in \(F\).

This disk basis agrees with the given basis up to simultaneous
conjugation, inversion of individual generators and interchange.
Indeed, after adjusting signs and conjugating, it has the form
\(a,w b w^{-1}\). Take \(w\) shortest in
\(\langle a\rangle w\langle b\rangle\), using a further simultaneous
conjugation by a power of \(a\) if necessary. If \(w\) is nonempty
it starts with a \(b\)-letter and ends with an \(a\)-letter. Expanding
any reduced product of nonzero powers of these two basis elements
leaves every occurrence of \(w\) and \(w^{-1}\) uncancelled, so the
subgroup cannot contain \(b\). If the disk basis read at a cut ball
\(D\) is \(uau^{-1},ubu^{-1}\), taking \(u^{-1}D\) as the identity
ball gives the original basis. This identifies the dual tree
\(F\)-equivariantly with \(T\).

\paragraph{Reading simple geodesics}
View the holes as punctures and straighten the two ideal arcs for a
complete finite-area hyperbolic metric. After truncation this isotopy
extends across a collar, so we can still use these arcs as the disk
traces. An essential nonperipheral
simple closed geodesic on \(S\) either misses both arcs or crosses them
alternately, also across the cyclic join. To see this, use the model
\[
  (\R^2\setminus\Z^2)/
       \langle z\longmapsto 2u-z:\ u\in\Z^2\rangle .
\]
We can take \(\alpha,\beta\) to be the images of the horizontal unit
segments at heights zero and one. Indeed, cutting along either such
system of two arcs joining disjoint pairs gives an annulus with the
same boundary identifications. Every essential simple closed curve
has a straight representative of rational or infinite slope
\cite[p.~6]{ct:ls}. A horizontal one misses both arcs. Every other
one meets successive integer horizontal levels, so the letters read
are cyclically alternating. The resulting word is already cyclically
reduced. Its length is a lower bound for the number of crossings of
any representative of that class. The geodesic representative
minimizes intersections with each ideal arc, so it achieves this
bound. Its crossing word is therefore the same up to cyclic change
and reversal of orientation.

The same alternation holds along every leaf in the support of a
compactly supported filling measured lamination without closed leaves
on \(S\). Indeed, approximate the measure by weighted simple closed
geodesics \cite[p.~710]{ct:klarreich}. Each finite transverse crossing
pattern on a leaf occurs on some approximant. In the universal cover
an open set of geodesics following the chosen compact segment and
making exactly those crossings has positive transverse measure,
hence positive measure for sufficiently close approximants.
Here the lifts of the ideal arcs are locally finite on compact sets.
Each half-leaf makes infinitely many crossings. Otherwise its forward
limit set in the unit tangent bundle would support a nonempty
sublamination disjoint from the arcs. The support is minimal, and
it cannot lie in the annulus cut out by the arcs, since it fills.

\paragraph{Ordinary and relative boundaries}
For \(J=F\), or for a finite-index subgroup \(J\), use the canonical
identification \(\partial J=\partial F\). Write \(P_J\) for a set of
representatives of all maximal parabolic subgroups of \(\rho(J)\),
regarded as subgroups of \(J\). They are maximal cyclic, form a
malnormal family, and are quasiconvex. Thus the relative boundary is
the quotient
\[
  \pi_J:\partial F\longrightarrow \partial(J,P_J)
\]
collapsing just the two ends of each conjugate peripheral axis
\cite[Theorem~1.3, p.~1]{ct:manning}. The same pairs occur at finite
index, since a positive power of every parabolic lies in \(J\).

We record how to use this boundary description for an orbit.
Suppose that \(J\) acts properly on a proper hyperbolic space \(X\)
and \(f:\partial F\to\partial X\) is continuous and \(J\)-equivariant
with at least three image points. If \(j_i\in J\) tends to \(x\in\partial F\)
in the tree, then \(j_i o_X\to f(x)\). Indeed, after taking subsequences
let \(j_i^{-1}\to y_0\) in the tree and
\(j_i^{\pm1}o_X\to z_\pm\) in the visual compactification. Pick
\(u\ne y_0\) with \(f(u)\ne z_-\). By the convergence action property
in the two spaces,
\[
        f(x)=\lim_i f(j_i u)=\lim_i j_i f(u)=z_+ .
\]
The argument applies to every subsequential limit. In particular it
applies to \(\pi_J\) in the universal cover of an augmented core
(the core with its cusps attached), whose boundary is the relative
boundary \cite[Theorem~5.6, p.~42]{ct:mj}.

\paragraph{Geometrically finite groups}
In this case the relative boundary for \(F\) identifies equivariantly
with the limit set \cite[p.~3]{ct:mj}. The orbit observation gives
\(\pi_F(x)=\pi_F(y)\), so the line is a peripheral axis.
For the two original cusps the line has just one generator name.
Any further cusp is represented by the core of an additional annulus
on \(S\). This is an essential nonperipheral simple closed curve with
nontrivial image in \(F\), so its cyclic word alternates by the
crossing argument. The entire axis then alternates.

\paragraph{A cover of the degenerate end}
Suppose \(M\) is geometrically infinite. There are no further annuli.
Indeed, cutting along a further annulus would leave two pairs of
pants, whose ends are necessarily geometrically finite
\cite[p.~22]{ct:bow}. Thus there is a unique noncuspidal end and
it is degenerate. Pass to
\[
       J=\ker\big(F\longrightarrow\Z/2,\quad a,b\longmapsto 1\big).
\]
The induced cover \(S'\to S\) is connected and each of the four
punctures has just one preimage, since its peripheral loop has
nonzero image in \(\Z/2\). Hence \(\chi(S')=-4\) and \(S'\) has
genus one and four punctures. The lifted end of
\(M'=\mathbb H^3/\rho(J)\) is connected. The two groups have the
same limit set, so a fixed-radius neighborhood of the convex core
has twice the volume in the cover. Geometric finiteness is therefore
equivalent in the two manifolds, and the unique lifted end is
degenerate. Its surface has complexity \(3\cdot1-3+4=4\). Thus we
use Bowditch's analysis of compressible degenerate ends only at
complexity at least two.

Fix the product marking lifted from the end of \(M\). Bounded-length
simple curves exiting in this marked end determine a unique point
\(\omega\) of the curve graph boundary of \(S'\)
\cite[Propositions~1.5.2--1.5.3, pp.~21--22, and
3.7.2--3.7.3, pp.~164--165]{ct:bow}. The curves are labelled by
their free homotopy classes \emph{in the product end}. This avoids
the ambiguity of changing representatives by disk twists in the
compact core \cite[pp.~19--20]{ct:mj}. By Klarreich's identification
\cite[Theorems~1.3--1.4, pp.~707--708]{ct:klarreich}, as described in
\cite[p.~25]{ct:bow}, \(\omega\) gives the unmeasured support
\(\lambda'\) of the ending lamination. It is minimal and filling
and has no closed leaves. To see compact support, normalize each
cusp translation to \(z\mapsto z+1\) in the upper half-plane.
A semicircle reaching height greater than \(1/2\) intersects its
unit translate, so no simple closed geodesic enters a sufficiently
deep such cusp. The same exclusion holds for limits of weighted
simple closed geodesics by weak convergence of transverse measures.

The deck involution of \(M'\) is an isometry and on the product end
acts by the deck involution \(\iota\) of \(S'\) on every level.
Applying it to an exiting sequence proves \(\iota\omega=\omega\).
With the metric lifted from \(S\) it follows that
\(\iota\lambda'=\lambda'\) as geodesic laminations. Thus the projection
of \(\lambda'\) to \(S\) has no transverse self-intersections.
It is minimal and fills, since a disjoint essential curve downstairs
would lift to disjoint essential curves upstairs. Summing a full-support
transverse measure with its transform by \(\iota\) gives a measure
which descends. The preceding crossing argument now applies to the
projection of every leaf.

\paragraph{The model hypothesis}
Mj works first with the convex core truncated at the cusps
\cite[pp.~11--12]{ct:mj}. His general theorem retains a hypothesis
on the existence of a Minsky model for a neighborhood of every
degenerate end \cite[Theorems~4.2 and 5.6, pp.~19, 21, 41--42]{ct:mj}.
We verify it by comparing the truncated end of \(M'\) with the
corresponding end of an auxiliary surface group.

First use the construction for the compressible end of \(M'\)
in \cite[Sections~3.7--3.8, pp.~163--164, 167]{ct:bow}, starting
sufficiently far out. Fix the resulting initial pants decomposition,
complete annulus system and metric choices for the marked end
invariant \(\omega\). The metric on this model end is constructed
before attachment to the compact core
\cite[Lemma~2.14.3 and Sections~2.14.4--5, pp.~132--134]{ct:bow}.
Bowditch's Theorem~4.5.2 \cite[p.~194]{ct:bow} gives a bilipschitz
homeomorphism taking the noncuspidal part to the noncuspidal part
in the prescribed proper homotopy class. Restriction identifies the
truncated model end with a neighborhood of the end of \(M'\).

Next realize the same marked support \(\lambda'\) on one end of a
surface group for \(S'\), with any conformal structure on the other
end. We apply Ohshika \cite[Theorem~1.2, p.~830]{ct:ohshika}.
Let \(\overline S'\) denote the compact surface with four boundary
circles. The product \(\overline S'\times[0,1]\) is a genus-five
handlebody. Start with a Schottky uniformization, which has no
parabolics, and prescribe its vertical annuli as the pared locus.
This is the product pared structure. Both horizontal surfaces
are incompressible, so a full-support transverse measure on
\(\lambda'\) satisfies the required Masur domain condition.
There is one geometrically finite end, so the additional interval
bundle restrictions for \(n=0\) in that theorem do not apply.
The resulting group has precisely the punctures as parabolics.

Both ends of this auxiliary group are incompressible in the
sense of \cite[p.~130]{ct:bow}. Use the same initial decomposition,
annulus system and metric choices for its degenerate end in
Section~2.14 of that reference. There are no accidental parabolics,
so the restriction on the initial curves is automatic. A second
application of Theorem~4.5.2 identifies the two truncated degenerate
ends bilipschitzly through this common marked model.
Finally the Bilipschitz Model Theorem of Brock, Canary and Minsky
\cite[p.~113]{ct:bcm} identifies the surface-group model and the
augmented convex core as pairs with their specified tubes. The
parabolic tubes are exactly those of infinite coefficient
\cite[p.~25]{ct:bcm}. The truncated convex boundary on the finite
side is compact. Restricting farther out, beyond a split level
surface in the model, gives the required Minsky model for a
neighborhood of the end of \(M'\).

Here all restrictions use intrinsic path metrics. The length
inequalities for curves in each restricted region and its image
retain the same bilipschitz constant. The four punctures give
four separate half-cylinders deep in the truncated end, even though
in \(M'\) they are paired at the two rank-one cusps. Compare these
half-cylinders separately. On the auxiliary manifold two fixed
horospherical truncations can be matched by rescaling the normal
coordinate in bounded collars. For a boundary map \(f\), the normal
extension \((u,t)\mapsto(f(u),t)\) is bilipschitz for the cusp
metrics \(dt^2+e^{-2t}ds^2\), since the same factor scales both
horizontal lengths. This gives the type-preserving comparison on the
end. Only a finite constant for this fixed end is needed.

\paragraph{Lifting the endpoint information}
Apply Mj \cite[Theorem~5.6, pp.~41--42]{ct:mj} to \(J\). It gives
a continuous equivariant map
\(c:\partial(J,P_J)\to\Lambda(\rho(J))\). We use only the
necessary direction of the fiber description. Suppose a
nonperipheral point \(\xi\) has the same image as a different
relative point. If the latter is a peripheral point \(p\), take
\(1\ne h\in\operatorname{Stab}_J(p)\). Then
\(c(h\xi)=h c(p)=c(p)\) and \(h\xi\ne\xi\). Indeed a fixed
\(\xi\) would have a unique lift to \(\partial F\) fixed by \(h\),
whereas both fixed ends of \(h\) map to \(p\). Thus we may start
with two distinct nonperipheral points in the same fiber.

The theorem uses the transitive closure of the relations from
lifted ending laminations. Take the first nonconstant step of a
finite chain starting at \(\xi\). It suffices to allow as starting
points both leaf endpoints and ideal boundary points of lifted
complementary regions. See \cite[Definition~5.1 and the proof of
Theorem~5.6, especially item~(d) on p.~41]{ct:mj}. For the analogous
formulation for surface groups see \cite[Appendix, Theorem~A.4]{ct:md}.

Every such nonperipheral starting point is an endpoint of an
actual lifted leaf. Indeed, the projected support on \(S\) is
recurrent without closed leaves. Its complementary regions are four
once-punctured monogons \cite[Proposition~26]{ct:bz}.

One can check this description directly in the complete finite-area
metric. The four cusps lie in distinct complementary regions. Otherwise
an arc joining two of them gives a disjoint essential nonperipheral
curve around those two punctures. A lift of a cusp region is convex
with stabilizer just the cusp group. A larger stabilizer would contain
a hyperbolic element, whose axis in the closure would give a closed
geodesic disjoint from the support or a closed leaf. Normalize the
cusp translation to \(z\mapsto z+1\). There is a finite ideal vertex
since the region has a geodesic side. If there are \(r\) distinct
finite ideal points modulo translation, take these points and their
translates in order. Each adjacent pair and \(\infty\) span an ideal
triangle in the closure. The interiors are disjoint, giving area at
least \(r\pi\) modulo the cusp group. Since \(S\) has area \(4\pi\),
each region has exactly one orbit of finite vertices and there is no
other complementary region.

Each monogon lifts to a once-punctured bigon on \(S'\) since its
peripheral loop has nonzero monodromy. The surface cover in the
lifted end corresponds to the kernel of \(\pi_1 S'\to J\). Each puncture group maps injectively, since
its generator maps to a conjugate of \(a^2\) or \(b^2\), up to
inversion. Thus each complementary bigon lifts there to its
universal cover. Its tips form two orbits under the cusp group.
Their only accumulation point is the corresponding parabolic
point, which gives a peripheral point in the relative boundary of
the augmented core. Every other ideal vertex is the endpoint of a
side. This argument allows a parabolic point to have a nonsingleton
fiber.

The map \(c\pi_J\) computes the limits of our original rays by
the orbit observation, using the even-length prefixes from the
identity, which belong to \(J\). Hence
\(c\pi_J(x)=c\pi_J(y)\). If \(\pi_J(x)=\pi_J(y)\), the line is a
conjugate generator axis. Otherwise suppose, for instance, that
\(x\) is not a power tail. Its relative point is nonperipheral and
has singleton preimage under \(\pi_J\). Choose the lifted half-leaf
with that relative endpoint. We use the product marking fixed
above to attach the surface to the core. A disk twist extending
over the core has trivial outer action on \(J\)
\cite[Remark~4.3 and Theorem~4.4]{ct:mj}. Choose an equivariant
lift. Its displacement on the full lift of each compact part is
bounded, by compactness of a fundamental piece. Straightening a
twisted leaf also preserves the ideal limit. Indeed the twist
may be supported away from the punctures, so its lift to the
hyperbolic plane is bilipschitz. A lifted twisted half-leaf and
its geodesic straightening stay a bounded distance apart by
quasigeodesic stability. The connecting segments project to a
bounded neighborhood of the compact support on the surface, hence
to a compact part. Their lifts to the augmented core still have
uniformly bounded diameter. Thus the relative endpoints do not
depend on this choice.

Its projection to \(S\) crosses \(\alpha,\beta\) infinitely often
and alternately. In the lifted compact core these crossings therefore
trace a reduced alternating ray in the dual tree, with some endpoint
\(x'\in\partial F\). More explicitly, the universal covers of the two
compact cores are the same, and the lifted cut balls are labelled
by vertices \(g\in F\). The half-leaf stays over a compact portion
of the punctured surface. We may truncate farther into the cusps
so that this portion lies in the compact core. Points of the
half-leaf in successive cut balls labelled by \(g\in J\) are
uniformly close to \(g o_H\) in the lifted augmented core, for a
fixed point \(o_H\) of the identity ball. This follows from the
finite diameter of the cut ball. Every other ball has label in \(J\).
The orbit observation for \(\pi_J\) now shows that the relative
endpoint of the half-leaf is \(\pi_J(x')\). Thus \(x'=x\). Rays in
a tree with a common end eventually agree, proving the assertion
at \(x\) and likewise at \(y\) whenever applicable.

Finally, if both ends are power tails, each has limit the fixed
point of its corresponding conjugate generator. A parabolic
stabilizer here is cyclic, so equality of these points gives the
same maximal cyclic subgroup. The line is its axis and has no
change of generator. This completes the proof of
Proposition~\ref{ct:twoends}.\hfill\(\square\)
\subsection{Norm growth for words with an omitted pattern}\label{bd:expansion}

Use the Euclidean operator norm. Throughout this subsection we fix
\(q_*\in\mathcal R'\). Let \(\mathcal B\) be a collection of nonempty
reduced words, closed under taking nonempty contiguous blocks of
whole syllables. A cut is taken between two syllables, so that the
two letters at the cut have different generator names. We say that
a line through the identity is a limit at cuts if its two rays from
the identity arise as prefix limits of \(X_i^{-1}\) and \(Y_i\)
at cuts \(X_i\mid Y_i\) with \(X_iY_i\in\mathcal B\).
Both lengths in letters must tend to infinity.

\begin{lemma}\label{bd:expand}
Suppose no limit at cuts of \(\mathcal B\) has the same ideal
image at both ends. There are a neighborhood \(D\) of \(q_*\)
and a real \(\lambda>1\) such that
\[
        \|\rho_q(Z)\|\ge \lambda^{s(Z)}
        \qquad(q\in D,\ Z\in\mathcal B),
\]
where \(s(Z)\) counts syllables. No bound on the exponents is needed.
\end{lemma}

\begin{proof}
At the base point there is \(\delta>0\) such that
\begin{equation}\label{bd:sep}
 \frac{\|\rho_*(XY)\|}{\|\rho_*(X)\|\|\rho_*(Y)\|}\ge\delta
           \qquad(XY\in\mathcal B)
\end{equation}
at every cut, where \(\rho_*=\rho_{q_*}\).
Indeed, if the ratio tends to zero, both norms tend to infinity,
since \(\|g^{-1}\|=\|g\|\) in \(\SL(\C)\). The two lengths tend
to infinity as well. Pass to subsequences giving two prefix limits.
These ends are distinct since the cut is reduced. With the standard
base point \(o\) in \(\mathbb H^3\), one has
\(d(o,go)=2\log\|g\|\) by singular value decomposition.
The negative logarithm of the ratio is the Gromov product of
\(\rho_*(X^{-1})o\) and \(\rho_*(Y)o\) at \(o\).
Its divergence forces the two ideal images to agree, by the
continuous orbit extension in Proposition~\ref{ct:twoends}.
For sequences of words of odd length, deleting the last letter
gives even lengths, preserves the prefix limit and moves orbit
points by a bounded distance. This covers the index-two case and
gives the contradiction.

Take \(0<c<1/8\) with \(2c<\delta\). By discreteness and
faithfulness there are only finitely many words of norm at most
\(8/c\) at \(q_*\). Choose \(h\ge1\) so that all words with
at least \(h\) syllables have norm greater than \(8/c\) there.
Every nonempty reduced word has norm strictly larger than one
there, since the intersection of the discrete image with the
compact unitary group is finite and the image is torsion-free.

We next justify the following uniform estimates for \(q\) in a
neighborhood of \(q_*\).
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,nosep]
\item For \(1\le s(X)<h\) the norm is greater than some fixed \(b>1\).
\item For \(h\le s(X)\le2h\) the norm is greater than \(4/c\).
\item At cuts in \(\mathcal B\) with \(h\le s(X),s(Y)\le2h\)
the ratio in \eqref{bd:sep} at \(q\) is greater than \(c\).
\end{enumerate}
Only the last assertion needs the restriction to \(\mathcal B\).

For each fixed number of syllables and initial generator let
\[
  E=\{0\}\cup\{1/n:n\in\Z\setminus\{0\}\},\qquad
  T(q,t)=\prod_i(t_i I+N_i(q)),\qquad t_i\in E,
\]
where \(I+N_i(q)\) is the indicated lower or upper generator.
For \(t_i=1/n_i\) the matrix is the word matrix multiplied by
\(\prod_i t_i\). For all \(t\), including those with zeros,
\(T(q_*,t)\ne0\).
In fact a factor at zero has rank one with identical kernel and
image, the indicated cusp line. Between two successive zero factors
the intervening finite word cannot carry the second cusp line to
the first. For different types of cusps this would conjugate their
maximal parabolic subgroups to one another. For equal types the
intervening word starts and ends in the other generator and cannot
belong to the cyclic stabilizer. The empty intervening word occurs
only for different types. This proves nonvanishing by multiplication
of rank-one factors, since all remaining end factors are invertible.

Now \(\|T(q_*,t)\|>\prod_i|t_i|\) holds on a compact set, so we
can increase the coefficient one slightly, uniformly for all the
short types, and then vary \(q\) a little. The same argument with
\(4/c\) proves (b). In (c) take the closure of the tuples from
admissible pairs of blocks. The ratio is unchanged by the
normalizing scalars and extends continuously to this compact set,
where it is at least \(\delta\). This proves all three assertions.

For completeness consider a product of \(r\) blocks \(X_i\), now
denoting their matrices, satisfying (b) and (c) at adjacent pairs.
Write \(\widehat X=X/\|X\|\) for \(X\ne0\).
For any triple \(X,Y,Z\) of determinant-one matrices, put
\(\alpha=\|\widehat X\widehat Y\|\), \(\gamma=\|\widehat Y\widehat Z\|\)
and \(\sigma=\|Y\|\). Then
\begin{equation}\label{bd:svd}
        \|\widehat X\widehat Y\widehat Z\|
                  \ge\alpha\gamma-3\sigma^{-2}.
\end{equation}
Indeed a rank-one matrix \(uv^*\) with unit \(u,v\) approximates
\(\widehat Y\) to within \(\sigma^{-2}\). The corresponding
three-factor norm is the product of the two adjacent norms.
Each of the three norms changes by at most \(\sigma^{-2}\) and all
are at most one. This proves \eqref{bd:svd}. If \(\alpha\ge c/2\),
\(\gamma\ge c\) and \(\sigma\ge4/c\), division by \(\alpha\)
gives \(\|\widehat{XY}\widehat Z\|\ge c-6c/16>c/2\).
Starting with the first pair, induction gives
\begin{equation}\label{bd:avalanche}
           \|X_1\cdots X_r\|\ge(c/2)^{r-1}\prod_i\|X_i\|>2^r .
\end{equation}
Any word with \(s\ge h\) syllables splits into such blocks of
length \(h\) through \(2h\) in syllables, by appending a short
remainder to the last block. Closure under blocks guarantees (c).
Take \(\lambda=\min(b^{1/h},2^{1/(2h)})\).
\end{proof}

In particular a geometrically finite boundary point must have an
additional cusp. Otherwise at a change of generator no two ideal
images could coincide by the geometrically finite case of
Proposition~\ref{ct:twoends}. Apply Lemma~\ref{bd:expand} to all
nonempty reduced words. The uniform norm gap from one would give
an entire neighborhood of faithful discrete representations.
At most one additional cusp is possible since the four-holed sphere
supports at most one disjoint nonparallel essential nonperipheral
curve. Conversely the presence of this extra cusp forces geometric
finiteness, by the pairs of pants argument above.

\paragraph{Effective certification}
Here is a precise search procedure for the families used below.
Fix finitely many forbidden blocks of complete unit syllables and
take \(\mathcal B\) to consist of words containing none of them.
In (a)--(c) the number of syllables is bounded. For each exponent
distinguish \(1,-1\) and all other nonzero integers. These choices
determine every avoidance test even at a cut. In the third class
test \(1/n\) individually for \(2\le |n|<J\), and allow the entire
real interval \([-1/J,1/J]\) for the remaining reciprocals.
Use \(\|T(q,t)\|>b\prod |t_i|\), or its analogue with \(4/c\),
and clear the positive norm denominators in (c). These are finite
real algebraic tests on a closed rational rectangle in the parameter
plane, by quantifier elimination. The norm is semialgebraic, since
its square is the larger eigenvalue of \(T^*T\).

Enumerate \(h,J\ge2\), rational \(0<c<1/8,\ b>1\) and rectangles
by increasing description length. Return the interiors on which all
tests pass. Every such rectangle certifies avoidance of projective
relations in \(\mathcal B\). If the hypothesis of the lemma holds
at \(q_*\), one of these interiors contains \(q_*\).
Indeed choose the constants with strict margins, on a sufficiently
small closed rectangle. If the interval tests kept failing as
\(J\to\infty\), a convergent subsequence of bad tuples for some
fixed pattern of exponent classes would limit to an allowed tuple
of reciprocals or zeros. The unit classes stay fixed and every
nonunit tail limit is allowed. This contradicts the strict margins.

For the unrestricted unit-run conclusion forbid all blocks of
\(N\) consecutive complete unit syllables. Dovetail the searches
for all \(N\). Given an effectively presented sequence \(q_i\to q_*\)
one may at stage \(i\) retain the largest \(N\) so far certified on
an open rectangle containing a closed error box of radius at most
\(2^{-i}\) about an approximation to \(q_i\) enclosing \(q_i\).
Use zero if no test succeeds. For each fixed \(N\) some successful
rectangle contains the limit in its interior, so these lower bounds
tend to infinity. This construction needs neither a rate of
convergence nor a decision procedure for the boundary.
\subsection{Determination of the forced language}\label{bd:language}

Put the product topology on the space of bi-infinite sequences over
\(a,a^{-1},b,b^{-1}\). We use the term \emph{language} of a set of
sequences for the set of all their nonempty finite consecutive strings.
A two-sided sequence may be shifted or read in the inverse direction,
reversing its order and inverting every symbol.

At an additional cusp let \(\mathcal C\) consist of all shifts of
the two periodic sequences with periods \(W,W^{-1}\). In the
geometrically infinite case use the crossing sequences of the
projected ending lamination on the four-punctured sphere from
Section~\ref{ct:geometry}, in both orientations, with any crossing
taken as index zero. Thus all sequences in \(\mathcal C\) alternate
generators and have unit exponents.

\paragraph{Recurrence}
In either case \(\mathcal C\) is nonempty, compact and minimal for the
joint action of shift and inversion. More precisely each of its rays
contains every finite string in the language up to inversion,
arbitrarily far out. This is immediate in the periodic case.
In the other case take the tangent vectors in the two orientations
of the lamination at the two crossing arcs. This is a compact set
since the support is compact and the arcs are proper. Crossings are
transverse since a geodesic tangent to an arc would be that ideal
arc. Each leaf crosses infinitely often in both directions.
Each given finite itinerary is therefore locally constant on this
section by transversality, including the signs. Consequently the set
of codes is compact. The forward limit set of any tangent vector
on the lamination under geodesic flow is nonempty, closed and flow
invariant. Its projection is a sublamination and hence is the full
support by minimality. Any prescribed compact leaf segment is thus
approximated arbitrarily late, in one orientation or the other.
Taking segments with the prescribed crossings in their interiors
proves the assertion. In particular any nonempty closed subset
invariant under the two operations contains every sequence in
\(\mathcal C\) if it is contained in \(\mathcal C\).

\paragraph{Forcing up to inversion}
For a string \(u\) in this language, let \(\mathcal B\) consist of
all nonempty reduced words avoiding both \(u\) and \(u^{-1}\) as
strings of complete syllables. This collection is closed under
nonempty blocks of whole syllables. If a limit at cuts had coincident
ideal images, the proof of Proposition~\ref{ct:twoends} would give
a tail read from \(\mathcal C\). Indeed the line changes generator
at the cut, so at least one ray is not a power tail. In the finite
case it then lies on an additional peripheral axis. In the infinite
case it eventually agrees with a half-leaf code. By recurrence,
arbitrarily far out there is an occurrence of \(u\) or \(u^{-1}\),
flanked on both sides by changes of generator. This finite pattern
is present in the approximating words, possibly read in reverse
with inverse letters. The flanking changes guarantee completeness
of the syllables. This contradicts avoidance. Lemma~\ref{bd:expand}
proves the claimed norm growth, and hence forcing up to inversion.
It also proves the unit-run conclusion for every \(N\) by taking
any string of length \(N\) from the language.

If \(u\) itself appears arbitrarily far out on every such oriented
tail, we can forbid \(u\) alone in the same proof. For the left ray
of a cut use the two-sided sequence in its orientation toward the
cut, or equivalently require \(u^{-1}\) in the outward reading.
This works for every string in the intersection in part~(i), and
will work for the full language in part~(ii).

\paragraph{Relations approaching a cusp}
For a cyclically alternating extra peripheral word \(W\) of length
\(2e\), its trace polynomial has degree \(e\). Rotating to write
\(W=\prod_{i=1}^e a^{u_i}b^{v_i}\) gives leading coefficient
\(\prod_i u_iv_i\) by matrix multiplication. Choose the sign making
the trace two at the cusp. By the open mapping theorem the signed
trace takes values \(2\cos(\pi/k)\) arbitrarily near the cusp for
all sufficiently large \(k\) in each neighborhood. The signed
matrix has distinct eigenvalues at these parameters and its
\(k\)-th power is \(-I\). Thus \(W^{2k}\) and \(W^{-2k}\) give
linear words of value \(I\). Every syllable is a single letter.
If a string is absent from either periodic language, the
corresponding words disprove directed forcing. If absent from both,
they also disprove forcing up to inversion. This proves part~(i).

\paragraph{Aperiodicity at a geometrically infinite point}
Suppose \(\mathcal C\) contained a periodic sequence. The finite
orbit under shifts and inversion would be the entire set by joint
minimality. A common ideal image at a change of generator would now
give an eventually periodic ray with both generators in the period.
The corresponding end is an attracting fixed end of some \(g\in F\)
conjugate to that period. Its image under the continuous orbit
extension is the attracting fixed point of a loxodromic element.
Indeed the only parabolics in this case are conjugates of powers
of \(a,b\), and the image is discrete and torsion-free.
This ideal point has a singleton fiber. Otherwise iterating \(g^{-1}\)
on another preimage gives the repelling tree end while its ideal
image stays at the attracting point, contradicting continuity.
Here the orbit extension obtained using a subgroup of index two
is equivariant for all of \(F\), since odd prefixes remain a bounded
distance from adjacent even prefixes and every end is a ray limit.
Thus no such coincident images could exist. Lemma~\ref{bd:expand}
for all reduced words would make the parameter interior to
\(\mathcal R'\), a contradiction. There are no periodic sequences
in \(\mathcal C\).

\paragraph{Passage from cusps to rotations}
Choose additional cusp parameters \(q_i\to q_*\) by cusp density.
Write \(\mathcal C_i\) for their periodic codes in the same abstract
alphabet, taking all shifts and both orientations. Pass to a
subsequence with a Hausdorff limit \(\mathcal K\) in the compact
sequence space. Equivalently, by diagonal extraction the lists of
factors of every fixed length have stabilized along the subsequence.
The limiting lists are exactly the language of \(\mathcal K\), by
compactness and shift invariance. We have
\begin{equation}\label{bd:inc}
                        \mathcal C\subseteq\mathcal K .
\end{equation}
In fact each factor in the language of \(\mathcal C\) is forced up
to inversion in some neighborhood of \(q_*\). Every sufficiently
late \(q_i\) is there, and arbitrarily close to \(q_i\) are the
power relations just constructed for that particular cusp. Hence
the factor belongs to the language of \(\mathcal C_i\), which is
closed under inversion. This yields \eqref{bd:inc}, since a closed
shift-invariant set is determined by its language.

We describe the signs of the codes of \(\mathcal C_i\) using the
flat model of Section~\ref{ct:geometry}. Parametrize a nonhorizontal
straight lift of the additional simple curve by \(x=x_0+\alpha y\),
with \(y\) increasing. At level \(j\in\Z\) the point is never a
lattice point. The generator name depends only on the parity of
\(j\). The sign is
\[
                  \epsilon_{j\bmod 2}
                  (-1)^{\lfloor x_0+j\alpha\rfloor}
                  \qquad(\epsilon_0,\epsilon_1\in\{1,-1\}).
\]
Indeed a translation by even integers preserves the crossing sign,
and the half-turn taking the next unit interval back to the first
reverses the transverse direction. The two constants account for
the choices of coorientation of the disks. The basis comparison in
Section~\ref{ct:geometry} allows also a swap of generator names.
Absorb \(\epsilon_{j\bmod 2}=(-1)^{b+cj}\) into \(x_0,\alpha\)
by adding integers. Reduce the slope modulo two and reflect it if
necessary using
\(\lfloor1-z\rfloor=-\lfloor z\rfloor\) for \(z\notin\Z\).
Shifting only changes the intercept and possibly the first name.
Reading in reverse and inverting also preserves the normalized slope,
since \(\lfloor-z\rfloor=-1-\lfloor z\rfloor\) off the integers.
Thus there is a common \(\beta_i\in[0,1]\) for the sequences of
\(\mathcal C_i\), with signs as in \eqref{bd:code} at all integer
indices. For a period of length \(m\), the number of sign changes
in one circuit is \(m\beta_i\). Indeed, over \(r\) periods the
number is \(\lfloor x+rm\beta_i\rfloor-\lfloor x\rfloor\), so
division by \(r\) and passage to the limit give the assertion.
In particular \(m\beta_i\) is an even integer. We will also use
this observation for a single cusp.
Pass to a further subsequence with \(\beta_i\to\beta\).

If \(\beta=p/d\) were rational with \(d>0\), every sequence in
\(\mathcal K\) would have eventually periodic tails. Indeed take
approximating sequences and inspect the indices \(j=j_0+2dk\).
Subtract the even integer \(2pk\) inside the floor. As a function
of \(k\) the resulting step is \(2d(\beta_i-\beta)\to0\).
On any fixed finite interval of indices \(k\), for all sufficiently
large \(i\) there is at most one sign change. The limit therefore
has at most one change on this entire residue class, proving the
claim. Shifting a sequence of \(\mathcal C\) out along such a tail
would put a periodic sequence in \(\mathcal C\). This is impossible.

For irrational \(\beta\) let \(\mathcal K_\beta\) be the closure
of the codes \eqref{bd:code} for both initial names and intercepts
nonsingular at every integer index. Then
\(\mathcal K\subseteq\mathcal K_\beta\). For each approximating
sequence of codes pass to a limit of the intercepts modulo two.
At most one index is singular for that intercept. Either possible
sign at it is realized on any finite window by arbitrarily small
one-sided perturbations of the intercept, chosen globally nonsingular.
This proves inclusion. The shift alone is minimal on
\(\mathcal K_\beta\). Every finite pattern in the closure occurs on
an open interval of intercepts at a fixed parity. Even shifts act
on the intercept circle \(\R/2\Z\) by rotation through \(2\beta\),
with dense forward and backward orbits. An odd shift first adjusts
the generator name if needed. Even for a singular limiting sequence
we can visit the interval arbitrarily often in either direction
while missing its one exceptional index. This proves minimality.
By \eqref{bd:inc} we have
\[
                  \mathcal C=\mathcal K=\mathcal K_\beta .
\]
In particular the directed forcing argument now applies to each
factor. Every omitted string is absent from \(\mathcal C_i\) for all
large indices along the chosen subsequence, as is its inverse.
Power relations of value \(I\) arbitrarily near those cusps therefore
disprove forcing even up to inversion.

For fixed first generator and first sign the intercept ranges in
one open interval of length one, modulo two. The other \(n-1\)
indices each cut this interval at one point, all distinct by
irrationality. Crossing such a point changes exactly one sign which
never changes back. There are exactly \(n\) patterns, giving
\(4n\) in all. On a nonsingular segment of length \(n\) the number
of sign changes equals
\(\lfloor x+(n-1)\beta\rfloor-\lfloor x\rfloor\).
Consequently the limiting proportion of changes is \(\beta\),
uniformly over the language. This proves uniqueness and completes
Theorem~\ref{bd:theorem}.\hfill\(\square\)

\begin{proof}[Proof of Corollary~\ref{bd:yaari}]
Take the syllables of each freely reduced power, combining adjacent
powers of the same generator. If unboundedly many powers occur in
the indicated language, then it contains the periodic sequence of
the word in letters. Indeed, it must alternate also at the joins,
and one can shift the middle of arbitrarily long repetitions to the
origin and pass to a limit. This argument also allows varying the
cyclic shift or orientation, since there are only finitely many
such choices. The geometrically infinite case is therefore excluded.
At an extra cusp this requires \(V\) to be conjugate to a nonzero
power of \(W\). To see this, \(W\) is not a proper power since a
root would preserve the same parabolic point. Its periodic sequence
thus has least period \(|W|\), which must divide \(|V|\). Conversely
all those conjugacy classes have cyclically reduced representatives
which are cyclic shifts of powers of \(W^{\pm1}\), and all their
powers are forced up to inversion. This is precisely the parabolic
test for words involving both generators.

The traces of \(ab^{-1},ab,[a,b]\) are respectively
\(2-q,2+q,2+q^2\). A nontrivial word at a boundary parameter is
parabolic exactly when its trace is \(2\) or \(-2\).
The point zero is excluded and the four nonzero solutions are on
the boundary \cite[Section~4]{yaari}. Trimming an inverse occurrence
of \((ab^{-1})^{k+1}\) gives \((a^{-1}b)^k\), and similarly for
the other sign choice. An alternating unit string of length
\(2N+2\) can be trimmed to \(N\) pairs beginning with either
prescribed generator. The effective search of
Section~\ref{bd:expansion} applies also to a period up to inversion,
by forbidding the two relevant powers at each length.
\end{proof}

\begin{corollary}[Maximum forced power at a noncusp]\label{bd:max}
Let \(V\) be a forced string of length \(d\) in case~\textup{(ii)}.
Let \(I_V\) be the open interval of intercepts modulo two realizing
its signs in \eqref{bd:code}, excluding singularities only at indices
\(0,\ldots,d-1\). For even \(d\) the largest \(m\) such that the
concatenated string \(V^m\) is forced is
\[
        \left\lceil \frac{|I_V|}{\operatorname{dist}(d\beta,2\Z)}
        \right\rceil .
\]
For odd \(d\) the largest such \(m\) is one.
\end{corollary}
\begin{proof}
The cut-point argument above gives a single open interval of length
at most one. An odd length prevents alternation at the join. For
even \(d\) the starting name of each copy is correct. We need
\(x,x+d\beta,\ldots,x+(m-1)d\beta\) all in \(I_V\) modulo two.
In a fixed lift of the interval every consecutive difference has
absolute value less than one, so it must be the unique representative
of \(d\beta\) in \((-1,1)\). Its magnitude
\(\delta=\operatorname{dist}(d\beta,2\Z)\) is positive. Such points
fit exactly when \((m-1)\delta<|I_V|\), with strict inequality
because the interval is open. If desired choose the starting point
outside the countable set of all other singularities as well.
\end{proof}
\subsection{A sharp subword estimate at a geometrically finite cusp}
\label{cu:rate}

Write \(\rho_q(a)=A_q=L(q)\), \(\rho_q(b)=B=U(1)\), and use the
operator norm on \(\mathbf C^2\). All lengths in this subsection count
letters in freely reduced words. A subword is a contiguous part of the
given linear word. We never join its ends.

Fix a geometrically finite boundary point \(q_*\) of the free discrete
locus. We use the following facts about \(\rho_*=\rho_{q_*}\).
It is projectively faithful with discrete image, and the orbit map
to hyperbolic three-space extends continuously to the boundary of the
Cayley tree. Distinct ends with the same image are the two ends of a
translate of an axis of \(a\), \(b\) or \(W\), where \(W\) is a cyclically
reduced generator of the extra maximal parabolic subgroup, chosen up
to conjugacy and inversion. Put \(\ell=|W|\). By the classification
above, \(W\) alternates cyclically between \(a^{\pm1}\) and \(b^{\pm1}\).

Choose \(\epsilon\in\{1,-1\}\) so that \(M(q)=\epsilon\rho_q(W)\)
has trace \(2\) at \(q_*\). Put
\[
     d(q)=2-\operatorname{tr}M(q)=2-2\cos\eta ,
       \qquad \eta\longrightarrow0\quad(q\longrightarrow q_*).
\]
Only the sign of \(\eta\) is ambiguous. The polynomial \(d\) is
nonconstant. Indeed, cyclically beginning at \(a\), the product for
\(W\) consists of pairs \(A_q^{u_i}B^{v_i}\), and the coefficient of
\(q^{\ell/2}\) in its trace is \(\prod_i u_i v_i\ne0\).
We restrict to a neighborhood where \(d\) has no other zero.

\begin{theorem}[Resonance at a cusp]\label{cu:resonance}
There are positive integers \(C,L_0\) and a neighborhood of \(q_*\)
with the following property. Suppose \(q\ne q_*\) belongs to this
neighborhood and \(Z\) is a freely reduced word with
\[
                |Z|\ge L_0,\qquad \|\rho_q(Z)\|\le2 .
\]
Then \(Z\) contains \(P^m\), where \(P\) is a cyclic shift of \(W\)
or \(W^{-1}\), and for some positive integer \(h\) and a choice of
sign of \(\eta\),
\begin{equation}\label{cu:res}
         m\ge C,\qquad |m\eta-h\pi|\le C|\eta| .
\end{equation}
The conclusion applies to every nonempty reduced word mapping to
\(I\) or \(-I\), with no length restriction. In particular,
\[
               m\ge\frac{\pi}{|\eta|}-C .
\]
Deleting at most one letter from each end of this power gives a
subword of at least \(m\ell-2\) complete syllables of \(Z\), all
with exponent \(1\) or \(-1\).
\end{theorem}

\begin{proof}
Consider the finite family of two-sided periodic sequences obtained
from \(a,b,W\), their inverses and all their shifts. They have the
common period \(\ell\). Set \(r=\ell\). Call a cut between two
letters \emph{good} if there are at least \(r\) letters on each side
and the resulting \(2r\)-letter window does not occur in this family.

\smallskip
\noindent\emph{Separation at good cuts.}
There is a \(\delta>0\) such that at every good cut \(X\mid Y\)
of a reduced word \(XY\),
\begin{equation}\label{cu:delta}
      \frac{\|\rho_*(XY)\|}{\|\rho_*(X)\|\|\rho_*(Y)\|}\ge\delta .
\end{equation}
Otherwise take a sequence for which this ratio tends to zero.
For the standard base point \(o\) of hyperbolic three-space one has
\(\operatorname{dist}(o,go)=2\log\|g\|\) for determinant-one matrices,
by singular value decomposition. Thus the Gromov product at \(o\)
of \(\rho_*(X^{-1})o\) and \(\rho_*(Y)o\) tends to infinity.
Both word lengths tend to infinity. Pass to a subsequence on which
\(X^{-1}\) and \(Y\) converge to ends of the tree. These ends are
distinct because the cut is reduced. Their boundary images coincide,
so the line between them has one of the periodic labels above.
The central window eventually agrees with that of this line, a
contradiction.

Choose \(0<c<1/8\) with \(4c<\delta\), then \(L_0\ge r\) so large
that \(\|\rho_*(X)\|>8/c\) whenever \(|X|\ge L_0\). Such an \(L_0\)
exists by discreteness and faithfulness, since the matrices with
bounded norm form a compact set in \(\mathrm{SL}_2(\mathbf C)\).

\smallskip
\noindent\emph{Cutting the linear word.}
Start at its left endpoint. From the current position take the first
good cut at distance at least \(L_0\) to the right which leaves at
least \(L_0\) letters still to read. If none exists, use the entire
remaining word as the final block. Every block has length at least
\(L_0\). The last \(r\) letters before each chosen cut and the first
\(r\) after it lie in the two adjacent blocks.

Each block has the form
\begin{equation}\label{cu:block}
      X=F P^j G,\quad |F|=L_0,\quad |G|\le L_0+\ell,\quad j\ge0 ,
\end{equation}
where \(P\) is one of \(a^{\pm1},b^{\pm1}\) or a cyclic shift of
\(W^{\pm1}\). Indeed, for length at most \(2L_0\) take \(j=0\).
In a longer block all cuts at least \(L_0\) letters from its two
ends fail the good-cut test, by the choice of the next cut.
Their windows overlap in \(2r-1\ge\ell\) letters, so they agree
with a single periodic sequence. The part left after removing
\(L_0\) letters at each end is therefore periodic. Absorb at most
\(\ell-1\) leftover letters into \(G\).

\smallskip
\noindent\emph{Uniform control of the blocks.}
For a nonzero matrix \(T\) write \(\widehat T=T/\|T\|\).
We will show that if \eqref{cu:res} fails for every indicated
subword, each block satisfies
\begin{equation}\label{cu:control}
    \|\rho_q(X)\|>4/c,\qquad
    \min_{|\zeta|=1}
       \|\widehat{\rho_q(X)}-\zeta\widehat{\rho_*(X)}\|<c/4 .
\end{equation}
In \eqref{cu:block} put \(Q(q)=\epsilon_P\rho_q(P)\), using
\(\epsilon_P=\epsilon\) for the extra parabolic words and
\(\epsilon_P=1\) for the four single letters. Write
\(\chi=\eta\) in the first case and \(\chi=0\) in the second.
Thus \(\operatorname{tr}Q=2\cos\chi\). Define
\[
 R(q)=\rho_q(F)(Q(q)-\cos\chi\,I)\rho_q(G),\qquad
 T(q)=\rho_q(FG).
\]
Their dependence on the finitely many triples \((F,P,G)\) is
understood. Cayley--Hamilton gives
\[
 \epsilon_P^j\rho_q(X)=S_j R(q)+\cos(j\chi)T(q),\qquad
 S_j=\frac{\sin(j\chi)}{\sin\chi},
\]
with \(S_j=j\) at \(\chi=0\). At the base parameter the right
side is \(jR_*+T_*\), where stars denote evaluation at \(q_*\).
All \(R_*\) are nonzero since \(Q(q_*)\ne I\).

Take \(0<b_0\le1\) below all \(\|R_*\|\), and \(B_0\ge1\) above
all \(\|T(q)\|\) on a closed neighborhood. Fix an integer
\(C>512B_0/(b_0c)\) and shrink the neighborhood so that
\[
 |\eta|<\min\left\{\frac{1}{4C},\frac{b_0c}{256B_0}\right\},
                 \qquad \|R(q)-R_*\|< b_0c/64 .
\]
For \(j<C\) there are only finitely many blocks, so continuity
gives \eqref{cu:control} after a further shrinking.

Suppose \(j\ge C\). For \(\chi=\eta\) the failure of
\eqref{cu:res} and the inequality \(j\ge C\) give
\(\operatorname{dist}(j\eta,\pi\mathbf Z)\ge C|\eta|\), including
the distance to zero. For complex \(z=x+iy\),
\[
 |\sin z|^2=\sin^2 x+\sinh^2 y
     \ge (2/\pi)^2\operatorname{dist}(z,\pi\mathbf Z)^2 .
\]
Since \(|\sin\eta|\le2|\eta|\), we have \(|S_j|\ge C/\pi\).
Also \(|\cos z|\le1+|\sin z|\), whence
\[
            |\cos(j\chi)/S_j|\le\pi/C+2|\eta|.
\]
Both bounds hold for \(\chi=0\) as well, even for arbitrarily
large powers of the original generators. Consequently
\[
 \left\|\frac{\epsilon_P^j\rho_q(X)}{S_j}-R_*\right\|
    < b_0c/64+B_0(\pi/C+2|\eta|)<b_0c/32,\qquad
 \left\|\frac{\epsilon_P^j\rho_*(X)}{j}-R_*\right\|
    \le B_0/j<b_0c/32 .
\]
The first scaled norm is larger than \(b_0/2\), so
\(\|\rho_q(X)\|>Cb_0/(2\pi)>4/c\). Applying
\(\|\widehat U-\widehat V\|\le2\|U-V\|/\|V\|\) to the two
comparisons with \(R_*\) proves \eqref{cu:control}. The phase
allows division by the complex scalar \(S_j\).

\smallskip
\noindent\emph{Multiplying the blocks.}
Let \(X_i\) now denote the matrices of consecutive blocks at \(q\).
The norm of a product of two normalized matrices is unchanged
by multiplying either by a scalar of modulus one. By
\eqref{cu:delta} and \eqref{cu:control} we have
\[
                 \frac{\|X_i X_{i+1}\|}{\|X_i\|\|X_{i+1}\|}>c .
\]
Applying \eqref{bd:avalanche} to these blocks gives a product of
norm greater than two. This contradiction proves \eqref{cu:res}. Finally the finitely many
nonempty reduced words shorter than \(L_0\) avoid both \(I\) and
\(-I\) at \(q_*\), hence also in a common smaller neighborhood.
Only the first and last letters of an alternating block can be
part of longer syllables.
\end{proof}

\begin{remark}[Effectivity]\label{cu:effective}
Given the algebraic parameter with the stated geometric hypotheses
and the word \(W\), the constants and a disk of validity can be found
by finite tests and a terminating search. We explain how to avoid
requiring a modulus of continuity for the boundary map.
It suffices to certify the two strict estimates
\[
  \|\rho_*(X)\|>8/c,\qquad
     \|\widehat{\rho_*(X)}\widehat{\rho_*(Y)}\|>4c
\]
for reduced blocks \eqref{cu:block} and for pairs whose junction is
reduced and good, respectively. Search over rational \(0<c<1/8\)
and integers \(L_0,J\) with \(L_0\ge r,\ J>r\). For each of the finitely many
types of block, test the exponents \(0\le j<J\) individually.
For the tail \(j\ge J\), the first and last \(r\) letters and all
reduction tests are independent of \(j\). Replace the matrix of
the block, up to sign and positive scale, by
\[
                   R_*+xT_*,\qquad 0\le x\le1/J .
\]
The corresponding norm test is \(\|R_*+xT_*\|>8x/c\).
In a pair use independent variables for the tails.
These are real algebraic tests on compact intervals, for example
by quantifier elimination. For termination, choose \(c,L_0\) with
\(8c<\delta\) and all norms above \(16/c\) at length at least \(L_0\).
The desired tests hold strictly on the closure of the discrete
reciprocals \(x=1/j\), including \(x=0\), since \(R_*\ne0\).
The same is true for pairs by continuity and the uniform margin.
If tails kept failing for arbitrarily large \(J\), a subsequence
of failing parameters for fixed types would limit to one of
these tested points or pairs. This is impossible.
Enumerating the triples of candidate constants by increasing total
size of their integer data therefore terminates. The remaining finite
inequalities are effective by continuity of polynomial matrices,
using \(|\eta|\le2\sqrt{|d(q)|}\) for \(|d(q)|<1/4\), from
\(\eta=2\arcsin(\sqrt{d(q)}/2)\). This argument is conditional on
the cusp hypotheses and does not decide them.
\end{remark}

\begin{corollary}[Direction and sharp growth]\label{cu:sharp}
Let \(\mathcal D\) be the complement of the projectively faithful
discrete locus. As \(q\in\mathcal D\) tends to \(q_*\), one has
\begin{equation}\label{cu:direction}
       \operatorname{Re}d(q)>0,\qquad
       |\operatorname{Im}d(q)|=O(|d(q)|^{3/2}).
\end{equation}
The exponent \(3/2\) cannot be increased, even on parameters with
a relation. Also \(d'(q_*)\ne0\), and every nonempty reduced
projective relation contains a power as in Theorem~\ref{cu:resonance}
with
\begin{equation}\label{cu:leading}
       m\ge
       \frac{\pi}{\sqrt{|d'(q_*)|\,|q-q_*|}}-O(1).
\end{equation}
The leading constant is sharp for projective relations and for
relations equal to \(I\).
\end{corollary}

For context, the cusp shape with exponent \(3/2\) is discussed by
Elzenaar, Martin and Schillewaert \cite[p.~220]{cu:ems}, who refer to
work of Miyachi. We derive the bound from a necessary condition on
individual words. We do not need an asymptotic expansion of either
boundary arc.

\begin{proof}
If the representation is not projectively faithful, use a projective
relation. Otherwise, for a nondiscrete image take distinct projective
elements tending to the identity. Either lift of each has norm tending
to one, and their reduced word lengths tend to infinity since each
finite ball of the free group is finite. Thus in both cases
\eqref{cu:res} holds for some \(m\). It follows that
\[
       m\ge\pi/|\eta|-C,\qquad
       |\operatorname{Im}\eta|\le C|\eta|/m
                                \le (2C/\pi)|\eta|^2 .
\]
Since \(d=\eta^2+O(|\eta|^4)\), this gives \eqref{cu:direction}.

By the flat coding above, the cyclic sign sequence of \(W\) has
slope \(\beta\in[0,1]\) with \(\ell\beta\in2\mathbb Z\).
Projective faithfulness excludes \(\rho_{q_*}(W)=\pm I\).
The \hyperref[cu:simple]{algebraic argument below} now gives
\(d'(q_*)\ne0\). Thus
\[
      |\eta|=\sqrt{|d'(q_*)|\,|q-q_*|}\,(1+O(|q-q_*|)),
\]
which gives \eqref{cu:leading}.

For sharpness use the local inverse of \(d\) at \(q_*\) to take
\(q_n=d^{-1}(2-2\cos(\pi/n))\) with \(\eta=\pi/n\).
The eigenvalues of \(M(q_n)\) are distinct for \(n\ge2\) whenever
\(q_n\) is defined. Hence \(\rho_{q_n}(W^n)=-\epsilon^n I\).
\(W^n\) has length \(n\ell\), so its largest indicated exponent is
exactly \(n\). For an identity in determinant one choose the cyclic shift
of \(W\) beginning with \(a^{\pm1}\) and ending with \(b^{\pm1}\),
still denoted by \(W\), and freely reduce
\[
                 [W^n,a^3]=W^n a^3 W^{-n}a^{-3}.
\]
The central value of \(W^n\) makes this an identity. The first
\(W^n\) and the middle power \(a^3\) survive intact, and the final
power of \(a\) has absolute exponent at least two. Every alternating
letter segment has length at most \(n\ell+1\), since it cannot
contain two letters of either separating power. As \(\ell\ge2\),
the largest indicated exponent is exactly \(n\), also for this
identity. This proves sharpness in \eqref{cu:leading}.

Finally, to see that the transverse exponent in \eqref{cu:direction}
is attained, set \(N=M(q_*)-I\) and \(\tau=N_{21}\).
We have \(\tau\ne0\), since otherwise \(M(q_*)\) would commute
with \(B\), contrary to projective faithfulness. For bounded complex
\(v\) and all sufficiently large \(n\), define
\[
       \eta_n(v)=\frac{\pi}{n}+\frac{\pi v}{n^2},\qquad
       q_n(v)=d^{-1}\bigl(2-2\cos\eta_n(v)\bigr)
\]
using the local inverse at \(q_*\). The power formula in the proof
of Theorem~\ref{cu:resonance} gives, locally uniformly in \(v\),
\[
 M(q_n(v))^n\longrightarrow -(I+vN).
\]
Indeed \(\sin(n\eta_n)/\sin\eta_n\to-v\) and
\(\cos(n\eta_n)\to-1\). The traces of \(M(q_n(v))^n B\)
and \([M(q_n(v))^n,B]\) therefore tend to
\[
                   -(2+v\tau),\qquad 2+v^2\tau^2 ,
\]
respectively, since \(\operatorname{tr}[X,B]=2+X_{21}^2\)
for determinant-one matrices \(X\). If \(\tau\) is nonreal the
first limit has a nonreal simple root \(v_0\), and if \(\tau\)
is real the second does. By Rouch\'e's theorem there are zeros
\(v_n\to v_0\) of the corresponding traces.
The central sign in \(M\) has no effect on trace zero.
Thus the indicated word at \(q_n(v_n)\) has square \(-I\) and
fourth power \(I\). It is nontrivial in the free group,
as its image has trace zero. These parameters satisfy
\[
\begin{aligned}
 d(q_n(v_n))&=\frac{\pi^2}{n^2}
                +\frac{2\pi^2v_0}{n^3}+o(n^{-3}),\\
 \frac{|\operatorname{Im}d(q_n(v_n))|}{|d(q_n(v_n))|^{3/2}}
          &\longrightarrow \frac{2|\operatorname{Im}v_0|}{\pi}>0 .
\end{aligned}
\]
\end{proof}

\subsection{Simplicity of the coded parabolic trace}\label{cu:simple}

We supply the algebraic step used in Corollary~\ref{cu:sharp}.
Let \(W\) be a nonempty cyclically alternating word of length \(m\)
with signs \((-1)^{\lfloor u+j\beta\rfloor}\), where
\(0\le\beta\le1\) and \(m\beta\in2\Z\). We prove that
\[
 q_0\ne0,\quad \operatorname{tr}\rho_{q_0}(W)=\pm2,\quad
 \rho_{q_0}(W)\ne\pm I
 \quad\Longrightarrow\quad
 \left.\frac{d}{dq}\operatorname{tr}\rho_q(W)\right|_{q=q_0}\ne0 .
\]
This calculation uses only the cyclic code and the matrix hypotheses.

\paragraph{An integral trace polynomial}
Put
\[
 A(X)=\begin{pmatrix}X&1\\1&0\end{pmatrix},\quad
 D_j=\operatorname{tr}A(X)^j,\quad U_j=(A(X)^j)_{12}.
\]
For \(r\ge1\) and integers \(n_1,\ldots,n_r\), set
\[
 p=\sum_{j=1}^r n_j,\qquad
 P(X)=\operatorname{tr}\prod_{j=1}^r A(X+2n_j).
\]
We claim that \(P\) has only simple zeros if \(r\) or \(p\) is odd.
Write \(D=D_r,\ U=U_r,\ B=X^2+4\). Cayley--Hamilton and
differentiation give
\[
 D^2-BU^2=4(-1)^r,\qquad D'=rU,\qquad BU'=rD-XU.
\]
Indeed \(A^r=U_r A+U_{r-1}I\), so the discriminant identity
follows from the determinant. Cyclicity of the trace gives
\(D'=r(A^{r-1})_{11}=rU\). Differentiating the first identity
then gives the last.

Expansion in the shifts, again using cyclicity for the linear
term, gives \(P=D+2pU+4T\) with \(T\in\Z[X]\).
If \(r\) is even then \(T'\in2\Z[X]\). Terms with at least three
shifts already have even coefficients after division by four.
Each monomial of the unshifted trace has even degree, since each
off-diagonal step changes the index and the trace closes the path.
Choosing exactly two shifts lowers this degree by two.

Suppose \(P(x)=P'(x)=0\). The polynomial is monic, so \(x\)
is an algebraic integer. Evaluate at \(x\) and work in the ring
of algebraic integers in \(\C\). In particular \(2\nmid1\).
For odd \(r\), the derivative equation implies \(2\mid U\), and
then \(4\mid D\). Write \(U=2a,\ D=4b\). Multiplying
\(ra+pU'+2T'=0\) by \(B\) gives \(2\mid Ba\). This contradicts
\(Ba^2-4b^2=1\).

For \(r=2k\) we may assume \(p\) odd. Now \(kU+pU'\equiv0\pmod4\).
Multiplication by \(B\), using \(BU'=2kD-xU\) and \(2\mid D\),
gives \(4\mid x(kx-p)U\). Also
\[
 (xU)^2=D^2-4U^2-4\equiv-4\pmod8
\]
by \(D=-2pU-4T\). Squaring the divisibility and cancelling four
shows \(2\mid(kx-p)^2\). Hence \(k\) is odd and
\(x^2\equiv1\pmod2\). Set \(F=D_k,\ G=U_k\).
The doubling identities give
\[
 D=F^2-2(-1)^k,\qquad U=FG.
\]
Thus \(2\mid F^2\). To deduce \(2\mid F\), use
\(D_{j+3}=(x^2+1)D_{j+1}+xD_j\).
Modulo two this reads \(D_{j+3}\equiv xD_j\). Each of
\(D_0=2,\ D_1=x,\ D_2=x^2+2\) is congruent to its cube, as is
\(x\), so \(F^3\equiv F\pmod2\). This proves the divisibility
without taking square roots modulo two.
Now \(P\equiv-2(-1)^k\pmod4\), a contradiction.

\paragraph{Trace moves over the dual numbers}
Work over \(J_0=\C[\delta]/(\delta^2)\) and call an element
constant if its coefficient of \(\delta\) is zero.
For determinant-one matrices \(G,H\) put
\[
 (x,y,z)=(\operatorname{tr}G,\operatorname{tr}H,
                     \operatorname{tr}(GH)).
\]
The substitutions \((G,H)\mapsto(G,GH)\) and
\((G,H)\mapsto(GH,H)\) induce the polynomial maps
\[
 (x,y,z)\longmapsto(x,z,xz-y),\qquad
 (x,y,z)\longmapsto(z,y,yz-x).
\]
Both preserve \(x^2+y^2+z^2=xyz\). On triples the involution
\(R(x,y,z)=(x,y,xy-z)\) conjugates each map to its inverse.

Suppose a triple on this surface starts with \(y=0\) and after
a finite sequence of the moves satisfies \(x^2=4\) in \(J_0\).
We claim that its original first coordinate is constant.
Apply \(R\) to the final triple and perform the same moves in
reverse order. The result is \(R\) of the original triple, with
second coordinate zero. The starting triple for this reverse
calculation has \(x=2e,\ (ez-y)^2=-4\), where \(e=\pm1\).
A square root in \(J_0\) of a nonzero complex number is constant. Write \(ez-y=2id,\ d=\pm1\). This triple is
realized by
\[
 G=e\begin{pmatrix}1&2d\\0&1\end{pmatrix},\qquad
 H=iA(v),\qquad v=y/i .
\]
At the end of the reverse calculation the second coordinate is
the trace of a positive word in \(G,H\) containing \(H\).
Its two letter counts are coprime, since each substitution adds
one column of the count matrix to the other. After a cyclic shift
write the word as \(\prod_{j=1}^r G^{c_j}H\) with \(c_j\ge0\).
Since \(G^{c_j}H=e^{c_j}i A(v+2dc_j)\), its trace is
\[
 e^{\sum c_j} i^r P(v),\qquad n_j=dc_j .
\]
Either \(r\) or \(p=d\sum_j c_j\) is odd by coprimality.
Writing \(v=v_0+\delta v_1\), we have
\[
 0=P(v)=P(v_0)+\delta v_1 P'(v_0).
\]
Simplicity of the zero at \(v_0\) forces \(v_1=0\).
Consequently the entire triple at the start of the reverse
calculation is constant. The moves are polynomial, so the same
holds at its end, proving the claim.

\newpage
\paragraph{The cyclic code}
Assume for contradiction that the trace derivative at \(q_0\) vanishes.
Choose \(t=t_0+\delta\) with \(t_0^2=q_0\).
Since \(t^2=q_0+2t_0\delta\), the trace of \(\rho_{t^2}(W)\) is still \(\pm2\) in
\(J_0\), and the matrix at \(\delta=0\) is noncentral.
Use
\[
 G=iA(t),\quad H=i\operatorname{diag}(1,-1),\qquad
 F_{a,s}=\begin{pmatrix}0&s\\t&0\end{pmatrix},\quad
 F_{b,s}=\begin{pmatrix}1&0\\0&ts\end{pmatrix}.
\]
For consecutive letters \(c^s,{c'}^{s'}\) of \(W\), including
the join, put \(j=0\) if \(s=s'\) and \(j=1\) otherwise.
Direct multiplication gives
\[
 \rho_{t^2}(c^s) F_{c',s'}
   = F_{c,s}\,s A(t)\operatorname{diag}(1,-1)^j.
\]
The frames are invertible since \(t_0\ne0\). The condition
\(m\beta\in2\Z\) returns the sign to its original value after
\(m\) letters, and cyclic alternation does the same for the name.
Thus all intermediate frames cancel and the final frame equals
the first. Up to conjugacy and scalar, the product is read in the
pair \(G,H\) by taking one \(G\) per letter and appending an \(H\)
at each change of sign. Since both products have determinant one,
the scalar has square one.

Write \(k=m\beta\) and \(h_l=m\{u+l\beta\}\), where braces denote
fractional part. The sign changes at step \(l\) precisely when
\(h_l+k\ge m\). Thus
\[
 h_{l+1}=h_l+k-m\bigl(\lfloor u+(l+1)\beta\rfloor
                            -\lfloor u+l\beta\rfloor\bigr).
\]
A \(G\) step adds \(k\) and an \(H\) step subtracts \(m\).
This gives a closed path of \(m\) steps of the first kind and \(k\)
of the second, with all heights in \([0,m+k)\).
At any stage a height less than \(m\) forces a \(G\) step, and a
height at least \(m\) forces an \(H\) step.

If \(0<k<m\), every \(H\) is preceded by \(G\).
Group each such \(GH\) as one step, rotating the cyclic word if
needed. The retained heights are in \([0,m)\) and the steps
are \(+k,-(m-k)\), for the new pair \((G,GH)\) and counts
\((m-k,k)\). If \(k\ge m\), every \(G\) is followed by \(H\).
Group those pairs. The retained heights are in \([0,k)\)
since each retained height follows an \(H\) step.
The steps are \(+(k-m),-m\) for \((GH,H)\) and counts
\((m,k-m)\). Both operations decrease \(m+k\), preserve a positive first
count and leave the product unchanged up to conjugacy. At \(k=0\)
only a positive power of the first matrix remains, say \(G_1^n\).

The squared trace of this power is four, and its constant
matrix is noncentral. Write \(G_1^n=aG_1+bI\) by Cayley--Hamilton.
If the constant term of \(a\) vanished, the constant term of the
power would be scalar. Thus \(a\) is a unit. The discriminant identity
\[
 0=(\operatorname{tr}G_1^n)^2-4
   =a^2\big((\operatorname{tr}G_1)^2-4\big)
\]
implies \((\operatorname{tr}G_1)^2=4\).
The original triple \((it,0,-t)\) lies on the indicated trace
surface. Each grouping was one of the two trace moves. The
preceding claim forces \(it\) to be constant, contradicting
\(t=t_0+\delta\). This proves simplicity.
\clearpage
\markboth{Verification}{}
\phantomsection
\addcontentsline{toc}{section}{Verification}
\noindent\chapterline
\minorheading{Verification of the arithmetic and limit arguments}
\noindent
The \href{\LUProject/releases/tag/v1.0.0}{original project}
has four comparison targets for this paper in
\href{\LUProject/blob/v1.0.0/two-parabolic-groups/Audit.lean}{\code{Audit.lean}}.
They are \code{continuants} for the rational criterion,
\code{atlas22} for the two length bounds, and
\code{fractional22} and \code{denominator22} for translations at
nonintegral parameters through denominator 22.

\smallskip\noindent
The expanded local supplement is separate. Its principal audit
is \code{CheckVolumeThree.lean}. We use names relative to
\code{PaperIII} below unless specified otherwise.
The arithmetic application of Paper IV has its own audit
\code{CheckGroup.lean}.

\minorheading{Certificates and decision procedures}
\noindent
For \ref{ru:den13}, \code{Projection.complete13} checks the
denominator-thirteen table including the exclusions.
For \ref{ru:finite}, \code{Atlas.atlas100} verifies the larger
range of return certificates. These certificates need not be
shortest. The general equality of groups follows separately from
\code{Group.first\_column\_index}.

For \ref{de:decision} and~\ref{de:firstderived} see
\code{Decision.decide\_syllables} and \code{Layer.all\_layers}.
These tests use exact field data. The finite test in
\code{Limit.rationalTest\_spec} also uses the monic minimal
polynomial \(P\). It applies on the last layer of \ref{de:ratlim}.
For necessity the proof uses
\href{https://github.com/TauCetiProject/TauCeti/blob/88b695834a0e60723a5b216def7ec0983515e08e/TauCeti/NumberTheory/DiophantineApproximation/Thue/GapPrinciple.lean}{the Tau Ceti contributors' formalization of Thue's approximation theorem}.
The supplement includes the required sources and their attribution.

\minorheading{Two alternative arguments in the supplement}
\noindent
For the converse of \ref{de:ratlim}, write the two quotients as
\(G/P^n\), where \(n=h+1\) and \(\deg G<dn\) for \(d=\deg P\).
Take \(M\) arbitrarily large clearing both coefficient denominators.
We seek \(b\ge M\) divisible by \(M\), with
\(|a-qb|\le1\) and \(b^dP(a/b)=1\). Then \(b^{dn}G(a/b)\) is
integral term by term. In degree one write \(TP=TX+V\) and use
\((a,b)=(1-VM,TM)\). In degree two write \(TP=TX^2+VX+W\)
with integral coefficients. Take \(T>0\) in both cases. Solve
\[
 x^2-(V^2-4TW)M^2y^2=1,\quad y>0,\qquad
 (a,b)=(x-VMy,2TMy).
\]
Choose the sign of \(x\) to match \(2Tq+V\). Factoring the norm
identity gives the error bound. This uses only the level through
\((1,0)\). Finitely many exceptional zeros may be omitted.

For \ref{de:exact}, \code{Exact.exact\_count} replaces the mean
totient estimate by distinct fractions
\[
   \frac{pA(pi+j)+i}{pB(pi+j)}
\]
near \(A/B\). Here \(A/B\) lies in the interior of the image
interval and \(B>0\). Choose a sufficiently large prime \(p\)
avoiding \(B\) and the leading coefficient. Take
coprime positive \(i,j\le n\) with neither divisible by \(p\).
Their ratio is recovered from the fraction, and at least \(n^2/8\)
pairs survive. The denominator has \(p\)-valuation one while the numerator
is a unit at \(p\). The reciprocal Eisenstein argument thus applies
before any cancellation.

\clearpage
\markboth{Verification at the Riley boundary}{}
\phantomsection\label{ver:boundary}
\addcontentsline{toc}{subsection}{Scope at the Riley boundary}
\noindent\chapterline
\minorheading{Scope at the Riley boundary}
\noindent
Section~\ref{bd:sec} uses the geometric results cited there, including
the 2023 revision of Bowditch's preprint \cite{ct:bow} and Mj's
description of the fibers of the boundary map \cite{ct:mj}.
The local Lean supplements give independent arguments for the cases
specified below and an exact reduction for the rest. The remaining
implication about forks is stated below. The earlier reductions
are recorded in \code{CheckBridge.lean}.

\minorheading{The marking and the two ends}
\noindent
In \code{Ideal.projective} the marking in
Proposition~\ref{ct:twoends} is a homomorphism of the free group
on two generators into \(\mathrm{PSL}_2(\C)\), injective with
discrete image and with both generators nonidentity parabolics.
The unique trace-two lifts \(A,B\) determine \(q=\operatorname{tr}(AB)-2\).
Indeed \(X=A-I\) and \(Y=B-I\) satisfy
\(X^2=Y^2=0\) and \(XY+YX=qI\). For a suitable \(v\) in the image
of \(X\), the basis \((Yv,v)\) gives the two specified shears.

The ideal limit is read in trace-one Hermitian coordinates.
For a lift \(G\) and a nonsingular frame \(R\), normalize
\((GR)(GR)^*\) by its trace. At a common singular limit, a
nonvanishing column of a subsequential limit of the normalized
word matrices recovers the same image line on both rays.
The argument allows different fixed frames.

\minorheading{The axes and the derivative}
\noindent
The argument of \code{Motion} applies on the open component
reached from \(16\), including \(|q|+|\operatorname{Im}q|>4\).
The axes are covered in \code{Ideal.on\_axes}. Their only boundary
points are \(4,-4,2i,-2i\). At these points
\code{Cusp.precise\_marks} proves the labels \(1,0,1/2,1/2\),
respectively, with the conclusions of \ref{bd:theorem},
\ref{bd:yaari}, \ref{cu:resonance} and~\ref{cu:sharp}.
For the algebraic argument in Section~\ref{cu:simple} see
\code{Paper-III-Farey}. In the namespace \code{PaperIII},
\code{Parity.simple} proves simplicity of the shifted integral
trace polynomial, and \code{Farey.transverse} treats the trace
moves. The coded trace assertion is \code{Farey.coded\_simple}.
Its signed form at faithful parameters is \code{Farey.faithful\_defect}.
These statements assume the specified code.

\minorheading{Interior points}
\noindent
The local supplement \code{Paper-III-Ends} lists its declarations in
\code{CheckEnds.lean}. Write \(L_q\) for the closure in
\(\mathbb P^1(\C)\) of the lines generated by either column of
\(\rho_q(X)\) as \(X\) ranges over reduced words.
For \(q\in\mathcal R'\), \code{PEndsDomainAssemble.lean} proves
\[
 q\in\partial\mathcal R'\quad\Longleftrightarrow\quad
 L_q\text{ is connected}.
\]
The results \code{Domain.limit\_frontier},
\code{Domain.stableSeparation} and
\code{Domain.expansion\_interior} in particular give the interior
case without assuming connectedness of the open exterior. At
every interior point the closed column orbit is disconnected,
the two-ends assertion holds and all nonempty reduced words
satisfy the local exponential bound of Lemma~\ref{bd:expand}.

\clearpage
\markboth{Verification at the Riley boundary}{}
\minorheading{Finite joint sets and the remaining implication}
\noindent
For a reduced ray \(s\) from the identity, define a set \(E_q(s)\)
of lines as follows. Take reduced words \(X_i\) that eventually begin with each
prescribed finite prefix of \(s\). Choose a fixed column index
\(j\) and scalars \(c_i\) for which
\(c_i\rho_q(X_i)e_j\to v\ne0\), and take the line \([v]\).
In particular, \(X_i\) need not itself be a prefix of \(s\).
The predicate \code{Motion.Meet} means that two such sets
intersect. The set \code{Colours.Branch.joints} is
\[
 J_q=\bigcup_{s_0\ne t_0}\bigl(E_q(s)\cap E_q(t)\bigr),
\]
where \(s_0,t_0\) are the first \emph{signed letters}.

For a discrete faithful parameter, \code{PEndsForkResult.lean}
proves the two-ends conclusion when \(J_q\) is finite. On the
frontier the same finiteness hypothesis gives
\code{Cusp.Conclusions}, including the forced language and the
cusp estimates. See \code{finite\_ends} and \code{finite\_boundary}
in \code{PaperIII.Colours.Branch}.
In that namespace \code{Fork} means that three rays \(s,t,r\)
start with pairwise different letters and satisfy
\[
 E_q(s)\cap E_q(t)\ne\varnothing,\qquad
 E_q(s)\cap E_q(r)\ne\varnothing.
\]
The two meetings can have different witnesses. For discrete
faithful \(q\), \code{fork\_iff} identifies this condition with
infinitude of \(J_q\).

The theorem \code{matrix\_iff\_remaining} makes
\code{Cusp.MatrixConclusions} equivalent to the following assertion.
For every \(q\in\partial\mathcal R'\) with
\(\operatorname{Re}q\ne0\), \(\operatorname{Im}q\ne0\) and
\(|q|+|\operatorname{Im}q|\le4\), a fork implies
\code{Cusp.Conclusions} at \(q\).
The global matrix statement combines the two-ends assertion at
all discrete faithful parameters with the local conclusions at
all frontier points. This reduction leaves the implication
at the specified forks open in Lean.
The algorithm of \ref{cu:effective} takes its cusp hypotheses
as input.

\minorheading{An independent convex hull calculation}
\noindent
Let \(\mathcal Z\) be the locus of relations of value \(I\),
\(\mathcal D=\C\setminus\mathcal R'\), and \(\mathcal U\) the
component of \(\C\setminus\overline{\mathcal D}\) containing \(16\).
For \(q=x+iy\) and \(h=\sqrt7\), let \(P\) be the closed octagon
\[
 h|x|+5|y|\le4h,\qquad
 3|x|+(4+h)|y|\le2(4+h).
\]
In \code{PEndsApproxJacobiHull.lean}, the theorem
\code{PaperIII.Approx.Jacobi.Corner.sharp\_octagon} gives
\[
 \operatorname{conv}_{\R}\mathcal Z=\operatorname{int}P,\qquad
 \operatorname{conv}_{\R}\overline{\mathcal D}
 =\operatorname{conv}_{\R}(\partial\mathcal U)=P .
\]
The intersection \(\overline{\mathcal D}\cap\partial P\) consists
exactly of the eight extreme points
\(\pm4,\ \pm2i,\ (\pm3\pm i\sqrt7)/2\), with independent signs.
Each is on \(\partial\mathcal U\) and admits a cyclic code of
length at most six with trace \(-2\). The calculation describes
the supporting contacts of the convex hull. It does not determine
the rest of the Riley boundary.

\minorheading{Reproduction}
\noindent
The local projects use Lean and Mathlib 4.35.0. In each project run
\code{lake exe cache get}, \code{lake build} and
\code{lake env python verify.py}. The permitted axioms are
\code{propext}, \code{Classical.choice} and \code{Quot.sound}.
The interpretation of the types requires mathematical review.
\clearpage
\phantomsection
\addcontentsline{toc}{section}{References}
\markboth{References}{}
\begingroup
\small
\setlength{\parskip}{1pt}

\endgroup
\end{document}